\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.8in,centering]{geometry}

\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
 pdftitle={A near-linear bound for two-thread polynomial factorization in parallel quantum signal processing}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\ii}{\mathrm i}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title[Endpoint corrections for parallel QSP]{A near-linear bound for two-thread polynomial\\ factorization in parallel quantum signal processing}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\begin{document}
\begin{abstract}
A real polynomial of degree $2D$ that is nonnegative on the line
has a factorization into squared moduli of two complex polynomials
of degrees at most $\lceil D/2\rceil$. Normalize its uniform norm
on $[-1,1]$ to one. We bound the least product of the factor norms
by $O_\varepsilon(D^{1+\varepsilon})$ for every $\varepsilon>0$.
We improve this to $O(D^{1-\kappa})$ for arbitrary real zeros
together with nonreal zeros in two ranges of angular height.
When all heights are at most $D^{-1+\alpha}$ and the angular
gaps are at most $D^{-1/2+\alpha}$, we obtain $O(D^{1/2-\kappa})$.
Here $\alpha,\kappa>0$ are absolute.
The proof for general roots selects signed groups of roots whose combined logarithmic
potential approximates that of one spread-out charge. Reversing
these signs corrects the excess of a Vandermonde partition near
the two endpoints. We give a polynomial search on indexed rational
complex roots, and obtain $O_{k,\varepsilon}(D^{k-1+\varepsilon})$
for fixed $k$ threads. For roots at least $h\in(0,1]$ from the
interval a separate bound is $O_k(h^{1-k})$, independent of degree.
A four-location family forces a cost
asymptotic to $3.68343057\ldots\sqrt D$, exceeding the best
asymptotic constant with two locations. The unrestricted power lies
between $1/2$ and $1$. We also certify optima by splitting the
root list in two and reusing pairs of evaluation points to
exclude many partitions at once.
\end{abstract}
\maketitle

\section{The direct problem}
Let $I=[-1,1]$ and use the uniform norm there. Take integers
$D\ge1$, $k\ge2$, and a real polynomial $R$ of degree $2D$,
nonnegative on all of $\mathbb R$, with $\norm R=1$. For complex polynomials $F_1,\ldots,F_k$ define
\begin{equation}\label{defK}
 K_k(R)=\min\left\{\prod_{j=1}^k\norm{F_j}\ :\
  R(x)=\prod_{j=1}^k|F_j(x)|^2\quad(x\in\mathbb R),\
  \deg F_j\le\lceil D/k\rceil\right\}
\end{equation}
and write $W_k(D)=\sup_R K_k(R)$. For a nonzero unnormalized
input $K_k$ will mean the cost after normalization. In particular
$K_k\ge1$ by evaluating all factors at a common maximizer of $R$.

Martyn, Rossi, Cheng, Liu and Chuang introduced the direct cost
in parallel quantum signal processing (QSP) \cite[Sec.~3]{M}.
In the bounded-outcome model the rescaling for a direct measurement
is $K_k^2$ for a normalized input. A standard sufficient number of
independent trials thus involves the fourth power of the cost.
Their algorithms also provide polynomial measurement bounds at
fixed width by decomposing targets into sums \cite[Sec.~4]{M}.
Here a single product must realize the whole polynomial. The
numerical study announced by Muramatsu, Senda and Kawachi
\cite{MSK} concerns measurement costs for entropy. The abstract
does not specify a universal extremal bound or provide certificates
for continuous optima. We address one variable shared by the
threads. Synthesis for multiple independent signal variables
\cite{RC} is a different problem.

\begin{theorem}\label{main}
There is an explicit constant $c_*=3.68343057\ldots$ such that
\[
  \liminf_{D\to\infty}\frac{W_2(D)}{\sqrt D}\ge c_*,
  \qquad
  \limsup_{D\to\infty}\frac{\log W_2(D)}{\log D}\le1 .
\]
More generally, for each fixed $k\ge2$ and every $\varepsilon>0$,
$W_k(D)=O_{k,\varepsilon}(D^{k-1+\varepsilon})$.
\end{theorem}

Write $z=\cos(\phi+\ii u)$ with $0\le\phi\le\pi$.
Its angular height is $|u|$. Theorem~\ref{twobands} gives a power
strictly below one when each zero is real or has height in
$[0,D^{-1+\alpha}]\cup[D^{-\alpha},\infty)$.
It also gives the improved square-root estimate in the abstract
using the sorted angles $\phi$, endpoints adjoined. For even
$D$ only gaps within consecutive pairs need be bounded.
The proof gives no useful numerical values of the exponents.

The preceding paper \cite{D} gives the explicit upper bound
$(400\lceil D/k\rceil^2)^{k-1}$, an exact optimization formula with
two root locations, and the sharp square-root order for two threads
under any fixed bound on the number of distinct locations.
Its two-location asymptotic constant is $\sqrt{2/\omega}<2.681$,
where $\omega e^\omega=e^{-1}$. Theorem~\ref{stronglower}
separates that case from the unrestricted problem asymptotically.
Our upper bound improves the power without imposing a type bound
or any separation condition. The proof also leads to a polynomial
search for two threads (Theorem~\ref{algorithm}). Its constants
motivate studying smaller procedures separately in
Sections~\ref{join} and~\ref{tests}. Theorem~\ref{awaythm} gives
a square-root upper bound whenever all roots stay at least
$D^{-1/2}$ from $I$. It permits arbitrarily many distinct roots and
arbitrarily small separations among them.

\paragraph{Reduction to root occurrences.}
Write
\[
       R=|P|^2/\norm P^2,\qquad
       P(x)=\prod_{i=1}^D(x-z_i),\qquad P_A(x)=\prod_{i\in A}(x-z_i).
\]
Use half the multiplicity of each real root and the upper member
of each conjugate pair with its multiplicity. The leading coefficient
is positive and the real multiplicities are even. The identity in
\eqref{defK} holds as a polynomial identity after adjoining factors
with conjugated coefficients. Thus every admissible factorization
gives a partition of the indexed occurrences, since conjugating
individual roots preserves every real-axis modulus. Conversely
every such partition with the required capacities works, placing
the normalization in any one bin. Hence
\begin{equation}\label{allocation}
                  K_k(R)=\min_{(A_j)}
                      \frac{\prod_j\norm{P_{A_j}}}{\norm P}.
\end{equation}
For two threads the sizes are forced up to exchange. General
upper bounds may use balanced loads but the minimization allows
all legal sizes. Classical factor inequalities, including
\cite{B,PR}, bound fixed decompositions in a range of settings.
Taking the minimum in \eqref{allocation} before the worst input
changes the extremal question. All bounded degrees admit a uniform
bound for fixed $k$. Indeed one can find $x\in I$ at distance at
least $1/(2D)$ from every $\Re z_i$ by excluding total length
at most one. Then $\norm{\,\cdot-z_i}\le(1+4D)|x-z_i|$.

\paragraph{Outline.}
Interior and endpoint growth occur on different spatial scales.
The exchange estimate below controls the ratio of two bin products
at two arbitrary probes. Its excess near an endpoint is described
by a nondecreasing function of logarithmic distance. Section~\ref{flat}
gives a signed selection whose effect, on that scale, is the
potential of one unit of mass. Section~\ref{linear} finds such
selections wherever the endpoint bound increases. Their orientation
is left free until the remaining roots have been split. A correction
following a Lipschitz function then removes the endpoint excess in
both bins. No estimate of how densely the real parts cover $I$ is
required for Theorem~\ref{main}.

The local estimate in Theorem~\ref{localq} controls the same
ratio on separated lists even when the probes nearly coincide.
For roots in the interval, Theorem~\ref{finepair} gives the
upper bound $O_\varepsilon(D^\varepsilon(1+DG))$, where for
even $D$ the parameter $G$ is the largest angular gap
\emph{within} a consecutive pair. The proof reserves disjoint
groups at many cuts on an angular mesh. Corollary~\ref{heightgap}
allows nonreal roots in two ranges of angular height.
Theorem~\ref{greenbound} uses a subset whose angular heights
and gaps are at most $g\ge1/D$. It gives
$O((Dg)^2\log^2(2Dg))$ regardless of the other roots.

The proof for real roots in Sections~\ref{signunits}--\ref{strictmesh}
starts with alternating signs. A large signed logarithm forces
an almost constant sign on each side of the probe at many scales.
We change signs in four short intervals on such scales. The
construction controls the effect on other probes by a Fourier
estimate for the total length of the intervals. A local analytic estimate permits this argument in the
presence of separated nonreal roots. It lets us orient the two
ends independently when their contributions could be extremal.
Choosing the cuts according to the root distribution gives an
$O(\sqrt D)$ bound for angular gaps $G\le D^{-1/2+\nu}$ for
some absolute $\nu>0$ (Theorem~\ref{strictmeshthm}).
In Section~\ref{transfersection} we keep the unsigned product at
its true heights and use moment rounding to transfer a signing
from projected angles. This allows a larger range of heights.

\subsection{The exchange estimate}\label{crosssect}
For equal-sized bins take a partition maximizing the product of
the absolute Vandermonde determinants within the bins. For distinct
points it suffices that no two-bin swap improves this product by
a factor greater than two. The following algebra from \cite[Sec.~2]{D}
is included to retain the dependence on the distance between probes.
Let $f,g$ be the monic bin products on $A,B$.

Put $u_a=g(a)/f'(a)$ and $v_b=f(b)/g'(b)$. Exchanging $a$ and $b$
multiplies the determinant product by $|u_a v_b|/|b-a|^2$, which is at most two.
We claim that
\begin{equation}\label{partialfrac}
 \frac{f(s)g(t)}{g(s)f(t)}
 =1+\sum_{a\in A,\ b\in B}
 \frac{u_av_b}{(b-a)^2}\,
 \frac{(s-t)(b-a)}{(s-b)(t-a)} .
\end{equation}
Indeed $f(s)/g(s)=1+\sum_b v_b/(s-b)$ since both products are
monic of the same degree, and similarly $g(t)/f(t)=1+\sum_a u_a/(t-a)$.
Evaluating the two expansions at the other zeros gives
$\sum_b v_b/(a-b)=-1$ and $\sum_a u_a/(b-a)=-1$.
Use these in the single sums after multiplying the expansions.
The numerator after collecting over $(b-a)(s-b)(t-a)$ is
$-(t-a)+(s-b)+(b-a)=s-t$, proving \eqref{partialfrac}.
The identity applies at every pair of probes avoiding the roots.

\section{Selecting one unit of signed mass}\label{flat}

We will want to reserve a few roots, with signs, which collectively
act like a single root smeared over an interval. We write $O_\delta$
for bounds whose constants are allowed to depend on $\delta$ only.

\begin{lemma}\label{densityunit}
Let $0<\delta<1$, $N\ge2$, and let a set of at least $\delta N$ real
points of $[0,1]$ have separations at least $1/N$. There are labels
$\epsilon_j\in\{-1,0,1\}$ of sum one with all initial signed counts
in increasing order bounded by $O_\delta(1)$ and
\[
       \sum_j\epsilon_j\log\max(1/N,|x-x_j|)
                    =\log\max(1,|x|)+O_\delta(1)
\]
uniformly for complex $x$.
\end{lemma}
\begin{proof}
By reflection suppose $\Im x\ge0$. Put
$z=\Re x+\ii\max(1/N,\Im x)$ and use $\log|z-x_j|$
in place of the clipped logarithm.
The total difference is bounded independently of $N$ by separation
and convergence of $\sum j^{-2}$.

Choose a point $a$ of the set so that for all $0<r\le1$ there are
at least $\delta Nr/20$ points within distance $r$ of $a$.
Indeed if every point fails, take its witnessing closed interval
and select a subcover of multiplicity at most two. This is possible
by taking a minimal subcover of the union, since one of three
intervals through the same point is redundant. Their total length
is at most six, contradicting the cardinality assumption.

Give $a$ label $1$. For a sufficiently large fixed $B=B(\delta)$
take $r=1,B^{-1},B^{-2},\ldots$ stopping before $Nr<C_\delta$.
In each shell $r/B<|x_j-a|\le r$, at least $\delta Nr/100$ points
are on the same side, by separation and the choice of $a$.
We will construct a signed correction of sum zero there. All constants
in the rest of this proof depend only on $\delta$.

Fix a positive integer $K$ to be chosen below. Divide the points on
the selected side consecutively into blocks of $4K$, ignoring a final
remainder. At least a constant times $\delta Nr/K$ of these blocks
have length at most $1000 K/(\delta N)$, since the blocks span
disjoint intervals of total length at most $r$. Here and below
$C_\delta$ may be enlarged after $K$ is fixed. In each retained block
pair its first $K$ points with its last $K$ points. These $K$
intervals all cover the middle segment from point $K+1$ to point
$3K$, of length at least $K/N$. Let $E$ be the union of the middle
segments in this shell. Thus $|E|\ge c\delta r$ with an absolute $c>0$
independent of $K$.

We use the classical interval Ahlfors function up to a sign
\cite{Po,FY}. The formula follows from the product form in
\cite[Lemma~3.3]{FY}. We give the needed properties here. The function
\[
       f(z)=\tanh\left(\frac14\int_E\frac{dt}{t-z}\right)
\]
is analytic off $E$, bounded by one in modulus and real on the real
complement. Indeed the integral has imaginary part between $0$ and
$\pi$ in the upper half-plane, and one can reflect.
There is a representation
\[
  f(z)=\int_E\frac{b(t)\,dt}{t-z},
    \qquad b(t)=\pi^{-1}\Im f(t+\ii0),\quad 0\le b(t)\le1 .
\]
This follows from Cauchy's formula along both sides of the finitely
many segments, using boundedness, reflection and decay at infinity.
The boundary limits in their interiors follow by integrating each
interval explicitly. Since $E$ is on one side of $a$ at distance
at most $r$, $|f(a)|\ge\tanh(c\delta/4)$. Take $K$ greater than
$\log B/\tanh(c\delta/4)$. We use the real target density
$b(t)\log B/f(a)$, of modulus at most $K$ and constant sign.

Summing these densities over the shells gives a function $d$.
In each retained block the integral of $|d|$ is at most the
sum of its $K$ pair lengths. Select some pairs and give their
indicators the sign of $d$ on that block. The resulting step
function $D$ can be made to satisfy
\[
                 \left|\int_{-\infty}^x(D-d)\right|\le C'_\delta/N
                       \qquad(x\in\mathbb R).
\]
Indeed traverse the blocks in increasing order. The prefix sums of
the pair lengths in a block run from zero to their total with gaps
at most the block length. Choose the prefix nearest to what would
bring the cumulative error to zero. If that target is outside the
range the absolute error cannot grow. Otherwise it is bounded by
the maximum block length. Inside a block add at most $2K$ times
that length. For each selected pair $a_0<b_0$ of sign $s$ give its two points
labels $-s,s$. Its contribution is
$s\int_{a_0}^{b_0}\Re(1/(t-z))\,dt$ and the sum uses density $D$. Thus the total signed
count is one and the prefix counts are bounded by $1+K$ in modulus.
For $\Im z\ge1/N$, integration by parts bounds the cost of replacing
$d$ by $D$ by $O_\delta(1)$, since
$\int_{\mathbb R}|t-z|^{-2}\,dt\le\pi N$.

Finally, a shell with $|z-a|\le r/(2B)$ contributes
$\log B+O_\delta(|z-a|/r)$ to $\Re\int d(t)/(t-z)\,dt$, by the
representation at $a$. A shell with $|z-a|\ge2r$ contributes
$O_\delta(r/|z-a|)$, and the bounded number of remaining shells
contribute $O_\delta(1)$ by boundedness of $f$. Summing and adding
$\log|z-a|$ proves the desired estimate. The initial and final
cutoffs cost $O_\delta(1)$ because $|z-a|\ge1/N$.
\end{proof}

\begin{lemma}\label{entropyunit}
Let $N\to\infty$. From any $N^{1-o(1)}$ points of $[0,1]$
separated by $1/N$ we can select a signed sublist of total one
with
\[
  \sum_j\epsilon_j\log\max(1/N,|x-x_j|)
                   =\log\max(1,|x|)+o(\log N)
\]
uniformly for complex $x$.
\end{lemma}
\begin{proof}
Fix a small $0<\delta<1/10$. Choose integers $m$ and then $B$,
a large multiple of $m$, depending only on $\delta$.
Use a $B$-ary subdivision of depth $L$ ending with cell size
between $1/N$ and $B/N$. The occupied fraction of bottom cells
is $N^{-o(1)}$ since a bottom cell holds at most $B+1$ points.

There is a rooted subtree ending in occupied cells in which every
internal node either retains at least $q=\lceil\delta B\rceil$
children or retains a single child (a skip), and every path has at
most $s=\lceil 3\delta L\rceil$ skips. Indeed if no such choice is
possible below a node with $l$ levels remaining and budget $s'$,
all children fail with budget $s'-1$, and at most $q-1$ succeed
with budget $s'$. Induction bounds the occupied fraction below it
by $\Pr(\operatorname{Bin}(l,(q-1)/B)>s')$, taking failure at
negative budget as automatic. At the root this would decay
exponentially in $L$ by the binomial tail bound, a contradiction.

At each branching node keep a subset of the available children with
indices spaced at least $m$ apart and of size at least $\delta B/(2m)$,
by the greedy increasing selection. Use their left endpoints,
rescaled to $[0,1]$, in Lemma~\ref{densityunit} with $N'=B/m$
and parameter $\delta/2$. Discard zero labels. At a skip take the
single child with sign $+1$. Select one point per retained bottom
cell and multiply the signs along each path. Each subtree,
before multiplying by the incoming sign, has total one.

Here are details of the error control. Normalize a node to $[0,1]$.
The integral on this interval of the absolute value of its subtree's
cumulative signed count is at most a constant $A_\delta$ independent
of $m,B,L$. To see this compare with moving each child's unit mass
to its left endpoint. The cumulative count so obtained is
$O_\delta(1)$ at a branching node and at most one at a skip.
The error in the integral is at most
$(2/m)(1+\max A_{\rm child})$, since there are at most $2B/m$
children. Take $m\ge4$ and induct. In particular replacing a
subtree of length $l$ by one atom at its left endpoint against a
differentiable test function costs at most
$(A_\delta+1)l\sup|f'|$ on that subtree.

For a given complex $x$ descend only into the child, if any, within
$2/B$ of $x$ in the current coordinates. It is unique for $m\ge8$.
Replace all other child subtrees by their atoms. By the preceding
estimate and harmonic summation the total error against the logarithm
in this step is
\[
             O_\delta\big(1+(\log B)/m\big).
\]
For the one near child use the surrogate
$\log\max(1/B,|x-c|)$ at its left endpoint $c$. These surrogates
for all children have signed sum $\log\max(1,|x|)$ up to
$O_\delta(1)+O(\log m)$ at a branching node. Indeed
Lemma~\ref{densityunit} clips at $m/B$, and at most three terms
are affected. At a skip the corresponding error is at most
$\log B+O(1)$. Since the signed mass inside the near child is
one before applying its sign, rescaling its error produces exactly
the same problem on that child with no extra logarithmic term.
At the bottom the remaining discrepancy is $O(1+\log B)$.
These estimates also cover paths stopping early.

Divide the accumulated bound by $\log N$. The contribution of skips
is at most $3\delta(1+O(1/\log B))+o(1)$, and the other contributions
are bounded in the limit by
$O_\delta(1/m)+O_\delta((1+\log m)/\log B)$.
First choose $m$, then $B$ sufficiently large. Since $\delta$
can be arbitrarily small, this proves the lemma.
\end{proof}

\section{A near-linear upper bound for two threads}\label{linear}

\begin{theorem}\label{linearthm}
For each $\varepsilon>0$ and arbitrary root locations,
$K_2(R)\le C_\varepsilon D^{1+\varepsilon}$.
\end{theorem}

Let $n=D$, $I=[-1,1]$, $P(z)=\prod_i(z-z_i)$ with $\Im z_i\ge0$
and $M=\norm P$. We give a sequential proof, so constants need not
be effective. Take any sequence with $n\to\infty$, passing to
subsequences below. Write $\log_n v=(\log v)/(\log n)$.

\subsection{Probes and locations of high density}
For each $x\in I$, let $h(x)$ be the first positive $h$ with
$|P(x-\ii h)|=eM$, capped at $1$. Put $s(x)=x-\ii h(x)$.
The modulus is increasing along each such ray. Thus $|P(s(x))|\le eM$
and this shift majorizes each original distance individually.

We record a few elementary growth estimates. On a segment $J$ of
length $r$, growth of a polynomial of degree $m$ at distance $u$
from $J$ costs at most $\exp(Cm\sqrt{u/r})$ times its norm on $J$
for $u\le 10r$. This follows from the ellipse estimate after affine
rescaling. In particular $h(x)\gtrsim n^{-2}$. If $h(x)<1$, Jensen's
formula about $s=s(x)$ gives
\begin{equation}\label{univj}
       \#\{i:|s-z_i|\le u\}\le C n\sqrt u,\qquad u\ge h(x).
\end{equation}
Indeed apply the growth estimate on the circle of radius $2u$ and
use the trivial bound above $u=1$.

Assign a probe to the nearer endpoint $e_0\in\{-1,1\}$, allowing
ties, and put $d(s)=\max(0,-\log_n|s-e_0|)$. For either endpoint
let $w$ denote the limit of the supremal depth on that side and
take a simultaneous uniform limit on $[0,3]$ of the functions
\begin{equation}\label{radial}
 L_n(t)=\log_n\left(n+\sum_{i=1}^n\frac1{n^{-t}+|z_i-e_0|}\right)
                \longrightarrow L(t).
\end{equation}
The profiles are nondecreasing and $1$-Lipschitz, with $L(0)=1$.
Existence along a common subsequence follows from compactness.
Always $w\le2$. On $0\le t\le w$,
\begin{equation}\label{radialbounds}
            1\le L(t)\le1+t/2,\qquad
                    2L(t)-t\ge w .
\end{equation}

For the first upper bound use a probe at depth approaching $w$,
apply \eqref{univj} at radii $u\ge n^{-t}$ for fixed $t<w$, and
sum dyadically about $e_0$. We detail the other estimate, along
with two needed interior versions. Write $r=n^{-t}$ and
$A=n^{L_n(t)}$. On the endpoint segment of length $r$, split off
the roots within $10r$ of $e_0$. Their number is $O(Ar)$.
The remaining product has log modulus varying by $O(Ar)$ throughout
the disk of radius $5r$ about $e_0$ by the triangle inequality and
\eqref{radial}. The polynomial of the near roots has degree $O(Ar)$,
so its growth on the disk compared with its segment norm costs
$\exp(O(Ar))$. Consequently
\begin{equation}\label{diskwall}
                 \log (|P(z)|/M)\le CAr\quad(|z-e_0|\le5r).
\end{equation}
The constants in the radii may be enlarged together. This also
applies at $t=0$. For probes with $x$ a distance comparable to $r$
from $e_0$ and within the nearer half of $I$, the upper bound
improves to $CA|\Im z|$ on the vertical through $x$ up to a small
multiple of $r$. Indeed on a half disk of radius comparable to $r$
centered at $x$ use the subharmonic maximum principle, with boundary
upper bound zero on its diameter. The harmonic measure of the
semicircle there is $O(|\Im z|/r)$ in its central half, by odd
harmonic reflection and the interior gradient bound. The same bound
holds above or below a real interval of comparable length about $x$.
For probes within the endpoint portion of the disk use the substitution
$z=e_0(1-r v^2)$ on $|v|\le1$ and the same half-disk argument.
This gives
$\log(|P(z)|/M)\le CAr\sqrt{|z-e_0|/r}$ for $|z-e_0|<r/4$.
At the deepest probes with $t<w$ it proves $2L(t)-t\ge w$,
and the closed endpoint follows by continuity.

In particular if $s=s(x)$ has limiting depth $d\in[0,w]$ then
\begin{equation}\label{tsum}
       1/h(x)\le n^{L(d)+o(1)},\qquad
       T(s):=\sum_i |s-z_i|^{-1}\le n^{L(d)+o(1)}.
\end{equation}
Use $r=\min(1,|s-e_0|)$, so $A=n^{L(d)+o(1)}$. If $h$ is
comparable to $r$, use the near count and the outer sum directly,
since $L(d)\ge d$. Otherwise $x$ is an interior point on scale
$r$ and the linear vertical bound gives $1\le CAh$ for $h<1$.
For $h\le u$ up to a small multiple of $r$, Jensen on the disk
of radius $2u$ gives
\begin{equation}\label{localpack}
                  \#\{i: |s-z_i|\le u\}\le CAu.
\end{equation}
Dyadic summation and the exterior estimate give \eqref{tsum}.
The cap $h=1$ causes no difficulty. All these sequential estimates
are uniform when the depths are restricted to a shrinking neighborhood
of a fixed depth, by taking a violating sequence otherwise.

Call $t\in(0,w)$ available if $L$ is nonconstant in every neighborhood
of $t$. Then
\begin{equation}\label{richband}
 \#\{i:|z_i-e_0|=n^{-t+o(1)}\}\ge n^{L(t)-t-o(1)} .
\end{equation}
Here and below notation for such a count means that a band with
logarithmic width tending to zero can be chosen with the indicated
cardinality. We give the proof to account for possible empty annuli.

Fix $0<a<b<w$ with $L(b)>L(a)$. In \eqref{radial} at $b$ the
terms at distances at least $n^{-a}$ sum to $O(n^{L_n(a)})$.
Take $r=n^{-b}$. The sum from distances below $r$ is at most
$O(1)$ times that from the annulus $r\le |z_i-e_0|\le n^{-a}$,
plus $O(n^{L_n(a)})$. Here is a verification. A probe $s$ at
depth tending to $w$ is within $o(r)$ of $e_0$ and has modulus
$|P(s)|=eM$. Compare with points of $I$ at distances between
$5r$ and $6r$ from $e_0$, averaging the log uniformly. For roots
closer than $r$ this gains a positive absolute constant per root.
For roots with distances from $r$ to $12r$ the average loss is
$O(1)$ per root, by integrability of $\log|v|$ on bounded intervals
after rescaling. Farther roots cost $O(r/|z_i-e_0|)$ each.
The total gain is nonpositive. Dividing by $r$ proves the estimate.
Thus the annulus contains at least $n^{L(b)-b-o(1)}$ roots.
Let $a,b$ tend to $t$ through such pairs and use diagonal selection.
This proves \eqref{richband}. In particular the exponent
$m=L(t)-t\ge(w-t)/2$ is strictly positive.

\subsection{Reserving roots for a correction}
For any available $t$ we can select a sublist with signs of total
one whose signed logarithm, evaluated at all probes, satisfies
\begin{equation}\label{profileunit}
       \sum_{j}\epsilon_j\log_n|s-z_j|
          =-\min(t,d(s))+o(1)
\end{equation}
on that side and is $o(1)$ on the other side. We can reserve any
fixed number of disjoint such sublists at finitely many available
depths. Indeed take disjoint bands and divide their populations into
a fixed number of equal parts up to rounding. It suffices to work
on one such part with $n^{m+o(1)}$ points and $r=n^{-t}$.

For each root take its distance to the whole set of shifted probes,
capped at $r$. By dyadic pigeonholing and passage to a subsequence
there are $n^{m+o(1)}$ such distances in $[\Delta,2\Delta]$,
$\Delta=r n^{-q+o(1)}$, $q\ge0$. If $q=0$ a single root works.
Otherwise every selected root has height at most $3\Delta$ and
is within $3\Delta$ of a probe at limiting depth $t$. By
\eqref{tsum}, $q\le m$. Set $l=\Delta(\log n)^2$. By
\eqref{localpack}, in any interval of real parts of length $l$ there
are at most $n^{m-q+o(1)}$ of these roots. To see this, center a disk of radius
$10l$ at any of the associated probes. Thus we may keep
$n^{q-o(1)}$ roots with real parts separated by $l$.
Rescale the band into $[0,1]$ by an interval of length
$R=n^{-t+o(1)}$ about $e_0$, and apply Lemma~\ref{entropyunit}
with $N=R/l=n^{q+o(1)}$. The signs so obtained give
$\log\max(R,|s-e_0|)+o(\log n)$ in natural logarithms using real
parts and clipping distances below $l$. Removing the clipping and
putting back the heights costs $O(\log\log n)$: at most three real
parts within $l$ of $\Re s$ use the lower bound $\Delta$ for the
true distances and for the rest use separation and the sum of
$O(\Delta/(jl))$ for $1\le j\le n$. This proves \eqref{profileunit}.

For odd $n$ we will also need one disjoint signed sublist of total one
with contribution $o(1)$ everywhere, up to a constant independent of
$s$. If a root stays away from $I$, it works alone, normalizing
its distances by $1+|z_i|$. If some root is polynomially close to
an endpoint with $w=0$, it too works alone. Otherwise, on a
subsequence, a positive fraction of the roots are bounded and
at distances at least $n^{-o(1)}$ from both endpoints.
Indeed at each endpoint with $w>0$ the number in any sufficiently
small fixed disk is less than $n/4$ by \eqref{univj} at a deep
probe. Apply the preceding construction with $t=0,m=1,r=1$ to
these central roots. The nearby probes used when $q>0$ have depth
tending to zero and \eqref{tsum} and \eqref{localpack} apply just
as before. The lists can be kept disjoint since each positive depth
used is fixed.

\subsection{The exchange split and its correction}
For a small fixed $\tau>0$ divide each $[0,w]$ into finitely many
subintervals of length at most $\tau$, omitting sides with $w=0$.
In any subinterval with profile increase $\Delta L>0$, choose two
available interior depths $a<b$ with $2(b-a)\ge\Delta L$.
This is possible since $L$ is continuous and $1$-Lipschitz.
The span of the support of the increase inside the interval has
length at least $\Delta L$. Reserve two signed sublists as above
at each of these two depths. When needed reserve the odd sublist at
depth zero as well.

The remaining number of roots is even. Split them into equal halves
by the Vandermonde exchange rule of the companion paper and write
$S(s)$ for the log to base $n$ of the absolute ratio at a probe.
In particular, writing $r=|s-s'|$, the exchange identity gives
\begin{equation}\label{smallcross}
       n^{S(s)-S(s')}\le
      1+C\{nr(T(s)+T(s'))+r^2 T(s) T(s')\}.
\end{equation}
For distinct roots, in the identity each absolute summand is at
most $Cr|a-b|/(|s-b||s'-a|)$ for roots $a,b$ in different bins.
Use $|a-b|\le|a-s'|+|b-s|+r$. If there are coincidences take
a constant-assignment subsequence of perturbed distinct inputs,
using continuity at every lower half-plane point. One assignment
therefore works for all probes. If the remainder is empty take $S=0$.

Consider two copies of the interval of lengths $L(w)-1$ for the
two profiles, joined at zero, with their path distance. Associate to
each probe $s$ the point $p_s$ at position $L(\min(w,d(s)))-1$ on
its side. We claim
\begin{equation}\label{lip}
         |S(s)-S(s')|\le 2+\operatorname{dist}(p_s,p_{s'})+o(1)
\end{equation}
uniformly. For limiting depths $d,d'$ on different sides this follows
from \eqref{tsum} and \eqref{smallcross} with $r=O(1)$, since
both profiles are at least one. On the same side take $d\le d'$.
We have $r\le n^{-d+o(1)}$. The two exponents
\[
       1+L(d')-d,\qquad L(d)+L(d')-2d
\]
are at most $2+L(d')-L(d)$ since $L(d)\le1+d$.
This proves \eqref{lip} by passing to subsequences if necessary.

There is now a $1$-Lipschitz function $F$ on this joined interval
with $|S(s)-F(p_s)|\le1+o(1)$ for all probes. Take
\[
            F(p)=\sup_s\{S(s)-1-\operatorname{dist}(p,p_s)\}
\]
and use \eqref{lip} in both directions.
On either side let $f(d)$ be $F$ at $L(d)-1$ minus $F(0)$.
We approximate $f$ continuously along the depth interval, starting
at zero. On an interval with the two chosen depths, the two lists at
each depth can have their signs reversed independently. By taking
opposite signs within each pair of lists, or opposite total signs at
the two depths, we can subtract from $S$ any one of the functions
\[
         0,\qquad \pm 2\big(\min(d,b)-\min(d,a)\big)
\]
up to uniform $o(1)$ on the given side, while changing the other
side by $o(1)$. All these choices have total signed count zero.
If the previous endpoint error is at most $2\tau$, the desired
new increment including that error has modulus at most
$2\tau+\Delta L$. Since $\Delta L\le2(b-a)\le2\tau$, rounding
to the closest of the three increments gives error at most
$2\tau$ at the next endpoint. On intervals of zero increase do
nothing. Throughout, the error is at most $5\tau$, by the bound
on interval lengths. Actual depths which exceed the limiting $w$
affect none of the increments.

This choice leaves the final log ratio within $1+5\tau+o(1)$ of
a common constant on all probes, including the possible odd
adjustment. Because the shifted product has modulus at most $eM$
and the original factor moduli are dominated individually, we get
\[
                K_2(R)\le e n^{1+5\tau+o(1)}.
\]
Since the construction works along a subsequence of every input
sequence, choosing $5\tau<\varepsilon$ proves
Theorem~\ref{linearthm} by contradiction. The bounded degrees
are covered by the previous quadratic bound.

\section{A polynomial search attaining the near-linear bound}
\label{effective}

The compactness proof does not give an effective value of
$C_\varepsilon$. This does not prevent an algorithm with the same
asymptotic guarantee. The following search has a high worst-case cost.
We distinguish it from the small searches used in our experiments.

\begin{theorem}\label{algorithm}
Fix $\varepsilon>0$. Given the indexed Gaussian rational roots, a
number of bit operations polynomial in the input length suffices to
find a balanced partition of cost $O_\varepsilon(n^{1+\varepsilon})$.
The implicit power of running time may depend on $\varepsilon$.
\end{theorem}
\begin{proof}
Normalize all heights to be nonnegative. We enumerate polynomially
many candidate partitions, among which we prove existence of a good
one. To select among them, take the least product of sampled bin norms
on an equally spaced grid of step at most $n^{-5}$ on $I$. Markov's
inequality applied to the real projections of a complex polynomial
shows a relative loss at most $n^{-3}$ for each norm. Bounded degrees
can always be handled by exhaustive search, using a finer grid if
needed. All comparisons of squared norms on the grid are rational.

\paragraph{Finite version of the selection lemma.}
Suppose the input of Lemma~\ref{entropyunit} is rational, with $N$
polynomially bounded in $n$. Produce a menu of selections as follows.
Try the singletons and all integer tree parameters $B\le\log_2 n$,
$8\le m\le B$ dividing $B$, branching thresholds $1\le q\le B$,
and skip budgets from zero to $L$. Ignore infeasible choices.
The subtree test in the proof is a dynamic program on nodes and
remaining skips. Thin the branching nodes as there, taking a
maximal spaced sublist greedily. For the selection in such a node
try all ternary labels with total one. Minimize a common upper bound
on the absolute prefix counts and the exponential of the absolute
clipped log error on a finite grid. Concretely use the square
$[-4,4]+\ii[-4,4]$ of mesh at most $B^{-3}$, and compare products of
squared clipped distances and their reciprocals. For any fixed
parameters used in that proof, this retains its $O_\delta(1)$ bounds.
Indeed the clipped error has Lipschitz constant at most $B^2+1$,
and outside the square the unit total and prefix count bound suffice
by integration by parts. The density lemma supplies a bounded
competitor with the constant independent of $B$ and $m$ in the
stated order of choice. The factor $3^B$ is polynomial.
All fixed parameters in the existence argument are eventually
included, so on a sequence satisfying the density hypothesis of
Lemma~\ref{entropyunit} the menu contains choices with uniform
$o(\log N)$ error. One may first fix a desired relative error
and then take a diagonal sequence of choices.

\paragraph{Finding the scales.}
Replace the threshold $eM$ in the proof by $3M$, which changes
only absolute constants. Let $M_0$ be the real-axis grid maximum
of $|P|$. For every index compute a surrogate $\delta_i$ for the
distance to the probes. Use the rectangular grid over $I-\ii[0,1]$
of mesh at most $n^{-6}$ in each variable, including the bottom
edge. Keep grid points where $|P|\ge 2M_0$, and the entire bottom
grid row. Take $\delta_i$ to be the minimum distance to this list.
For large $n$ this is at least the distance to the analogous probes
at threshold $3M/2$, and at most twice the distance to the $3M$
probes. The lower comparison holds by monotonicity down each ray.
For the upper one, round to a nearest grid point. Distances at a
probe are at least $c n^{-2}$, so the relative loss in the product
is $O(n^{-3})$. A capped probe may be rounded on the bottom row.
All distance comparisons can use squares. In the proof of
\eqref{profileunit} a root with surrogate in $[\Delta,2\Delta)$
therefore has true distance at least $\Delta/2$ and lies within
$3\Delta$ of a probe at the lower threshold. The local estimates
\eqref{tsum} and \eqref{localpack} hold at the latter probes with
the same rate at the same depth. These two facts are all that was
needed about distances in that proof.

Use $\tau$ with $0<5\tau<\varepsilon$. Enumerate up to
$4(2\lceil 2/\tau\rceil+2)+1$ lists. Allow a singleton of either
sign. Otherwise choose a left or right dyadic shell
$r\le|z_i-e_0|<2r$ with $n^{-3}\le r\le 2$, or a central region
$|\Re z_i|\le2$, with both endpoint distances exceeding a chosen
dyadic cutoff between $n^{-3}$ and $1$. In each list also choose
a dyadic interval $[\Delta,2\Delta)$ for $\delta_i$, with
$n^{-4}\le\Delta\le4$. If two lists are wanted from the same
shell, allow splitting its indices into two equal parts up to
rounding before filtering for $\delta_i$. From the filtered list
select greedily in order of real part with spacing
$l=\Delta\lceil\log_2(n+1)\rceil^2$. Rescale onto a unit interval
using the enclosing interval of length $4r$ about $e_0$ or
$[-2,2]$ in the central case. Use its length divided by $l$ for
$N$ in the menu above, with either overall sign. Skip invalid
parameters and choices with intersecting lists of selected roots.

This covers all required reservations. In \eqref{richband} there
are only $O(\log n)$ dyadic shells in the indicated band, so a
most populated shell retains the exponent. Halving its indices
retains it too. Distinct limiting depths use disjoint shells.
For the central region we can choose the cutoff tending to zero
at a subpolynomial rate whenever needed, retaining a positive
fraction and avoiding the positive-depth shells. If a distant
singleton is used it fits the singleton option. Dyadic selection
of the probe distances and the greedy separation retain the
cardinality exponents in the proof of \eqref{profileunit}.
When $q=0$ in that proof the singleton option is sufficient.

\paragraph{Finishing a candidate.}
On the remainder, if even, run factor-two exchanges. Use distinct
proxies within $O(n^{-5})$ of each root, for example by snapping
to a fine rational lattice and adding distinct submesh real offsets.
Their minimal separation can be taken at least $c n^{-6}$.
The log range of the within-bin product is polynomial in $n$ and
the total bit length, and each swap improves it by at least
$\log 2$. Each comparison uses rational squared products. The
extra factor two and the $1+O(n^{-2})$ distortion of products at
the probes allow an absolute multiplier on the whole right side of \eqref{smallcross}.
Use the resulting indices with the original roots. Retain balanced
candidates, also including a simple balanced default.

Along any sequence of inputs we can apply the preceding subsequence
argument to this very search. The remainder can be chosen before
the overall signs of the reserved lists. Keep its ordering and
tie rule independent of these signs. Hence the menu contains the
choices made in the final correction. Comparing sampled costs
proves the theorem as in Theorem~\ref{linearthm}.
\end{proof}

\section{Any fixed number of threads}\label{fixedk}

\begin{theorem}\label{many}
For $D\ge1$, fixed $k\ge2$ and every $\varepsilon>0$,
\[
            K_k(R)\le C_{k,\varepsilon}\,D^{k-1+\varepsilon}.
\]
\end{theorem}

\begin{proof}
Pad by fewer than $k$ copies of the root $3$ so that $k\mid n$.
Deleting these copies multiplies the cost by at most $2^{k-1}$,
since each distance ranges from two to four. All results on the
probes and profiles apply to this padded product. Write
$\mathbf e_j$ for the $j$th standard coordinate vector.

At an available depth $t$ we can reserve a list for use with any
one prescribed pair $j,k$ of distinct bins. Relative to an equal
number in each bin the possible count increments are
$0,\pm(\mathbf e_j-\mathbf e_k)$. At all probes, after subtracting
the mean of the bin logs, their log-to-base-$n$ contributions are
$-\min(t,d(s))$ times these vectors, up to $o(1)$, on that side
and $o(1)$ on the other. To prove this we repeat the construction
of \eqref{profileunit}, now using tuples of $k$ roots.

Indeed for $q=0$ take any $k$ roots in the selected distance group.
For $q>0$ divide the real parts into cells of length
$l_0=\Delta n^{o(1)}$, where $l_0/\Delta$ tends to infinity
sufficiently slowly on the logarithmic scale but fast enough that
the number of cells is little-oh of the actual population.
For example, if $R$ is the containing length and $P_0$ the count,
use $l_0=\Delta\log n\max(1,R/(P_0\Delta))$. This is possible since the containing length is
$n^{-t+o(1)}$, $\Delta=n^{-t-q+o(1)}$ and $q\le m$.
Discard cells containing fewer than $k$ roots. Select one tuple
from each of a separated set of these cells, using separation
$l_0(\log n)^2$ and \eqref{localpack}. As before there are
$n^{q-o(1)}$ representatives at this spacing. Apply
Lemma~\ref{entropyunit} to one representative per tuple. In the
selected tuples, replacing any representative with a different
member costs $o(\log n)$ in total, uniformly in the probes.
There are only constantly many close representatives, where the
lower distance bound $\Delta$ suffices, and the remaining errors
are bounded by a constant times
$\sum_{i=1}^n 1/(i\log^2 n)$.
Place one member of each selected tuple in each bin. To implement
a positive transfer move one member from $k$ to $j$ at each
positive label, reversing the move at each negative label.
The other two options are the reverse transfer and no transfers.
This proves the assertion.

Split the remaining roots into equal bins by maximizing the product
of their within-bin Vandermonde products, again by a limiting choice
if necessary. Write $z_j(s)$ for each bin log to base $n$ minus
their mean. For any choice of probes $s_j$, the pairwise form of
\eqref{lip} gives
\[
 \sum_j z_j(s_j)
 =\frac1k\sum_{j<l}\big[(z_j-z_l)(s_j)-(z_j-z_l)(s_l)\big]
 \le k-1+\frac1k\sum_{j<l}\operatorname{dist}(p_{s_j},p_{s_l})+o(1).
\]
On the joined interval put
\[
 U_j(p)=\sup_s\left\{z_j(s)-\tfrac{k-1}{k}
             \operatorname{dist}(p,p_s)\right\},\qquad
 A_j(p)=U_j(p)-\tfrac1k\sum_l U_l(p).
\]
The triangle inequality shows $\sum U_j(p)\le k-1+o(1)$, by
taking independent suprema in the preceding bound.
Consequently $z_j(s)-A_j(p_s)\le(k-1)/k+o(1)$ and
each $A_j$ is $2$-Lipschitz. Also $\sum A_j=0$.

Use the same fixed mesh of depth subintervals as before.
In each subinterval with $\Delta L>0$ take $a<b$ as before and
reserve four lists at each depth for each pair $j,k$ with $j<k$.
Using opposite transfers, we can subtract any of
\[
     0,\quad \pm 4(\min(d,b)-\min(d,a))(\mathbf e_j-\mathbf e_k)
\]
while preserving the total counts. The choices for different
$j<k$ are independent. For each such $j$, follow $A_j-A_j(0)$
with these steps, since its desired increment has modulus at most
$2\Delta L\le4(b-a)$. Rounding as above gives uniform
$O(\tau)$ error in these coordinates and $O(k\tau)$ in the last
coordinate by the zero sum. Thus each corrected centered bin log
is at most
$A_j(0)+(k-1)/k+O(k\tau)+o(1)$ simultaneously on the probes.
Summing over independent real bin maximizers and using the common
product bound proves the result for sufficiently small fixed $\tau$.
\end{proof}

\section{A larger square-root lower bound}\label{three}

The two-type extremum of \cite{D} has a strictly smaller leading
constant than the following example with four locations.

For a finite indexed list $A$ of complex numbers put
\[
 Q_A(t)=\prod_{a\in A}(t-a),\qquad
 V(A)=\sup_{t\ge0} e^{-t}|Q_A(t)|,\qquad
 U(A)=\sup_{t\ge0} e^{-t}|Q_A(t)|^2 .
\]
These values are positive, with both equal to one on the empty list.
Let $A,B$ be fixed lists of sizes $q,p$ with $q+p=2l+1$ odd.
For $n>q+p$ put $N=n-q-p$, and set
\begin{align}
 P_n(x)&=(x-c_n)^N
        \prod_{a\in A}(x+1-a/n)
        \prod_{b\in B}(x-1+b/n),\label{twopockets}\\
 \left(\frac{1+c_n}{1-c_n}\right)^N
       &=(2n)^{q-p}\frac{V(B)}{V(A)},\qquad -1<c_n<1 .
\end{align}
The lists may contain repetitions, and $c_n=O((\log n)/n)$.
Write $R_n=|P_n|^2/\norm{P_n}^2$.

\begin{theorem}\label{profiles}
For this family, along all degrees,
\[
   \lim_{n\to\infty}\frac{K_2(R_n)^2}{2n}
    =\frac{\displaystyle\min_{\substack{A'\subseteq A,\ B'\subseteq B\\ |A'|+|B'|=l}}
                       U(A')\,U(B')}{V(A)V(B)}.
\]
The subset relations refer to indices.
\end{theorem}

\begin{proof}
On $[-1,c_n]$ write $x=-1+t/n$. Uniformly on compact $t$-sets,
after division by $(1+c_n)^N n^{-q}2^p$, the absolute value
converges to $e^{-t}|Q_A(t)|$. The tail is bounded by
$C e^{-t/2}(1+t)^q$ using $1-u\le e^{-u}$. This proves convergence
of the supremum on the expanding interval. The corresponding right
norm is asymptotic to $(1-c_n)^N n^{-p}2^q V(B)$, equal to the
left leading expression by the choice of $c_n$.

Take a balanced split. Let $A'$ be the left list in bin one, $B'$
the right list in bin two, $a'=|A'|$, $b'=|B'|$. The central counts
are $N/2+O(1)$ and absorb any fixed assignments for all large $n$.
For squared bin norms the same argument applies with $U$ in place
of $V$ since the central exponents after squaring are $N+O(1)$.
The product of the squared left norm of bin one and squared right
norm of bin two, divided by $\norm{P_n}^2$, is asymptotic to
\[
       (2n)^{q+p-2a'-2b'}\frac{U(A')U(B')}{V(A)V(B)}.
\]
Exchanging the two sides negates the exponent and complements the
sublists. The two products using the same side have order one.
The maximum of the four products is the squared cost. Up to exchanging
bin names, the first displayed exponent is a positive odd integer.
Its least value is one, equivalent to $a'+b'=l$. All possibilities
for the sublists form a fixed finite set, proving the formula.
\end{proof}

We evaluate the maximum in this model with three exceptional roots.
Let $\lambda>1$ be the solution of
$(\lambda-1)e^{2\lambda}=\lambda+1$, and let
$\alpha>\sqrt{\lambda^2-1}$ satisfy
\begin{equation}\label{constantJ}
 J:=\alpha^2+1-\lambda^2=2(\lambda+1)e^{-1-\alpha-\lambda}.
\end{equation}
The defining equations each have exactly one solution by strict
monotonicity of the corresponding ratio or difference.
Define $a_\pm=\alpha\pm\sqrt{\lambda^2-1}$.

\begin{theorem}\label{stronglower}
Among \eqref{twopockets} with $p+q=3$, the maximum of the limiting
ratio $K_2(R_n)/\sqrt n$ is
\[
              \sqrt{\frac{8}{e J}}=3.68343057\ldots .
\]
It is attained by $A=\{a_-,a_+\}$ and $B=\{1/5\}$.
In particular the unrestricted worst cost has at least this
asymptotic lower constant.
\end{theorem}
\begin{proof}
The monic quadratic $Q(t)=(t-\alpha)^2+1-\lambda^2$ minimizes
the weighted norm $V$ among monic quadratics, with minimum $J$.
In fact $e^{-t}Q(t)$ takes alternating values $J,-J,J$ at
$0,\alpha+1-\lambda,\alpha+1+\lambda$ and its only interior
stationary points are the last two. A strictly smaller norm forces
two sign changes in the real part of the difference, of degree at
most one. For any monic cubic the same weighted norm is greater
than $J$: interpolation at $0,1/2,2,4$ gives the lower bound
\[
     \left(\tfrac14+\tfrac8{21}e^{1/2}
                       +\tfrac16 e^2+\tfrac1{28}e^4\right)^{-1}
          >0.24>J.
\]

Write $U_z=U(\{z\})$, $V_z=V(\{z\})$. The triangle inequality
gives
$U_z\le(4/e)\max(1,|z|^2)$ by maximizing $e^{-t}(1+t)^2$.
When $|z|\le1$ we also have $U_z/V_z\le4/e$.
For a maximum at zero use $V_z\ge|z|$. At a positive maximizing
$t$ differentiation gives $|t-z|^2=2(t-\Re z)$, so
$|t-1-z|=1$ and $|t-z|\le2$. If $0<t<1$, the identity
$|z|^2=t^2+2(1-t)(t-\Re z)$ and the second derivative test
$t-\Re z\ge1$ imply $|z|^2>1$. Thus $t\ge1$, and evaluating
$V_z$ at $t-1$ proves the assertion.

By Theorem~\ref{profiles} the numerator here is simply the least
of the three $U_z$. If all three exceptional roots are on one
side, let $r$ be their smallest absolute value. The cubic denominator
is at least $\max(J,r^3)$, giving the bound $4/(eJ)$ for the
right side of Theorem~\ref{profiles}. In the $(2,1)$ case with
singleton $z$, if $|z|\le1$ use $U_z/V_z\le4/e$ and the quadratic
minimum. Otherwise $V_z>1$, and for the quadratic pair with smaller
absolute value $r$, use $V(A)\ge\max(J,r^2)$ and the corresponding
single-root bound. This gives the same upper bound.

Finally $0<a_-<1/5<1<a_+$. For $z=1/5$, $V_z=e^{-1-z}$ and
$U_z=4e^{-2-z}$. The smaller quadratic root gives
$U_{a_-}\ge4e^{-2-a_-}>U_z$, and the larger gives
$U_{a_+}\ge a_+^2>U_z$. Equality follows.
\end{proof}

\paragraph{Scale of the example.}
Rational arithmetic gives
\[
 \begin{aligned}
  1.19967864025773383391&<\lambda<1.19967864025773383392,\\
  0.81002735209794775085&<\alpha<0.81002735209794775088,\\
  3.683430570564699&<\sqrt{8/(eJ)}<3.683430570564700 .
 \end{aligned}
\]
One can check these inequalities by bracketing the defining
equations at the endpoints. For $0\le t\le5$ bound the tail after
degree 80 in $e^t$ by $t^{81}/(81!(1-t/82))$. For a finite check
replace $a_-,a_+$ by the rationals $0.147283932748766$ and
$1.472770771447129$ and replace $V(B)/V(A)$ in the equation for
$c_n$ by $0.301194211912202/0.216915471256167$. Round the solution
for $c_n$ down to the mesh $2^{-44}$. At $n=1024$ the independently
verified count optimization \cite{D} gives
\[
            13.43834085080\le K_2(R_n)^2/n\le13.43834085081
\]
for this rounded instance. The limiting theorem uses the unrounded
parameters.

\subsection{A finite separation checked in Lean}
Take $n=6$ with roots
\[
      \pm 95527/10^5,\qquad \pm479/10^3,\qquad \pm2913/10^4.
\]
Their optimum exceeds eight. One can verify this with small rational
inequalities. Write $P(x)=v(x^2)$, where $v$ is monic with roots
the squares of the three positive numbers. On $[0,1]$ one has
$|v(t)|\le63/1000$. For the lower estimate expand at $t=2/3$,
where the quadratic and cubic terms together are
$(t-2/3)^2(t+4/3-\sum r)$ with $r$ running over the roots of $v$.
Replace the second factor by $1/10$ and complete the square.
For the upper estimate $(v(1)-v(t))/(1-t)$ is a positive quadratic,
as is seen from its negative discriminant.
For each of the twenty triples there are two points among
$\pm1,\pm41/100,\pm46/100$ at which the product of the respective
absolute bin values exceeds $52/100$. Thus the cost exceeds eight.
The independently checked optimization gives
\[
        69.43218877588 < K_2(R)^2 < 69.43218877590 .
\]

For comparison, here is an elementary threshold for any two
locations at the same degree. Normalize the individual distances
$A,B$ by their maxima and let $V=\norm{A^rB^{6-r}}$, $r\le3$.
For even $r$ the proportional split is exact with cost one.
For $r=3$ we have $\norm{AB}\ge1/8$. If neither distance reaches
$1/8$ at a maximizer of the other, both are at least $7/16$
at the midpoint by the reverse triangle inequality. The split
$AB^2,A^2B$ therefore has cost at most $1/\norm{AB}\le8$.
For $r=1$, suppose $V<1/32$. At maximizers $s$ of $B$ and $t$
of $A$ we have $A(s)<1/32$ and $B(t)<1/2$. At $(6s+t)/7$ the
respective lower bounds $13/112$ and $11/14$ then contradict
$V<1/32$. Thus the split $AB^2,B^3$ has cost at most
$V^{-3/5}\le8$, using $A^5 B^{10}\le V^2$.
The sharper two-type formula in \cite{D} gives a maximum below
$7.62175$. The six-root example alone is a finite separation.
The limiting separation uses Theorem~\ref{stronglower}.

\section{A bound independent of the number of roots}\label{away}

The next estimate concerns separation from the evaluation set. No
separation between the given roots is assumed. We use Euclidean
distances throughout.

\begin{theorem}\label{awaythm}
Let $0<h\le1$ and let $X\subset\{|s|\le 2\}$ be a nonempty
set at distance at least $h$ from each of a finite list of complex
numbers $z_i$. There is a signing with total $0$ for even list size,
$1$ for odd size, such that
\[
   \sup_{s,t\in X}
     \prod_i\left|\frac{s-z_i}{t-z_i}\right|^{\epsilon_i}
            \le C h^{-2}
\]
for an absolute constant $C$. In particular, if the original
roots are all at distance at least $h$ from $I$ then
$K_2(R)\le C^{1/2}/h$, regardless of degree.
\end{theorem}

We first record two details. Simultaneous control of all the near
pairs is important, since their number can be arbitrarily large.

\begin{lemma}\label{closepairs}
Let pairs $(a_j,b_j)$ in $|z|\le4$ have $|a_j-b_j|\le\ell$,
where $\ell$ is dyadic and $0<\ell\le h/100$. One can choose
signs $\sigma_j$ so that
\[
    \left|\sum_j\sigma_j\log\left|\frac{s-a_j}{s-b_j}\right|\right|
          \le C_1
\]
whenever $|s|\le2$ and $s$ is at distance at least $h$ from
all these points. The constant is absolute.
\end{lemma}
\begin{proof}
Group the pairs by their first point in the dyadic square tree on
$[-8,8]^2$ down to side $\ell$. Start with variables zero in
$[-1,1]$, fixing them permanently when they hit an endpoint.
In each leaf with $p$ variables preserve the complex moments
$\sum_j\sigma_j(a_j^k-b_j^k)$ through degree $q$, for $q$ decreasing
from $\max(2,p)$ to $2$. Move along real null directions so that
at most $2q$ variables remain free after each stage. Continue up the
tree preserving degrees one and two within each square until at most
four variables are free in it. At the top choose any signs on the
remaining variables.

For a square of side $r$ and center $c$, the final signed moment
of $(a_j-c)^k-(b_j-c)^k$ has magnitude at most
\[
                  8 k^2\ell(2r)^{k-1}
\]
for $k=1,2$, and also for every $k\ge1$ in a leaf. Indeed it is
zero when that stage ends, since lower moments are preserved too.
Thereafter at most $4k$ variables can change, each by at most two.
For $k>p$ in a leaf use the trivial
bound instead. The difference of powers is bounded by
$k\ell(2r)^{k-1}$.

Test these moments against the real part of the
quadratic Taylor polynomial of $\log(s-z)$ at the center of a
square whenever $|s-c|\ge 8r$. Use zero for other squares.
The root square uses zero. For a nonzero test polynomial, any
child also uses a nonzero polynomial. If both parent and child
use nonzero polynomials, their difference on the child, expanded
at its center, has linear and quadratic coefficients of orders
$O(r^2/d^3)$ and $O(r/d^3)$ respectively, where $r$ is the child
side and $d$ its center distance from $s$. This follows by
differentiating the Taylor remainder on the child. If the parent
uses zero but the child does not, $d\asymp r$ and the same bounds
hold. Constants disappear in pair differences. Hence changing from
the parent test to all child tests costs at most
\[
          C\sum_{d\ge8r}\ell r^2/d^3=O(\ell/r)
\]
at this level by planar packing on the square grid. Sum over the
dyadic levels. At the leaves $d\ge h-\ell\ge 99\ell$ for nonempty
cells. There the remaining Taylor terms of degrees $k\ge3$ cost at
most $O(\ell^3/d^3)$ per cell by the moment estimates. These sum
to $O(1)$ by the same packing estimate.
\end{proof}

\begin{lemma}\label{residue}
Let $q=f/g$ be a nonconstant quotient of two monic polynomials of
the same degree with all roots together separated by at least
$4r$. Let $V_*$ be the largest modulus of a residue of $q$ at a
pole. Then on the complement of the open disks of radius $r$ about
its poles,
\[
                         |q|\le 4 V_*/r .
\]
\end{lemma}
\begin{proof}
Let $H$ be the maximum on this set in the Riemann sphere.
By the maximum principle it is attained at a point $w$ on one
of the circles, say around $b$. The function $L(z)=(z-b)q(z)$
is holomorphic and nonvanishing in the closed disk of radius $2r$
about $b$, after removing the singularity. On its boundary
$|L|\le 2rH$, while $|L(w)|=rH$. Harnack's inequality for
$\log(2rH/|L|)$ gives
$\log(2rH/|L(b)|)\le3\log 2$.
Thus $H\le4 V_*/r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{awaythm}]
Handle the points outside $|z|\le4$ first. They can be signed with
total zero or one by parity, and bounded variation of the log sum
on $X$. Indeed use variables in $[-1,1]$ initially zero, preserving
the total and the moments of $1/z_i$ in orders one through $k$
with $k$ descending from the size of the list to zero. At stage
$k$ leave at most $2k+1$ variables unfixed. At the last stage a
free variable must be integral by the zero total of all variables,
so can be rounded to give the prescribed parity. The final
order-$k$ moment, $k\ge1$, is at most $2(2k+1)4^{-k}$ in modulus,
also for higher orders by direct estimation. The expansion of
$\log|1-s/z_i|$ now gives the assertion.

For the bounded list choose a dyadic $\ell\in(h/200,h/100]$ and
keep taking disjoint pairs at distance at most $\ell$ until none
are left. Sign their two members oppositely according to
Lemma~\ref{closepairs}. On the remainder add one extra point at
$8$ if needed for even size. For a nonempty resulting list use a
maximizing Vandermonde partition and the two quotients $q=f/g$
and $1/q$. The product of their largest absolute residues is
bounded by the squared diameter of the list by the exchange
inequality preceding \eqref{partialfrac}. Applying
Lemma~\ref{residue} to each with $r=\ell/4$ proves the required
bound on $|q(s)/q(t)|$. Removing the possible extra point costs
at most a constant. The bounded and unbounded parts may each
have all signs reversed, so their total can be made the required
zero or one without changing the estimates. Finally
$|P_A(s)P_B(t)|^2$ equals $|P(s)P(t)|$ times the signed product.
This proves the cost bound.
\end{proof}

For several bins the same power per additional bin holds on the
real interval. This extension uses the freedom to move a proxy
perpendicular to that interval.

\begin{theorem}\label{awaymulti}
If all roots have distance at least $h\in(0,1]$ from $I$, then
\[
                  K_k(R)\le C_k h^{1-k}.
\]
\end{theorem}
\begin{proof}
We may put the roots in the closed upper half-plane. Pad the entire list by fewer than $k$
points at $8$ to make its size divisible by $k$. Their later deletion
preserves the degree cap and changes any ratio variation by at most
a factor depending on $k$. For the padded list we seek equal bin sizes such that for every pair of bins the variation
of the ratio on $I$ is at most $C_k h^{-2}$ in multiplicative
terms. Indeed for any choices $x_j\in I$,
\[
 \prod_j |P_{A_j}(x_j)|^k
 =\prod_j |P(x_j)|\prod_{a<b}
   \left|\frac{P_{A_a}(x_a)P_{A_b}(x_b)}
               {P_{A_b}(x_a)P_{A_a}(x_b)}\right|,
\]
which suffices by taking maximizers.

Take a largest sublist of size divisible by $k$ from outside
$|z|\le 4$. It can be divided into equal sizes with bounded log ratio variation.
For one bin draw the required proportion by floating variables
starting at this proportion in $[0,1]$, keeping the total integral
and preserving the reciprocal moments as before. The same moment
errors hold relative to the prescribed fraction, and the last free
variable, if present, is already integral. Repeat on the remaining
list. By induction each bin log, up to a constant, differs by
$O_k(1)$ from its fraction of the total log. All fractions are the same. This proves the assertion for that list.

For the bounded roots use layers indexed by $j\ge0$. Put $r=2^jh$
and use heights in $[r,2r)$, including $[0,h)$ also for $j=0$.
Subdivide into squares of side $\ell=\ell_j$ with
\[
            \ell_j\asymp 2^{-j/4} r/1000
\]
chosen dyadic by rounding down. From each square take as many
disjoint $k$-tuples as possible. Divide each tuple among the
$k$ bins, one per bin, so the log difference for any two bins
from the tuples of this layer is $O_k(\ell/r)$ uniformly on $I$.

Here are details of the last step. In each tuple keep a probability
distribution over its permutations, initially uniform. At each
moment stage of Lemma~\ref{closepairs} preserve the corresponding
moment in each bin, as well as every tuple's probability sum.
The constant moment is automatic. If the sum over tuples of the
support sizes minus one per tuple exceeds $2kq$, a real null
direction on the supports allows a weight to be made zero. End
the stage when this sum is at most $2kq$. In the leaves start at
$q$ at least the total number of weights there. At the root round
any remaining distributions to single permutations. The discrepancy
of a moment of degree $b$ on a cell of side $u$, relative to the
average bin, is now $O_k(b^2\ell(3u)^{b-1})$ for the degrees used in
that lemma, since a change within a tuple moves a point by at most
$\sqrt2\ell$. Use the same argument, grouping by a designated member
of each tuple, with the square tree stopped at a dyadic side
$u_0\in[r/100,r/50]$, larger than $\ell$. The coarse-level sum is
$O_k(\ell/u_0)$, and on each last cell at center distance $d$ the
higher moments cost $O_k(\ell u_0^2/d^3)$ since $d\ge r-u_0$.
This sums to $O_k(\ell/u_0)$ too. The sum over layers is bounded.

It remains to assign the fewer than $k$ leftover points per small
square. In a disk of radius $h$ there are $O_k(1)$ leftovers.
Indeed it meets a bounded number of layers and $\ell_j\gtrsim h$.
Raise each leftover vertically by at most $h$ to make all proxy
separations at least $c_k h$, for some $c_k>0$. This is possible
greedily since only $O_k(1)$ prior initial locations within $3h$
can matter, each excluding at most $2c_kh$ of length.

For any $x\in I$ and an original leftover $z$ in layer $j$,
the log distance changes by at most $C h r/|x-z|^2$ since the
squared distance increases by at most $5hr$ and $|x-z|\ge r$.
In an interval of real parts of length $L\ge r$ this layer contains
$O_k(Lr/\ell_j^2)$ leftovers. Dyadic summation gives total change
$O_k(hr/\ell_j^2)=O_k(2^{-j/2})$ on that layer even using absolute
errors. Thus all assignments transfer back with bounded loss.

For the fewer than $k$ exterior roots omitted from the initial sublist
use distinct proxies from $8,9,\ldots,7+k$. Each exterior root and
each such proxy has bounded log variation on $I$. The number of all
remaining proxies is divisible by $k$. If nonzero, use equal-bin
Vandermonde maximization and apply Lemma~\ref{residue} to each pair
of bins as before. The separation is at least $c_kh$ and the
diameter is $O_k(1)$. This proves the required ratio bounds and
hence the theorem.
\end{proof}

\section{A local ratio estimate for separated lists}\label{localcross}

A maximum principle in two variables gives an additional dependence
on the distance between probes. We first state the estimate for a
rational function on the plane.

\begin{theorem}\label{localq}
Let $q=f/g$ for relatively prime monic polynomials of equal positive
degree. All their roots are simple and the combined list is
$64r$-separated, $r>0$. If at all zeros $a$ and poles $b$ of $q$
\[
       |\operatorname{res}_b q\,\operatorname{res}_a(1/q)|
                              \le 2|a-b|^2,
\]
then for all $s,t$ at distance at least $r$ from the combined list,
\[
              \left|\frac{q(s)}{q(t)}\right|
                 \le 3+C\frac{|s-t|^2}{r^2}
\]
with an absolute constant $C$.
\end{theorem}

\begin{proof}
On the sphere with the open $r$-disks about all zeros and poles
removed, consider
\[
          H(s,t)=\frac{q(s)/q(t)+q(t)/q(s)-2}{(s-t)^2}.
\]
The diagonal is removable, by writing the numerator as
$(q(s)-q(t))^2/(q(s)q(t))$. At infinity write $x=1/s$, $y=1/t$ and
$Q(x)=q(1/x)$, so that
\[
   H=\frac{x^2y^2}{Q(x)Q(y)}
               \left(\frac{Q(x)-Q(y)}{x-y}\right)^2.
\]
This is holomorphic near $(0,0)$ since $Q(0)=1$.
With just one coordinate infinite the singularity is also removable. Let $M_0$ be the maximum of $|H|$ on this product of
compact sets and put $m=M_0r^2$. By applying the maximum principle
once in each variable, take a maximizing pair on the boundary
circles, allowing coincident points. At any pair $u,v$ of admissible
finite points one has
\[
   \max\big(|q(u)/q(v)|,|q(v)/q(u)|\big)\le3+M_0|u-v|^2.
\]
Thus it suffices to bound $m$. We may suppose $m\ge 100$.

First let the maximizing pair be on the same circle about $b$.
Invert $q$ if needed so $b$ is a pole. Put $J(z)=(z-b)q(z)$,
holomorphic and nonzero throughout $|z-b|\le32r$, and
\[
      u(z)=\log|J(z)/J(t)|,\qquad A=\log(32(3+33^2m)).
\]
On the outer circle the ratio estimate just obtained gives
$u\le A$. Apply Harnack to $A-u$ using $u(t)=0$, first to the
center and then to the disk of radius $2r$. We obtain $|u|\le A/4$
on the latter disk, since
$(33/31)(34/30)<5/4$ and its reciprocal exceeds $3/4$.
Cauchy's derivative bound on the disk of radius $r$ therefore gives
\[
    |q(s)/q(t)-1|
        \le (e^{A/4}+1)|s-t|/r,\qquad
    |q(t)/q(s)|\le e^{A/4}.
\]
For the first inequality use
$q(s)/q(t)=(J(s)/J(t))(t-b)/(s-b)$.
Thus $m\le(e^{A/4}+1)^2 e^{A/4}$, also on the diagonal by taking
limits on the circle. The right side is $O((1+m)^{3/4})$.

Otherwise write $b,a$ for the respective centers, $d=|a-b|\ge64r$,
and invert $q$ if needed so $|q(s)/q(t)|\ge1$. Then
\[
           |q(s)/q(t)|\ge M_0(d-2r)^2-3\ge0.9 M_0d^2.
\]
For $|u-b|=2r$, $|v-a|=2r$ the upper bound above gives
$|q(u)/q(v)|\le3+M_0(d+4r)^2\le1.2 M_0d^2$.
This upper bound still holds if either variable keeps its original
value $s$ or $t$. If $b$ were a zero, Schwarz's lemma applied with
$t$ fixed would bound $|q(s)/q(t)|$ by $0.6 M_0 d^2$. Likewise
$a$ cannot be a pole. Hence
\[
        J(u,v)=(u-b)(v-a)\,q(u)/q(v)
\]
is holomorphic and nonzero on the closed polydisk of radii $2r$
after taking removable values. Its modulus is at most $5m d^2$
there, and at least $0.9m d^2$ at $(s,t)$. Harnack applied in each
variable to $\log(5m d^2/|J|)$ gives
\[
             2d^2\ge |J(b,a)|
                          \ge 5m d^2(0.9/5)^9 ,
\]
using the residue hypothesis, which is invariant under inversion.
This again bounds $m$ by an absolute constant.
\end{proof}

\begin{cor}\label{pairall}
Under the hypotheses of Theorem~\ref{awaythm}, the signing can be
chosen so that for every $s,t\in X$,
\[
      \prod_i\left|\frac{s-z_i}{t-z_i}\right|^{\epsilon_i}
                        \le C(1+|s-t|^2/h^2).
\]
\end{cor}
\begin{proof}
Use its construction with $r=\ell/64$ in
Theorem~\ref{localq} for the remaining separated list. The other
terms have bounded distortion uniformly in both probes.
\end{proof}

\section{Interior concentration and the square-root scale}\label{pressure}

There is a more local version of the growth estimate. It keeps track
of the second-order effect of the exterior roots. We include the
details because bounds based on the sum of inverse distances alone
can lose a power even at an isolated interior maximum.

For $x\in I$, set $d_i=|x-z_i|$ and
\[
  A_x(r)=\prod_i(d_i^2+r^2)^{1/2},\qquad
  m_x(r)=\sum_i\frac{r^2}{d_i^2+r^2}.
\]
Let $h_*(x)$ be the unique positive solution of $A_x(h_*)=eM$.
The solution exists by monotonicity. This height omits the linear
term in the squared distances for a vertical shift. It has no cap.

\begin{lemma}\label{curvature}
Suppose $h=h_*(x)\le R\le1-|x|$. Then for $h\le r\le R$,
\begin{equation}\label{curve}
          1\lesssim m_x(h),\qquad
          (r/R)^2m_x(R)\le m_x(r)\lesssim(r/R)m_x(R).
\end{equation}
Moreover for $2h\le r\le R$,
\begin{equation}\label{curvegap}
 \#\{i:d_i\le r/4\}
       \lesssim r^2\sum_{d_i>r/4}d_i^{-2}.
\end{equation}
The constants are absolute.
\end{lemma}
\begin{proof}
For the second assertion, compare the log of $A_x(h)$ with the
average of $\log|P|$ on the two intervals at distances between
$9r/10$ and $r$ on either side of $x$.
For $d_i\le r/4$ each new distance is at least $13r/20$,
whereas $(d_i^2+h^2)^{1/2}\le\sqrt5\,r/4$. For $r/4<d_i\le 2r$
the average loss is bounded by an absolute constant by rescaling
and integrating the logarithm. For $d_i>2r$ the paired linear terms
cancel and the remaining loss is $O(r^2/d_i^2)$. This proves
\eqref{curvegap}.

For the first assertion put $m=m_x(R)$ and separate the roots with
$d_i\le 10R$. There are at most $101m$ of them. For the others put
$B=\sum_{d_i>10R}(x-z_i)^{-1}$. On $|w|\le 4R$,
\[
 \sum_{d_i>10R}\log|x+w-z_i|=
       \sum_{d_i>10R}\log(d_i^2+h^2)^{1/2}
               +\Re(Bw)+O(m).
\]
Indeed the errors sum to $O(\sum_{d_i>10R}R^2/d_i^2)$.
Compare the log of $A_x(h)$ with the average of $\log|P|$ for real
$R/2\le |w|\le R$ with sign chosen so that $\Re(Bw)\ge0$.
The loss on the near roots is bounded above on average by $O(m)$,
again by integrability. This gives $1+R|\Re B|\lesssim m$ and
\[
     \sum_{d_i\le10R}\log\frac{11R}{(d_i^2+h^2)^{1/2}}\lesssim m.
\]
Thus $Q(w)=P(x+w)\exp(-\ii w\Im B)$ has log modulus at most
$\log M+O(m)$ on $|w|\le 4R$, and at most $\log M$ on the diameter
$[-R,R]$. As in the half-disk estimate above,
\[
      \log(|Q(w)|/M)\lesssim m|\Im w|/R\qquad(|w|\le R/2).
\]
At $w=-\ii h$ the near roots each contribute at least the corresponding
term of $\log A_x(h)$, since $\Im z_i\ge0$. The far terms, after the
exponential correction, have total error $O(mh^2/R^2)$ by the same
expansion on this smaller scale. Hence $1\lesssim mh/R$, using the
previous bound $1\lesssim m$ if $h>R/2$.
In particular taking $R=h$ yields the first inequality in \eqref{curve}.

For $h\le u\le R/10$, Jensen's formula at $-\ii h$ on a circle of
radius $4u$ now gives $\#\{d_i\le u\}\lesssim mu/R$. For the
remaining radii $h\le u\le R$ with $u>R/10$ use the near-root count. Summation over
dyadic rings from $r$ to $R$ and direct comparison beyond $R$ gives
the upper bound on $m_x(r)$. The lower bound holds term by term.
\end{proof}

In particular, if there are no roots with $a<d_i\le R$, where
$8a\le R\le1-|x|$ and $h\le a$, then
\[
                 m_x(a)\lesssim (a/R)^2m_x(R).
\]
Indeed apply \eqref{curvegap} with $r=4a$ before adding the far
contributions. Since $m_x(a)\gtrsim1$, necessarily $R/a=O(\sqrt n)$.
This controls a single empty annulus. A bound on a single annulus
gives no rule for orienting the same factors across all centers.

\section{Pairing on the angular interval}\label{dense}

Write $z_i=\cos(\phi_i+\ii u_i)$, where $0\le\phi_i\le\pi$ and
$u_i\in\mathbb R$. Such coordinates follow by solving $t+t^{-1}=2z_i$.
Order by $\phi_i$ with arbitrary tie breaking. Put $b=\max_i |u_i|$
and
\[
         g=\max_{j\le\lfloor D/2\rfloor}(\phi_{2j}-\phi_{2j-1}).
\]
An empty maximum here is zero. We do not require a lower bound on the
separation, an upper bound on the multiplicities, or even an upper
bound on the gaps \emph{between} the pairs.

\begin{theorem}\label{mesh}
For even $D$ and $h\ge b$, $h>0$, there is one
partition independent of $h$ satisfying
\[
              K_2(R)\le e^{Dh}(1+g^2/h^2) e^{4}.
\]
One may replace $(1+g^2/h^2)e^{4}$ by $\exp(2g/\sinh h)$.
Consequently if $b,g=O(1/D)$ then $K_2=O(1)$.
\end{theorem}

\begin{proof}
For each pair give one index to each bin, with signs $+1$ and $-1$.
On $[0,\pi]$ let $d(s)$ be their cumulative signed count.
It is zero off the interiors of the pair intervals up to endpoints.
Orient the next pair so that its contribution to $\int d$ opposes
the sign of the running integral. Each increment has magnitude
at most $g$. Consequently $|d|\le1$ almost everywhere and
$|\int_0^s d|\le g$ for all $s$.
Include the reflected angles $-\phi_i$ with the same signs on
$[-\pi,\pi]$. The periodic cumulative count $d$ is then odd with
primitive of oscillation at most $2g$.

Set $p(x)=\prod_i(x-\cos\phi_i)$ and define $p_A,p_B$ by the bins.
For $w=\cos(\theta-\ii h)$ the two sine factors for a difference of
cosines give
\[
  |\cos\theta-z_i|\le |w-\cos\phi_i|,\qquad
  |\cos\theta-\cos\phi_i|\le|\cos\theta-z_i|.
\]
Thus $\|p\|\le\|P\|$, while the maximum modulus principle gives
$|p(w)|\le e^{Dh}\|p\|$. For
$L(v)=\tfrac12\log(\cosh h-\cos v)$,
integration by parts on the circle yields
\[
  \log|p_A(w)/p_B(w)|=\int_{-\pi}^{\pi}d(\theta-v)L'(v)\,dv,
     \qquad L'(v)=\frac{\sin v}{2(\cosh h-\cos v)}.
\]
The maximum of $|L'|$ is $1/(2\sinh h)$ and its total variation
on a period is $2/\sinh h$. The primitive bound and a second integration
by parts give $|\log |p_A/p_B||\le2g/\sinh h$.
For a second estimate set $r=\min(\pi,g)$.
On $|v|\le r$ the absolute integral is bounded by
\[
        \log\frac{\cosh h-\cos r}{\cosh h-1}
               \le \log(1+r^2/h^2).
\]
On $r\le |v|\le\pi$ we have $|L'(v)|\le 1/|v|$.
On either side its variation plus its absolute initial value is
at most $2/r$. Using the primitive bounded by $g$ on each side
gives at most $4g/r=4$ when $g>0$. If $g=0$ the integral vanishes.
Both squared bin norms are bounded by $e^{Dh}\|P\|$ times the
exponential of either discrepancy bound. This proves the claim.
\end{proof}

For odd $D$, instead put $G=\max_{0\le j\le D}(\phi_{j+1}-\phi_j)$
with the additional endpoints $\phi_0=0$, $\phi_{D+1}=\pi$.

\begin{theorem}\label{oddmesh}
For odd $D$ and $h\ge b$, $h>0$, one can achieve
$K_2(R)\le\exp(Dh+12G/\sinh h)$.
\end{theorem}
\begin{proof}
Let $C$ be the running signed count, $d(s)=C(s)-s/\pi$ on $(0,\pi)$
and $E(s)=\int_0^s d$. Start at $C=0$. At each root take a unit step
in $C$ preserving $-1\le C\le2$, preferring a downward step if
$E>0$ and an upward step otherwise. At the last root end at $C=1$
instead, which is possible since the preceding count is $0$ or $2$.

On an excursion of $E$ above zero, after at most two ordinary steps
the count alternates in $\{-1,0\}$, and $E$ can only decrease.
On a negative excursion it alternates in $\{1,2\}$ after at most
two steps. Thus on any excursion the increase in absolute value
is bounded by $2$ times the total length of at most three gaps,
including a possible final gap after the prescribed step.
This gives $|E|\le 6G$. Steps at the same point have zero intervening
length and the reasoning applies from the last zero on each excursion.
With odd reflection and period $2\pi$, the distributional derivative
of $d$ consists of the reflected signed masses less the constant
$1/\pi$. Its convolution with $L$ is therefore the previous log ratio
minus a constant independent of $\theta$. The second integration by
parts bounds that difference by $12G/\sinh h$. This constant offset
enters the two squared bin estimates with opposite signs and cancels.
\end{proof}

\section{A dense subset can absorb arbitrary other roots}\label{anchor}

No control on the remaining roots is needed in the next result. The
constants in its proof are chosen to make the estimates transparent.

\begin{theorem}\label{anchors}
Let $b\ge0$ refer only to a selected sublist. Suppose this nonempty sublist has $|u_i|\le b$, and, after adjoining
$0,\pi$, its largest angular gap is $G$. There is an absolute constant
$C$ such that
\[
          K_2(R)\le \exp\{C(1+D\max(b,G))\}.
\]
In particular this gives a constant for $b,G=O(1/D)$, regardless of
the locations and multiplicities in the rest of the list.
\end{theorem}

Write $\mathcal P_a(s)=(1-|a|^2)/|e^{\ii s}-a|^2$.

\begin{lemma}\label{poisson}
Given a finite list $|a_i|\le 1-\delta$, $0<\delta\le 1$, there are
signs with total $0$ or $1$, according to parity, satisfying
\[
        \sup_s \left|\sum_i \epsilon_i\mathcal P_{a_i}(s)\right|
                       \le C_0/\delta
\]
for an absolute $C_0$. The signs can be constructed with a polynomial
number of arithmetic operations once the occupied cells of the
partition below are given.
\end{lemma}

\begin{proof}
Group by $r\le1-|a_i|<2r$ for dyadic $r\le1$, then into squares
of side $r/16$. In each nonempty cell choose a point $c$ of the list.
For each $j\ge1$ enforce
\[
           \left|\sum_{\rm cell}\epsilon_i(a_i-c)^j\right|
                    \le 2(2j+1)(r/8)^j
\]
and keep the sign sum at most one in modulus. To do so start with
all signs zero in $[-1,1]$. For $j$ descending from the cell size
to zero, leave the first $j$ complex moments and the total unchanged
while moving in null directions to the boundary until at most $2j+1$
variables are unfixed. The moment of order $j$ is still zero when
this stage ends, and the later changes have the displayed bound.
At stage zero choose the last sign for the parity rule. Flipping whole
cells makes the overall sum $0$ or $1$.

Put $t=e^{\ii s}$ and $d=|t-c|\ge r$. Use
$\mathcal P_a(s)=\Re(2t/(t-a)-1)$. The constant term contributes
at most $4r/d^2$ per cell. Expanding in $a-c$, the other terms sum
in modulus to at most
\[
        \frac4d\sum_{j\ge1}(2j+1)\left(\frac r{8d}\right)^j
                \le 3r/d^2 .
\]
There are $O(1+L/r)$ cells with $d\le L$, $L\ge r$. Indeed they
fit in a strip of width $O(r)$ about the part of the unit circle in
a disk of radius $L+3r$ about $t$, of length $O(L)$.
Summing in dyadic rings gives $O(1/r)$ per layer. The geometric sum
over $r>\delta/2$ proves the claim.
\end{proof}

\begin{lemma}\label{walk}
Let $0\le s_1\le\cdots\le s_l\le\pi$ have gaps at most $G$ including
both ends. Suppose $Y(0)=0$, $Y(\pi)$ is integral of the same parity
as $l$ and $Y$ has Lipschitz constant at most $1/(4G)$.
There are unit steps at the $s_i$ whose cumulative sum $C$ ends at
$Y(\pi)$, satisfying
\[
  \sup_{0\le x\le\pi}\left|\int_0^x(C(s)-Y(s))\,ds\right|\le 32G.
\]
\end{lemma}

\begin{proof}
Write $d=C-Y$ and $E(x)=\int_0^x d$. Maintain $|d|\le5/2$ just
after each step. Prefer a downward step if $E>0$, an upward step
otherwise. The change in $Y$ to the next step is at most $1/4$,
so at least one step is feasible. During a positive excursion,
if a downward step is blocked, the forced upward step leaves $d<-1/2$.
Otherwise each downward step lowers $d$ relative to the
previous post-step value by at least $3/4$. After at most four steps
strictly inside this excursion, $d\le-1/2$ just after each subsequent
step, including the fourth, so $E$ cannot increase in the intervening
gaps thereafter. The negative excursions are symmetric. Thus $|E|$
is at most $4(11/4)G$. Finally redo the last two steps. The distance
between the earlier count and $Y(\pi)$ is an even integer at most
$5/2+3/4$, hence at most two. This repair changes $E$ by at most
$8G$. For $l<2$, use $|Y(\pi)|\le(l+1)/4$ directly (the case $l=1$
is excluded by parity).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{anchors}]
Let $h=\max(b,C_1G)$ with $C_1$ a sufficiently large absolute constant.
For $h\ge1$ the general bound suffices. Keep the $l$ roots with
$|u_i|\le h$ as the near list. For each remaining root put
$a_i=e^{-|u_i|+\ii\phi_i}$ and take the signs of Lemma~\ref{poisson},
with $\delta=1-e^{-h}\ge h/2$. On $[0,\pi]$ let
\[
  Y(s)=\frac{\eta s}{\pi}-
    \sum_{\rm far}\frac{\epsilon_i}{2\pi}
       \int_0^s\big(\mathcal P_{a_i}(v)+\mathcal P_{\bar a_i}(v)\big)\,dv,
      \qquad \eta=D\bmod 2.
\]
This has the required parity and Lipschitz bound for Lemma~\ref{walk}
since the two kernels are reflections. Sign the near list by that lemma.
Then the overall signed count is $\eta$.

For $t=e^{\ii\theta}$ the original distances have the form
\[
      |\cos\theta-z_i|
          =\tfrac12 e^{|u_i|}|(1-a_i t)(1-\bar a_i t)|.
\]
For the near indices replace $z_i$ by $\cos\phi_i$ and $a_i$ by
$e^{\ii\phi_i}$, and also replace the prefactor by $1/2$.
This projected product, with the far roots unchanged, has norm at
most $\norm P$. Evaluate the resulting factors in $t$ at $e^{-h}t$,
keeping the projected prefactors, and denote their absolute values
by $A_i(\theta)$. The maximum modulus principle gives
$\prod A_i\le\norm P$. For a near root,
$e^h A_i=|\cos(\theta-\ii h)-\cos\phi_i|$ majorizes the original
distance. For a far root the same majorization follows from
$e^h|1-e^{-h}w|^2\ge|1-w|^2$ for $|w|\le1$.

Up to additive constants the function $\sum\epsilon_i\log A_i$
is the convolution of $L$ from Theorem~\ref{mesh} with the derivative
of the periodic odd extension of $C-Y$. Indeed the near masses give
the two translates of $L$ at the reflected angles. For a far root
the Poisson integral formula gives the translates averaged with the
two indicated kernels. The term $\eta/\pi$ only contributes a constant.
Integrating twice by parts bounds the deviation from that constant
by $64G/\sinh h$. Using the two signs of this bound for the two
squared bin norms proves
$K_2(R)\le\exp(Dh+64G/\sinh h)$.
\end{proof}

\section{Real pairs with small angular gaps}\label{realpair}

For real roots the dependence on the gap in Theorem~\ref{mesh}
can be improved at the expense of a subpower factor. Our proof uses
many independent corrections, at a set of centers that may grow
polynomially with the degree.

\begin{theorem}\label{finepair}
Suppose all $n=D$ roots lie in $I$. Order their angles
$0\le\phi_1\le \cdots\le\phi_n\le\pi$ as before. For even $n$
put $G=\max_j(\phi_{2j}-\phi_{2j-1})$. For odd $n$ put
$G=\max_j(\phi_{j+1}-\phi_j)$ with $0,\pi$ adjoined.
For every $\varepsilon>0$,
\[
                   K_2(R)\le C_\varepsilon n^\varepsilon(1+nG).
\]
In particular $G=O(n^{-1/2})$ gives the square-root exponent up
to an arbitrarily small loss. In the even case no restriction is
placed on the gaps between successive pairs.
\end{theorem}

\subsection{Angular pressure}
Work on the circle of circumference $2\pi$ and include both reflected
occurrences $\psi=\pm\phi_i$ of each angle. Denote circle distance
by $d$. The log kernel is
\[
      L_h(v)=\log|2\sin((v+\ii h)/2)|
          =\tfrac12\log\big(2(\cosh h-\cos v)\big).
\]
Thus $\log|P(\cos(\theta+\ii h))|=\sum_\psi L_h(\theta-\psi)-n\log 2$.
For each $\theta$ take $h=h_\theta$ such that this product in modulus
equals $eM$, capping $h$ at one. Each distance separately increases.
Use the probe $s=(\theta,h)$ and put
$\rho(s,c)=(d(\theta,c)^2+h^2)^{1/2}$. The circle estimate
$|P(\cos(\theta+\ii v))|\le M e^{n|v|}$ gives $h\ge1/n$.
Set
\[
          m_c(r)=\sum_\psi\frac{r^2}{r^2+d(c,\psi)^2}.
\]

We give the needed angular versions of Lemma~\ref{curvature}.
If $h\le r\le R_0$ for a sufficiently small absolute $R_0>0$,
\begin{align}
 m_\theta(r)&\lesssim nr,\qquad
     m_\theta(r)\gtrsim r/h, \label{angmass}\\
 \#\{\psi:d(\theta,\psi)\le u\}&\lesssim m_\theta(r)u/r
                              \quad(h\le u\le r). \label{angcount}
\end{align}
If also $2h\le r$ then
\begin{equation}\label{angempty}
 \#\{\psi:d(\theta,\psi)\le r/4\}
       \lesssim r^2\sum_{d(\theta,\psi)>r/4} d(\theta,\psi)^{-2}.
\end{equation}
Indeed Jensen at the shifted probe with radius $4u$ gives the
bound $Cnu$ on the number within $u$ on the real circle.
Sum dyadically to get the first upper bound.
For the other estimates repeat the symmetric comparison and disk
argument in Lemma~\ref{curvature}, with each linear factor replaced
by $2\sin((z-\psi)/2)$. Here are the changes. On $|z-\theta|\le4r$
the far log factors, with $d(\theta,\psi)>10r$, have real linear
coefficient and remainder $O(|z-\theta|^2/d(\theta,\psi)^2)$,
by the derivative of the cotangent. For each near factor the log
modulus differs from the log of Euclidean distance to the nearest
lift by $O(r^2)$. Thus the average on the favorable side again
gives a disk bound $\log M+O(m_\theta(r))$ for the product, with
no exponential correction needed. The half-disk principle gives
the lower bound on $m_\theta(r)$, and Jensen gives
\eqref{angcount}. In the two-sided comparison for \eqref{angempty}
use the distances from $9r/10$ to $r$. The positive constant
gain on the closest factors persists for small $R_0$, and all
other errors are absorbed as in that proof.

\subsection{Even chunks}
Use subsequences as in Theorem~\ref{linearthm}. Put $H=\max(G,1/n)$,
$Q=nH$. It suffices to consider $H\to0$, by the unrestricted
theorem. We first dispose of an odd occurrence, if needed, by
selecting a signed sublist of total one with potential $o(\log n)$
uniformly on the probes. Use only even indices in the ordered list,
so at least half the points of any consecutive string, up to rounding,
are left. To see existence, group these indices by their least
$\rho(s,\phi_i)$ over probes, in dyadic ranges from $1/n$ to $4$.
Some range $[\Delta,2\Delta]$ retains $n^{1-o(1)}$ indices.
For $\Delta=n^{-o(1)}$ one index suffices. Otherwise a length
$\Delta$ interval contains $O(n\Delta)$ such angles, by the
Jensen count at any one associated probe. Keep a separated
sublist of size $\Delta^{-1}n^{-o(1)}$ and apply
Lemma~\ref{entropyunit}, passing to a limiting exponent for
$\Delta$. The signed potential of the forward angles is
$o(\log n)$. Indeed distance clipping at $\Delta$ costs $O(1)$
by separation, and the sine kernel differs from the planar log
by a function of bounded derivative on any arc avoiding the other
lifts. Its error is bounded by integration against the signed
cumulative counts in the proof of Lemma~\ref{entropyunit}.
For precision one may choose a lift of $\theta$ with
$|\theta-\psi|\le3\pi/2$ throughout the forward interval and rescale
$[0,\pi]$ to $[0,1]$. Reflection gives the same conclusion on the
other half. Throughout, by choosing the parameters of that lemma
sufficiently slowly, its integral bound on cumulative counts can be
taken to be $n^{o(1)}$ and $o(\log n)$. The remaining list is even
and each successive pair spans at most $2H$.

If $Q=n^{o(1)}$, sign these pairs as in Theorem~\ref{mesh} at
the present probes. The log estimate there is $O(1+\log Q)$
since $h\ge1/n$, which suffices. Thus we may assume
$\log Q\asymp\log n$ along the subsequence. Put cuts on $[0,\pi]$
at $0,\pi$ and at gaps between pairs, with cut spacings between
$5H$ and $20H$. Indeed take equally spaced targets with spacings
between $9H$ and $12H$, moving each internal target to a cut
between pairs within $2H$. Empty chunks and cuts inside a multiple
root are allowed. In the latter case use the order of the indexed
occurrences. Reflect the cuts to the circle.

We will reserve groups of roots within distance $H/8$ of cuts
before signing the rest. Each chunk loses an even number. Sign
the remaining occurrences in each chunk alternately, with a free
first sign. The cumulative sum $C$ vanishes at the cut indices,
and in each open chunk it lies in $\{0,1\}$ or in $\{0,-1\}$
almost everywhere. Keep the primitive of $C$ bounded by $20H$
on $[0,\pi]$ by orienting each chunk to oppose the running integral.
Under reflection $C$ extends oddly, still with a bounded primitive
of oscillation at most $40H$. The signed log sum of this remainder
in units of $\log Q$ is
\[
        S(s)=(\log Q)^{-1}\int_{-\pi}^{\pi}
                          C(\theta-v)L_h'(v)\,dv .
\]
These estimates hold even if many roots have been reserved.

\subsection{A local correction at a cut}
Work at one forward cut $c$, including either endpoint. Use only
probes within $\rho(s,c)\le H/4$, and set
$t_s=-\log_Q(\rho(s,c)/H)$. For all other probes at least $H/4$
from every cut, $|S|\le1+o(1)$. Indeed the part beyond $H/8$
is bounded in natural logs by an absolute constant using the primitive
and integration by parts. If $h\gtrsim H$ this holds for the whole
kernel. Otherwise within $H/8$ the values of $C$ lie in a single
interval of length one, giving at most
$\log(H/h)+O(1)$ by oddness of $L_h'$.

Take any sequence of such cuts, one per input. For a fixed cut
with any nearby probes take the supremal depth, and pass to its
limit $w\in[0,1]$. Also pass to a uniform limit on $[0,2]$
\[
 L_n(t)=\log_Q\big(Q^{2t}m_c(HQ^{-t})\big)\longrightarrow L(t).
\]
These profiles are nondecreasing and $2$-Lipschitz. At a deepest
probe, \eqref{angmass} and comparability of $m_c(r)$ and
$m_\theta(r)$ when $d(c,\theta)\le r$ give
\[
            w+t\le L(t)\le1+t\qquad (0\le t\le w).
\]
Use first $t<w$, then continuity. At zero the upper bound
also holds directly when $w=0$. At any nearby probe we have
\[
       \ell_s:=\log_Q(H/h)\le L(t_s)-t_s+o(1)
\]
by the lower bound in \eqref{angmass} at $r=\rho(s,c)$.
Here and below $t_s$ in limiting expressions may be clipped at $w$.

At every $t\in(0,w)$ of nonconstant profile in each neighborhood
there are $Q^{L(t)-2t+o(1)}$ angles at distance $HQ^{-t+o(1)}$
from $c$. For the lower bound take $0<a<b<w$ with $L(b)>L(a)$
and $r=HQ^{-b}$. In $m_c(r)/r^2$ the terms at distances above
$HQ^{-a}$ are bounded in sum by $2Q^{L_n(a)}/H^2$.
At a deepest probe with $d(\theta,c)=o(r)$ and $h=o(r)$,
\eqref{angempty} shows that the contribution from distances
below $r/8$ is bounded by a constant times that from distances
above $r/8$. Thus the intervening annulus, enlarged to $r/8$
at its inner edge, contains $\gtrsim Q^{L_n(b)-2b}$ angles
for large indices. Take $a,b\to t$ diagonally. The upper count
follows from the definition of $m_c$. We can use a single side of
$c$ and retain the same exponent, also after the possible odd
removal. At $0,\pi$ use the forward half of the reflected list.

Such a band supplies any fixed number of disjoint signed lists
of total one, each realizing, on the nearby probes, the potential
\[
        \log H-\min(t,t_s)\log Q+o(\log Q)
\]
for the forward angles. To verify this, use the selection argument
of \eqref{profileunit} with length scale $r=HQ^{-t}$ and
mass exponent $m=L(t)-2t\ge w-t>0$. Divide the indexed
occurrences on the chosen side into groups of equal cardinality
up to rounding, so each retains $Q^{m+o(1)}$ occurrences. In each part
pigeonhole the least distances to probes, capped at $r$, to a
dyadic range $[\Delta,2\Delta]$ with $Q^{m+o(1)}$ angles, where
$\Delta=r Q^{-q+o(1)}$. If $q=0$, take a singleton. Otherwise
a nearby probe has $\ell_s\le L(t)-t+o(1)$, so $q\le m$.
The number per interval of length $\Delta$ is at most
$Q^{m-q+o(1)}$ by \eqref{angcount} at the associated probe,
using an outer radius $r Q^{o(1)}$ covering the band.
We can thus apply Lemma~\ref{entropyunit} on a separated sublist
of size $Q^{q-o(1)}$ and interval length $rQ^{o(1)}$.
The kernel comparison is as for the odd list. At an endpoint
the reflected copy gives the same main term. At an internal cut
its reflection is far and is treated below.

At finitely many fixed positive depths the total integral of the
absolute cumulative count of all these sublists, relative to
their common cut as a reference point, is $o(H)$.
Indeed for a list supported in an interval of length $rQ^{o(1)}$
about the cut, first subtract a unit atom at the cut. The integral
of the absolute cumulative count is then $O(rQ^{o(1)})$ by
the integral bound from Lemma~\ref{entropyunit}, and also for
a singleton. In particular a combination of total zero contributes
$o(H)/d$ in natural logs at a probe at distance $d\ge H/4$
from the cut, by integration by parts against the log kernel.
Here $d$ can be the combined distance $\rho$ since
$|L_h'(v)|\lesssim (d(v,0)+h)^{-1}$.

It remains to choose the responses. Uniformly on the nearby probes,
for $t_s\le t_{s'}$ we have
\begin{align*}
  |S(s)|&\le \ell_s+t_s+o(1),\\
  |S(s)-S(s')|&\le
      \ell_s-t_s+2(t_{s'}-t_s)+\ell_{s'}-t_{s'}+o(1).
\end{align*}
For the first bound, within $\rho(s,c)/4$ of $\theta$ the contribution
is at most $\log(\rho(s,c)/h)+O(1)$ in natural units. This uses
the single-chunk estimate if $h<\rho(s,c)/2$, and otherwise
boundedness of the rescaled kernel. The remaining distances
out to $O(H)$ cost at most $2\log(H/\rho(s,c))+O(1)$ since
$|C|\le1$. For the difference, the parts beyond $2\rho(s,c)$
from $c$ agree up to $O(1)$ in natural units by the derivative
bound $O(d(v,0)^{-2})$ for the gradient in $(v,h)$ of $L_h'(v)$.
Within that radius use the same individual estimates with outer
scale $2\rho(s,c)$.

Consequently $|S(s)|\le L(t_s)+o(1)$ and
\[
        |S(s)-S(s')|\le 2+L(t_{s'})-L(t_s)+o(1),
\]
using $L(t_s)\le1+t_s$. With $p_s=L(t_s)-L(0)$ approximate
$S$ by a $1$-Lipschitz function of $p_s$ vanishing at zero,
to accuracy $1+o(1)$. As in \eqref{lip} take the maximum of
$-p$ and $\sup_s(S(s)-1-o(1)-|p-p_s|)$, with a uniform error
allowance. Approximate the resulting function of depth by the
mesh construction of Section~\ref{linear}. Use four lists on the
same side per selected depth. Indeed on a mesh interval of length
at most $\tau$ with increase $\Delta L>0$, choose two interior
available depths $a<b$ with $4(b-a)\ge\Delta L$, possible by
the Lipschitz constant two. Reserve four lists at each. Orient
the four at each depth with total zero, or use totals $4,-4$
or $-4,4$. This preserves the overall signed count and realizes
an increment of magnitude $4(b-a)$, doubled at an endpoint.
Greedy rounding leaves error at most $8\tau$ at each mesh point
and $18\tau$ throughout. Each chunk loses an even number of roots
since each list has odd cardinality. The reservations depend only
on the cut and the original inputs, and the signs can be chosen
for any admissible $C$ after it is known.

\subsection{Simultaneous use}
We spell out the uniformity over a growing number of cuts. For a
fixed $\tau>0$, at each forward cut require a choice of reserved
indices within $H/8$ preserving even chunk sizes, and a menu of
zero-total signings. Require that any allowed remainder function
$C$ as above admits a menu choice achieving the bound $1+20\tau$
on the nearby probes after inclusion of this correction, including
its reflection at an endpoint. For an internal cut only the
forward contribution is included locally. Require in addition that
for every menu option the integral of the absolute cumulative
signed count is at most $\eta H$ before reflection.
The least possible such $\eta$ tends to zero uniformly over the
cuts. Otherwise choose an offending cut on a subsequence and apply
the preceding proof to that very sequence, a contradiction.
There are finitely many signing choices at each fixed input.
When there are no nearby probes the empty choice suffices.

Thus the disjoint reservations can all be made before orienting
the remaining chunks. At a probe the total from all distant cuts
and their distant reflections is $o(1)\log(2/H)$ in natural
units by the spacing and harmonic summation. This is $o(\log Q)$.
The independent local corrections and the odd adjustment therefore
give an overall absolute signed log at most
$(1+20\tau+o(1))\log Q+o(\log n)$, up to the harmless constant
from the cosine product identity. Applying the two bin estimates
at their own maxima as in Theorem~\ref{linearthm} proves
Theorem~\ref{finepair} for sufficiently small $\tau$.

\subsection{Allowing nonreal roots}
\begin{cor}\label{heightgap}
Theorem~\ref{finepair} continues to hold if all angular heights
$|u_i|$ are at most $B/n$, using the projected angles and a constant
depending also on the fixed $B\ge0$.

Further, there is an absolute $C_0$ with the following property.
Let a nonempty near list have $|u_i|\le B/n$ and maximum successive
angular gap at most $G$ including both endpoints. If all other
heights are at least $C_0 G$, then
$K_2\le C_{\varepsilon,B} n^\varepsilon(1+nG)$.
\end{cor}
\begin{proof}
For the first statement project all roots and use the preceding
proof with threshold $e^{1+B}M$ for the projected polynomial.
The probe heights are at least $(1+B)/n$ for large $n$ and the
constants in the estimates can depend on $B$. By the sine comparison
in Section~\ref{dense} the original distances are bounded by the
projected ones at these probes and projection does not increase
the whole norm.

For the second statement project only the near list and call the
other roots far. If $G$ stays bounded below use the unrestricted
result, and for bounded $nG$ use Theorem~\ref{anchors}. Consider
$G\to0$, $Q=nG\to\infty$. Use the projected whole norm $M$ and
increase the angular height of the near factors alone until the
modulus of the product reaches $e^{1+B}M$, capping at $G/10$.
The far factors stay at their original real argument. The
polynomial in $t$ from the proof of Theorem~\ref{anchors} evaluated
at $t=e^{-h+\ii\theta}$ and multiplied in modulus by $e^{nh}$
dominates this mixed evaluation. Thus $h\ge(1+B)/n$ and the
original near distances are majorized.

In $m_c$ give a reflected far angle $\psi$ of height $b=|u_i|$
the modified distance $(d(c,\psi)^2+\min(b,1)^2)^{1/2}$.
Use radii at most $G$ and take $C_0\ge100$. At uncapped probes
the upper bound in \eqref{angmass} follows by Jensen in the
$t$ plane. The polynomial just used has log modulus at the
probe at least $\log M-nh$. On a circle of radius $10v$ about
that point its log modulus is at most $\log M+O(nv)$ by the
degree bound $2n$. A root with modified distance at most $v$
from $\theta$ gives a zero at distance at most $4v$ from the
probe for small $v\ge h$. Dyadic summation gives the claim.
For the lower bound and local packing, each far contribution,
up to a constant, consists of two translates of $L_b$. These
real-axis log moduli extend locally as real parts of analytic
functions with real linear coefficients and second derivatives
bounded in $|w-\theta|\le4r$ by a constant times the inverse
squared modified distance. Indeed the sine arguments have offsets
$\pm \ii b$ before halving and the derivative of the cotangent
decays for large imaginary part. The change at the shifted probe
in these real parts is $O(m_\theta(r)h^2/r^2)$ in total.
This is the same error as in the curvature argument. Thus
\eqref{angmass}--\eqref{angempty} apply at uncapped probes with
only near angles in the local counts. The supplying bands at
positive available depths consist exclusively of near roots.

Choose far signs by Lemma~\ref{poisson} with
$\delta=1-\exp(-C_0 G)$. Define $Y$ as in the proof of
Theorem~\ref{anchors}, with the parity term for the whole list.
Choose $C_0$ large enough to get $\operatorname{Lip}(Y)\le1/(100G)$.
Make chunks of \emph{odd} cardinality, with lengths between $5G$
and $20G$. Start with a number of equal chunks of the parity of
the near list, with lengths between $9G$ and $12G$. Move each
internal cut by at most $2G$ to a gap at an index of prescribed
parity. This is possible even with repetitions since every
successive gap is at most $G$. Prescribe alternating cut parities
starting at the left with zero.

Reserve even numbers per chunk using the preceding local argument.
Sign the rest of each chunk alternately. Its cumulative count $C$
exits one unit above or below its entering count. We can attain
\[
 C(\pi)=Y(\pi),\qquad |C-Y|=O(1),\qquad
       \left|\int_0^s(C-Y)\right|=O(G).
\]
Indeed keep the exit error in $[-5,5]$, preferring the negative
step when the entering primitive is positive, the positive step
otherwise. The change of $Y$ per chunk is at most $1/5$, so one
step always works. On a positive excursion a negative step lowers
the error by at least $4/5$ and a forced positive step ends below
$-3$. After a bounded number of complete chunks of the excursion,
each entering error is at most $-2$, so even a positive step keeps
$C-Y$ negative throughout the next chunk. The negative excursion
is symmetric. Partial chunks cost $O(G)$ in the integral. Redo the
last eight chunks as necessary. The required change from their
start is even and has magnitude at most $5+8/5<8$, and the repair
costs only $O(G)$.

Poisson convolution gives the same signed log integral with
$C-Y$ in place of $C$, up to a constant and $O(1)$ in natural
units. Indeed using $L_h$ in the convolution raises the heights
of the far kernels by $h$. Their signed change is $O(h/G)$
by Lemma~\ref{poisson}, since $\partial_b L_b(v)=
\mathcal P_{e^{-b}}(v)/2$ and further Poisson averaging preserves
the uniform bound. The constant density term has bounded variation
as $h$ changes.

Within a chunk $C$ takes two adjacent integer values. Across a
cut the two pairs share the cut value, so their union has diameter
at most two. This holds also under reflection about the prescribed
endpoint counts. In a symmetric integral of $L_h'$ subtract the
local constant $Y(\theta)$ without effect. The Lipschitz error
out to $O(G)$ is $O(1)$. Hence the local bounds for $S$ and its
differences are unchanged, and the primitive controls all other
distances. The same menus and simultaneous choice apply with
$H=G$. At a cut with limiting depth zero use the empty menu.
A capped probe within $G/4$ has depth $O(1/\log Q)$ and an
$O(1)$ natural-log bound by the primitive, so it satisfies the
same comparison estimates. If $\log Q=o(\log n)$ the crude
bound $O(1+\log Q)$ from the primitive and the kernel near zero
suffices without reservations.
\end{proof}

\section{A polynomial bound from an angular subset}\label{green}

The exponential in Theorem~\ref{anchors} can be replaced by a
polynomial with an absolute constant. Here the other roots can
have arbitrary angular heights, including at intermediate scales.

\begin{theorem}\label{greenbound}
Suppose a nonempty sublist has $|u_i|\le b$, with largest
successive angular gap $G$ after adjoining $0,\pi$. Write $n=D$,
$g=\max(1/n,b,G)$ and $Q=ng$. Then
\[
                 K_2(R)\le C Q^2\log^2(2Q).
\]
In particular $g=O(n^{-3/4}/\log(2n))$ suffices for a square-root
bound without any restriction on the other roots.
\end{theorem}

Put $h=1/n$. As in Theorem~\ref{anchors} use $s=e^{-h+\ii\theta}$
for $0\le\theta\le\pi$. This time keep all original heights.
With $\beta_i=\exp(|u_i|+\ii\phi_i)$, each response has log modulus,
up to an additive constant, equal to
\[
            \log|(s-\beta_i)(s-\bar\beta_i)|.
\]
Indeed use the product in the disk from Theorem~\ref{anchors}
with its original prefactor. Its norm on $|s|=1$ equals $\norm P$,
and $e^h$ times each modulus at $s$ dominates its unshifted value.
Thus it suffices to bound the signed sum up to an overall constant
by $2\log(H/h)+O(1)$, where
\[
             H=A g\log(2Q)
\]
and $A$ is a large absolute constant. We may assume $H<10^{-3}$,
since otherwise the earlier quadratic estimate \cite{D} suffices.
We take $A$ large enough that $H>10g$.

From the indicated sublist select angles separated by at least $g$
from each other and both endpoints, with remaining gaps at most
$4g$. Indeed insert eligible angles until no more fit. Any gap
longer than $4g$ has an original sublist member in its middle half.
We call the selected indices anchors. Among all other indices sign
the ones with $|u_i|>H$ using Lemma~\ref{poisson}, so their signed
Poisson kernels, including reflections with the same signs, have
supremum $O(1/H)$. The parameters in this statement are
$\beta_i^{-1}$ and $\bar\beta_i^{-1}$. For the rest, with
$|u_i|\le H$, we use a disk of radius $R_0=e^{10H}$.

\subsection{Reduction near the real radius}
We first reduce the remaining list, at a bounded cost in the signed
log sum, to points $\beta$ obeying
\begin{equation}\label{wedge}
        1\le|\beta|\le e^{4H},\qquad
        |\Im\beta|\gtrsim h+\min_{e=\pm1}|\beta-e|.
\end{equation}
The reduction uses only pairs with total sign zero and individual
replacements preserving the sign. We give details to cover multiple
roots and points exactly at a real endpoint.

For a point $\beta=e^{v+\ii\phi}$ with
$\min(\phi,\pi-\phi)<\max(v,h)/4$, use the nearer endpoint $e$.
Group by endpoint and by the ranges $0\le v\le h$, with scale $r=h$,
or $r<v\le2r$ for $r=h,2h,\ldots$ up to $H$. Each group fits in
$O(1)$ squares of side $r/100$. In each square put aside one index
if necessary for an even count. For the even count use the moment
construction of Lemma~\ref{poisson} about a point $c$ of that
square's list. The total sign is zero and the signed moments of
positive orders $j$ are at most $2(2j+1)(r/50)^j$ in modulus.

The log sum from such a square, including the conjugates, is bounded
by $O(r/(r+|s-e|))$. For $r<v\le2r$ in the group definition,
the difference from its value at $s=e$ is also $O(|s-e|/r)$
when $|s-e|\le r/4$. Indeed $|s-c|\gtrsim r+|s-e|$ and
$|s-c|\ge r/2$ by the radial distances, with the same estimates
at $\bar c$. Use the convergent log expansion in the moments.
For the difference use its derivative on the segment from $e$ to $s$,
at distance at least $3r/4$ from both centers in these groups.
Orient the even lists in order of decreasing $r$ separately at each
endpoint to keep partial sums of their values at $e$ bounded,
omitting the bottom group $0\le v\le h$ from this rule.
For each $s$ the groups with $r\ge4|s-e|$ now contribute $O(1)$
by the difference estimate and geometric summation. The rest
contribute $O(1)$ by the first estimate, including the bottom group.

For each index put aside make the replacement
\[
                \beta'=e+(e+\ii)\max(|\beta-e|,h)/\sqrt{2}.
\]
These points satisfy \eqref{wedge}, as do the unchanged points
outside the indicated angular ranges. For the upper radius use
$|\beta-e|\le (e^v-1)+\max(v,h)/4\le 2H$.
For $r<v\le2r$ the log difference vanishes at $e$ by preservation
of distance, is $O(|s-e|/r)$ for $|s-e|\le r/4$ and is
$O(r/|s-e|)$ for $|s-e|\ge 10r$. At intermediate distances it
is bounded since both radial clearances are comparable to $r$.
In the bottom group it is bounded by the same comparison using
the clearance $1-e^{-h}$ from the test circle.
There are only $O(1)$ replacements per group, so their total error
is bounded for arbitrary subsequent signs.

From these proxies and the unchanged points satisfying \eqref{wedge},
remove close pairs at a dyadic distance $\ell\asymp h$ sufficiently
small compared with $h$. Use Lemma~\ref{closepairs} with clearance
$h/2$, also testing at $\bar s$ for the reflected factors.
This costs $O(1)$ and leaves the combined list including conjugates
separated by at least $\ell$, by \eqref{wedge}. In what follows
$\beta$ refers to this remaining upper list.

\subsection{A signed product of disk factors}
Use $B_c(z)=R_0(z-c)/(R_0^2-\bar c z)$. Choose signs maximizing
\[
             \prod_{i<j}|B_{\beta_i}(\beta_j)
                        B_{\bar\beta_i}(\beta_j)|^{\epsilon_i\epsilon_j}.
\]
The signs here are unconstrained. Define
\[
    q(z)=\prod_i (B_{\beta_i}(z) B_{\bar\beta_i}(z))^{\epsilon_i},
           \qquad
    w(z)=\frac{z^2-1}{z^2-R_0^4}.
\]
A single sign flip gives, at each pole $c$ of $q$ in the disk,
\[
       |\operatorname{res}_c q|\le
       \frac{R_0^2-|c|^2}{R_0}\frac{|R_0^2-c^2|}{R_0|c-\bar c|}
             \lesssim H(1+H/\min_{e=\pm1}|c-e|).
\]
Indeed the kernel modulus in the maximization is symmetric in
$i,j$. At a pole its product over the other indices, with their
signs as exponents, is at most one by maximality. The last bound
uses \eqref{wedge}. The same argument applies to $1/q$.
Since $|w(c)|\lesssim\min(1,\min_e|c-e|/H)$, both weighted residue
bounds are $O(H)$.

On $|z|=R_0$, $|q|=1$ and $|w|=R_0^{-2}$. Thus outside disks of
radius $\ell/8$ about all zeros and poles in $|z|<R_0$, within
that circle,
\begin{equation}\label{wbound}
             |w(z)|\max(|q(z)|,1/|q(z)|)\lesssim H/h.
\end{equation}
To see this apply the proof of Lemma~\ref{residue} to $wq$ on the
closed disk with just the pole disks removed. If the maximum is
on the outer circle the estimate holds immediately. Otherwise the
Harnack disk contains no zero of $w$ by \eqref{wedge} and the
choice of $\ell$, and the same residue proof works there.
Apply it also to $w/q$.
For $d=\min(\theta,\pi-\theta)$ the test point gives
\begin{equation}\label{greenvalue}
           |\log |q(s)||\le
                 \log(H/h)+\log(1+H/(h+d))+O(1).
\end{equation}

On $R_0 e^{-H}\le|z|\le R_0$ the weight is bounded below by a
positive absolute constant. By \eqref{wbound} and reflection using
$|B_c(R_0^2/\bar z)|=1/|B_c(z)|$, the harmonic function $\log|q|$
is bounded in absolute value by $O(\log(2H/h))$ on the annulus
$R_0e^{-H}\le |z|\le R_0e^H$.
The interior gradient bound on the central circle gives
\[
    \left\|\sum_i\epsilon_i
     (\mathcal P_{\beta_i/R_0}+\mathcal P_{\bar\beta_i/R_0})\right\|_\infty
                 \lesssim H^{-1}\log(2H/h).
\]
This follows by radial differentiation, since
$R_0\partial_r\log|B_c(r e^{\ii\theta})|$ at $r=R_0$ equals
$\mathcal P_{c/R_0}(\theta)$. Contracting all parameters by
$1/R_0$ preserves the bound by Poisson averaging.

\subsection{Using the anchors}
Up to a constant the original log sum from this last list
equals $\log|q(s)|$ plus the smooth terms
$\sum_i\epsilon_i\log|(1-\bar\beta_i s/R_0^2)(1-\beta_i s/R_0^2)|$.
Use these smooth terms together with those from $|u_i|>H$.
Their signed Poisson sum $p$ on the unit circle, before the shift
$h$, is bounded in absolute value by $C_1H^{-1}\log(2H/h)$.
Define $Y(0)=0$ and
\[
               Y'(\theta)=\eta/\pi-p(\theta)/(2\pi),\qquad
               \eta=n\bmod 2.
\]
Take $A$ sufficiently large to give $\|Y'\|_\infty\le1/(16g)$,
using $\log(2H/h)=O(\log(2A)\log(2Q))$.
Each conjugate pair contributes its sign to the integral
of $p/(2\pi)$ on $[0,\pi]$. Thus $Y(\pi)$ has the parity of
the anchor count, and Lemma~\ref{walk} gives the required total
sign $\eta$ and primitive bound $O(g)$.

Temporarily replace each anchor kernel $L_{h+|u_i|}$ by $L_{h+g}$,
and increase the shift of the smooth terms from $h$ to $h+g$.
The smooth change costs $O(1)$ up to an additive constant by
$\partial_v L_v=\mathcal P_{\exp(-v)}/2$ and Poisson averaging.
The signed sum of these modified terms, anchors included, differs
from a constant by $O(1)$, by the two integrations by parts of
Theorem~\ref{anchors} at height $h+g$.

The reflected anchor angles are separated by at least $g$ on
the circle. For angular distances $u\ge g/3$ undoing the anchor
change costs $O(g^2/u^2)$ per term by the formula for $L_v$.
These costs sum to $O(1)$. There is at most one closer term.
It costs at most $\log(g/h)+O(1)$ and can occur only if
$d\ge2g/3$. In that event the second logarithm in
\eqref{greenvalue} is at most $\log(H/g)+O(1)$. Otherwise
it is at most $\log(H/h)+O(1)$. Combining all estimates gives
the required $2\log(H/h)+O(1)$ bound up to one constant independent
of $\theta$. This proves Theorem~\ref{greenbound}.

\section{Signed groups with prescribed signs}\label{signunits}
The next construction permits a later change to a partition whose
signs are already fixed. Write $\log^+ u=\max(0,\log u)$.
In this section all implicit constants may depend on fixed density
parameters.

\begin{lemma}\label{weakunit}
In an interval of length $l$ take at least $cN$ disjoint indexed
pairs of real points with individual signs $+,-$ in each pair,
separations within each pair at most $C l/N$, where $N\to\infty$.
Let $X$ be a set of complex probes. Suppose their distances to the
points are at least $c l/N$, and, for every $z\in X$ and $u>0$,
at most $C Nu/l$ of the given points are within $u$ of $z$.
For every fixed $\delta>0$ and either choice of $a=\pm1$, there is
a sublist $J$ with original signs $\sigma_j$ of total $a$ and
\begin{equation}\label{weakvalue}
 \left|\sum_{j\in J}\sigma_j\log |z-x_j|
       -a\log\max(l,|z-x_0|)\right|
        \le C_\delta+\delta\log^+\frac{l}{d(z,J)}
                         \qquad(z\in X),
\end{equation}
where $d(z,J)=\min_{j\in J}|z-x_j|$ and $x_0$ is the midpoint.
After subtracting an atom of mass $a$ at $x_0$, the integral of
the absolute cumulative signed count is at most $C_\delta l$.
\end{lemma}

\begin{proof}
Rescale to $[0,1]$. Use the first point of each pair as its
representative. In a $B$-ary subdivision, stop an occupied cell
if its distance from $X$ is at least twice its length, or at
the last level, whose cell length is in $[1/N,B/N)$. Empty cells
fail. Every stopped cell of length $v$ contains at most $C' BNv$
representatives. Indeed, unless it is the root cell, its parent
has a probe within three parent lengths. For the root cell we
can first discard all but $\lceil cN\rceil$ pairs. Thus the union
of the stopped cells has length at least $c'/B$.

We give the variant of the tree argument of Lemma~\ref{entropyunit}
needed here. Use a small $\gamma>0$, an integer $m\ge 10$, and a
large multiple $B$ of $m$, chosen in that order.
Keep a subtree terminating in stopped cells, in which at each
branch at least $q=\lceil\gamma B\rceil$ children are available
or one child is retained at the expense of a skip. Require on
\emph{every prefix} of length $k$ the bound
$C_B+3\gamma k$ on the number of skips.
To see existence, run a random walk adding independent
Bernoulli variables of parameter $(q-1)/B$.
If the selection fails at a node with a given prefix of skip
counts, the fraction of stopped length below it is at most
the probability that this walk, continued from that count, ever
exceeds the allowed budget up to the last level.
In fact every child fails with the additional skip and at most
$q-1$ children can succeed without it. The inductive bound with
the additional skip is the larger one. Use it on at most $q-1$
children and the ordinary bound on the others. At an already
violated budget use one, and at an empty cell use zero.
A stopped cell always succeeds within budget. At the root the
probability is $<c'/B$ for $C_B$ sufficiently large, by an
exponential binomial bound summed over $k$.
This proves the claim.

As in Lemma~\ref{entropyunit}, at each branch separate child
indices by at least $m$, retaining at least $\gamma B/(2m)$
available children. Use Lemma~\ref{densityunit} on their left
endpoints with scale $m/B$ and density parameter $\gamma/2$.
Keep only its nonzero labels. A skip uses label one. At a stopped
cell take either member of one represented pair so its sign is $a$
times the product of the labels along the path. Before this last
displacement the cumulative estimate of Lemma~\ref{entropyunit}
holds at every subtree in its own coordinates with a bound
depending only on $\gamma$. The displacements cost at most
$O(1)$ more in the original integral, by disjointness of the
stopped cells and their minimum length.

Here are details for the potential estimate. First use the
representatives. At a stopped cell of length $v$, a represented
atom is at distance at least $c_B v$ from every probe by the
stopping rule and the minimum distance assumption. In its own
coordinates the terminal approximation thus costs $O_B(1)$.
At an internal node follow just the child within $2/B$ of the
probe in normalized coordinates if one exists. For the other
children use their left endpoints, with error bounded by
$O_\gamma(1+\log(B)/m)$ by the cumulative estimate and harmonic
summation. Use the surrogate clipped at $1/B$ for the near
endpoint. As in Lemma~\ref{entropyunit}, the total error at this
node before descending is at most
\[
      O_\gamma(1+\log m+(\log B)/m)
\]
on a branch and at most $\log B+O(1)$ at a skip.
This uses only subtree masses and the integral estimate and so
applies also with different stopping depths. A path followed
for $k>0$ edges has a selected representative within $3B^{-k}$
of the probe. Thus $k\log B\le \log^+(1/d)+O(1)$ for the minimum
representative distance $d$. The prefix bound gives a coefficient
of $\log^+(1/d)$ at most
\[
 3\gamma(1+O(1/\log B))
       +O_\gamma\big((1+\log m)/\log B+1/m\big).
\]
It can be made smaller than $\delta$.

Finally moving the representatives to the actual members costs
$O_B(1)$ in total at every probe. For explicit verification, in
a band of distances $[r,2r]$, $r\ge c/N$, every relevant terminal
cell has length $O_B(r)$ and meets an interval of length $4r$.
There are $O_B(1)$ such cells of length $\ge r$, and for smaller
ones take the ancestors of length in $[r,Br)$ if $r\le1$.
Only a bounded number meet the interval. From these ancestors
there are at most $O_B((1+Nr)^\alpha)$ terminal descendants
since at each level there are at most $2B/m$ retained children,
where $\alpha=\log_B(2B/m)<1$. For $r>1$ the root gives the
same bound directly. Each displacement changes the log by at most
$O(1/(Nr))$, using comparability of the old and new distances
by the minimum distance hypothesis. Summation in dyadic bands
gives the claim and changes the minimum distance by at most a
constant factor. Replacing the reference endpoint in the clipped
logarithm by the midpoint costs at most $\log(3/2)$ by the triangle
inequality in the unit interval.
\end{proof}

\section{A power saving for arbitrary roots in the interval}\label{realstrict}

\begin{theorem}\label{strict}
There are absolute constants $\kappa>0$ and $C$ such that, when
all $n=D$ root occurrences are real and in $I$,
\[
                          K_2(R)\le C n^{1-\kappa}.
\]
\end{theorem}

The main issue is that the locations needing correction are now
unknown before we choose a partition. We first bound the positive
extremes of a signed log. Both signs will be controlled in the
interior. A one-sided estimate at the ends will suffice.

\subsection{The initial signed sum}
Use the circle, heights $h=h_\theta$, angular kernel $L_h$,
distance $\rho$ and mass $m$ of Theorem~\ref{finepair}.
Reserve the following groups before the new construction. All
asymptotic statements may use a subsequence of any sequence
$n\to\infty$, as in Section~\ref{linear}. Let $T=\log n$.
At each endpoint $c=0,\pi$ use $H=1$ and $Q=n$ in the angular
pressure argument, on probes within a fixed small radius of $c$.
Use the limiting profile
\[
        L(t)=\lim \log_n(n^{2t}m_c(n^{-t})),
             \quad 0\le t\le w
\]
with $w$ the limiting maximal depth as before. For an empty neighborhood
use depth zero and no reservations at that endpoint. The pressure
bounds apply first at positive depths and extend by continuity
to zero, where $L(0)=1$ directly. With
$d_c=\max(0,-\log_n\rho(s,c))$ and $\ell=\log_n(1/h)$ they give
\begin{equation}\label{strictprof}
        \ell+d_c\le L(d_c)+o(1),\qquad
        1\le L(d_c)\le1+d_c .
\end{equation}
Clip limiting arguments at $w$ if necessary. At every available
positive depth there are the same supplying bands as in that proof.
Use the four-list zero-total choices there, with reflection, to
add $T(L(d_c)-1)$ to the signed sum up to $\zeta T+o(T)$, for any
fixed $\zeta>0$. Use the increasing target $L-1$ itself in the
mesh rounding. At the other endpoint and outside the fixed
neighborhood the change is $o(T)$ by the cumulative bound.
When $n$ is even reserve also a signed list of total $-1$ with
potential $o(T)$ as in the odd removal in Section~\ref{realpair}.
We can restrict the last reservation to indices $0\bmod 8$ and
the endpoint reservations to indices $4\bmod8$ in the ordered
forward list, since each supplying band on a side is a consecutive
string of unbounded length. For the total $-1$ selection take
the indicated indices before the distance pigeonhole.
Thus in every forward interval at least three quarters of the
indices up to an absolute additive constant remain.

The remaining number is odd. Sign in forward order alternately
starting and ending with $+1$, and put $D_0=C-1/2$ on $(0,\pi)$
for this cumulative count $C$. Extend $D_0$ by odd reflection.
Then $|D_0|=1/2$ almost everywhere. The distributional derivative
is the signed reflected list less one atom at each endpoint,
including when roots themselves are at the endpoints. The signed
log from this list is
\[
       S_0(s)+L_h(\theta)+L_h(\theta-\pi),
       \qquad
       S_0(s)=\int_{-\pi}^{\pi} D_0(\theta-v)L_h'(v)\,dv .
\]
The last two kernel terms total $-T(d_0+d_\pi)+O(1)$.
For $\sigma=\pm1$ set
\begin{equation}\label{deficit}
 e_\sigma(x,v)=1-\sigma(D_0(x-v)-D_0(x+v)),\qquad
 E_\sigma(s)=\int_h^1 e_\sigma(\theta,v)\,\frac{dv}{v}.
\end{equation}
The integrand numerator lies in $[0,2]$. Uniformly
\[
                    \sigma S_0(s)=\ell T-E_\sigma(s)+O(1).
\]
Indeed the derivative kernel on the positive half differs from
$\mathbf1_{[h,1]}(v)/v$ by a bounded amount in integral norm,
by comparison near zero with $v/(h^2+v^2)$.

We shall reverse disjoint signed groups of total zero from the
alternating list. Write $S$ for $S_0$ plus their combined change.
We prove for some absolute $\alpha>0$ that
\begin{equation}\label{reduced}
          |S(s)|\le \ell T+O(1),\qquad
          |S(s)|\le (1-\alpha)T+O(1).
\end{equation}
This suffices. The remaining terms, including the reservations,
add between $(\ell-1)T$ and zero up to $2\zeta T+o(T)$, by
\eqref{strictprof}, since at most one endpoint can have positive
depth. Thus the signed logs for the entire list have range at most
$(2-\alpha+4\zeta+o(1))T$. Any constant from the cosine factors
is common to all probes. Use the two maxima, the bound $eM$ on
the shifted products and $\zeta<\alpha/8$ to get
Theorem~\ref{strict}, decreasing the saving if necessary.

\subsection{Jump locations and their lengths}
A weak jump at $(y,r)$, for dyadic $r$ sufficiently small,
means that for one $\sigma$,
\[
                   \int_r^{2r} e_\sigma(y,v)\,dv\le r/10 .
\]
A fact we use repeatedly is the following packing bound. In a
short arc $J$, at each scale take any $r$-separated weak jump
centers whose $3r$-neighborhoods are contained in $J$.
Then for either constant $b_0=\pm1/2$,
\begin{equation}\label{packweak}
        \sum_{(y,r)} r \ \lesssim\
             \big|\{v\in J:D_0(v)\ne b_0\}\big|.
\end{equation}
To prove it, extend $(D_0-b_0)\mathbf1_J$ by zero on the line in
local coordinates. Convolve with the dilates
$\psi_r(x)=\psi(x/r)/r$ of
$\psi=\mathbf1_{[1,2]}-\mathbf1_{[-2,-1]}$.
At the indicated centers the absolute result is at least $9/10$,
and within $r/20$ it is at least $1/2$ by translation of the
intervals. Plancherel and
$|\widehat\psi(\xi)|\lesssim\min(|\xi|,1/|\xi|)$ give the bound
by summing the squared norms over dyadic $r$. This also bounds
the sum of the lengths of fixed dilations of these intervals up
to a constant depending on the dilation. We can always use maximal
separated subsets to cover all centers at a scale by their
$r$-neighborhoods. On the whole circle the sum for separated
centers is $O(1)$ by using a finite cover by short arcs.

\subsection{Availability of both sides}
We need a density criterion only for probes with $\ell$ near one.
For these probes, on most intermediate scales the reflected root
measure, rescaled locally, is close to a constant multiple of
length. Here are precise estimates.

Put $V(x)=\log(M/|P(\cos x)|)\ge0$, with the logarithmic
singularities interpreted under integration. With normalized circle
measure $d\mu=dx/(2\pi)$ set
\[
     k_x(r)=n-\int\frac{V(x-u)}{\cosh r-\cos u}\,d\mu(u).
\]
This function is increasing and at most $n$. Poisson integration
of the individual log factors gives
\[
 U(x,r):=\log(|P(\cos(x+\ii r))|/M)
       =nr-\sinh(r)(n-k_x(r)).
\]
In particular $k_x(h)\ge 1/\sinh h$ at uncapped probes.

Fix a small window parameter $p>0$. The following assertions hold
when $h=h_x\le n^{-9/10}$, $n^{-2/3}\le R\le n^{-1/3}$ and
\begin{equation}\label{pressuretest}
              k_x(2R)\le(1+\lambda)k_x(R/2),
\end{equation}
where $\lambda>0$ is sufficiently small depending on $p$.
Write $k=k_x(R)$. For large $n$, one has $m_x(R)\le 10 kR$
and each of the four intervals of radius $pR/2$ centered at
$x\pm R,x\pm2R$ has at least $p kR/10$ reflected angles.
In particular $kR\to\infty$ uniformly.

To verify the assertions, take a violating sequence with
$\lambda\to0$. With $a$ in any bounded interval and $t$ in a
compact subinterval of $(0,\infty)$,
\[
 \frac{U(x+aR,tR)}{kR}\longrightarrow t .
\]
Indeed the pressure difference $k_x(2R)-k_x(R/2)$ controls
$\int V(x-u)R^2/(R^2+d(u,0)^2)^2\,d\mu(u)$ up to a constant.
Consequently $k_x(tR)=k+o(k)$. To handle the horizontal
displacement directly, an exterior linear term must also be considered.
We give the details below.
Taylor expansion of the reciprocal kernel gives, for each fixed
$a,t$,
\[
        k_{x+aR}(tR)=k+aB_R+o(k),\qquad
        B_R=R\,\partial_x k_x(R).
\]
The quadratic error and the change of scale are controlled by the
same pressure difference, since on these shifts the denominator
is comparable to $R^2+d(u,0)^2$. Also
$R\,\partial_r k_{x+aR}(tR)=o(k)$ by that integral estimate.
It follows, using $nR^2=o(k)$, that
\[
      0< \partial_r U(x+aR,tR)
          =(1+O_t(R^2))(k+aB_R)+o(k).
\]
The positivity follows from the sine product. Taking first
$a=\pm1$ and then arbitrarily large fixed $|a|$ with either sign
shows $B_R=o(k)$, proving the asserted convergence and also
$\partial_r U(x+aR,tR)/k\to1$.

In fact
\[
    \partial_r U(x,r)=\tfrac12\sum_\psi
                 \frac{\sinh r}{\cosh r-\cos(x-\psi)}.
\]
At $r=R$ this bounds $m_x(R)$ by $10kR$ for large indices.
The measures $(kR)^{-1}\sum_\psi\delta_{(\psi-x)/R}$ using nearest
lifts have bounded mass on compact sets and bounded integrals of
$(1+u^2)^{-1}$. On each fixed compact interval in $u$ the rescaled
derivative kernel tends to $t/(t^2+(a-u)^2)$.
The tails outside $|u|\le B$, for $B>2(1+|a|+t)$ fixed, contribute
in the limit superior $O(t/B)$, by comparison with the derivative
at $x,BR$ divided by $k$, which tends to one. Thus each vague limit
has Poisson integral one with this unnormalized kernel, at every
$a,t$. Letting $t\downarrow0$ against compactly supported smooth
functions identifies the limit as $du/\pi$, using the weighted
integrability for the tails. This proves the four count assertions.

\subsection{Where to change signs}
We specify a class of changes and estimate their effects before
choosing the constants. The scale $R$ runs over $2^{-jL}$ in
$[n^{-2/3},n^{-1/3}]$ with $L$ a large fixed integer. Fix a
large constant $B>20$ and then $M_1>100B$. Use centers
$c\in[M_1R,\pi-M_1R]$ and the two endpoints. An eligible center
has all the following properties.
\begin{enumerate}
\item For one sign $\sigma_c$ it has
$\int_0^{M_1R} e_{\sigma_c}(c,v)\,dv\le \tau R$, where $\tau$
is a small constant.
\item There is a probe within $\rho(s,c)\le R$, and for some
$k$ with $kR\ge n^{1/6}$, $m_c(R)\le 100kR$ and each of the
four arcs of radius $pR$ at $c\pm R,c\pm2R$ contains at least
$p kR/10$ angles. Here $p$ is small and fixed.
\end{enumerate}
On a given scale any two such centers on the circle (including
reflections) within $M_1R/2$ have the same sign and are at
distance at most $2\tau R$. Indeed compare $D_0$ on the common
left portion to fix the sign, then on the intervening interval.
Thus choose a maximal collection at separation $M_1R/2$ on the
forward half, using both eligible endpoints, and reflect.
Every eligible center is within $2\tau R$ of a chosen one.
These selected centers are weak jumps.

At each chosen center $c$ use the four indicated arcs, taking
reflected copies at the reflected centers and just two forward
arcs at an endpoint. In each arc retain a signed list from the
current alternating signs with total $-\sigma_c$ for the inner
two arcs and $\sigma_c$ for the outer two arcs. We then reverse
all these signs. All choices are made on the original alternating
list, and the indices used must be disjoint. We next describe
the construction of the lists. In particular we keep the changed
signs away from smaller jump locations.

Call a weak jump $(y,r)$ relevant if there is a probe within
$\rho(s,y)\le r$. Fix a small $a>0$, say $a=1/100$.
In a chosen arc exclude the $(10B)r$-neighborhoods of all relevant
weak jumps with dyadic $r\le uR$, where $0<u<p/(100B)$ is fixed.
Every such neighborhood meeting the arc has its center, with its
$3r$-neighborhood, within the concentric arc of radius $2pR$.
The total length needed to cover the exclusions is $O_B(\tau R)$
by \eqref{packweak}, since $D_0$ is constant there except on a set
of measure at most $\tau R$. To obtain this cover use maximal
$r$-separated centers at each scale and increase the covering
radius to $(10B+1)r$.

There are at most $O_B(k\tau R)$ original angles in those
covering intervals. Indeed for each center take its nearby probe.
Use \eqref{angcount} at that probe with outer radius $20R$,
using $m_\theta(20R)\lesssim kR$ by comparison with $m_c(R)$,
and inner radius $(10B+3)r$. These radii include the probe height
as required. Take $\tau$ sufficiently small to lose at most
$p kR/1000$ indices. Every chosen arc before exclusions contains
$\gtrsim pkR$ alternating occurrences even after the preliminary
reservations. Pair consecutive such indices within the arc, and
discard a pair if either member is excluded. At least $c_1pkR$
pairs with opposite signs and separation $\le C_1/k$ remain,
for absolute $c_1,C_1>0$, since the sum of the lengths of these
disjoint pairs is at most $2pR$. Whenever $2^{-L}\le u$, the
exclusions make all retained lists disjoint across scales.
The parity and count requirements after reversal hold since the
four totals add to zero, as do the two forward totals at an endpoint.

Apply Lemma~\ref{weakunit} in each of the four arcs with
$l=2pR$ and $N=k l$, using probe coordinates $\theta+\ii h$
in nearest local lifts. Its input constants can be taken absolute.
In fact a disk of radius $v\le R$ at a probe touching this arc
contains $O(kv)$ indices by \eqref{angcount}, again with outer
radius $20R$. For larger radii use the count after restricting
to a fixed multiple of $kl$ pairs. This also proves the minimum
probe distance hypothesis. Choose a fixed small $\delta>0$ for
Lemma~\ref{weakunit}. Switching to $L_h$ from the planar logarithm
changes the bounded errors in the lemma by $O_\delta(1)$, by
subtracting the smooth kernel difference at the midpoint and using
the integral estimate. Use lifts at distance at most $3\pi/2$
from the arcs.

\subsection{The cost of a change}
Denote the contribution to $S-S_0$ of the four reversed lists
at $(c,R)$ on the full circle by $J_c(s)$, including a reflected
center as its own term and counting an endpoint just once.
Let $d_c^*$ be the least $\rho$-distance from $s$ to any selected
angle in the four lists. We give estimates with absolute constants
unless parameters are indicated.
\begin{enumerate}
\item If $\rho(s,c)\le aR$, then
$\sigma_c J_c(s)$ lies between $-4$ and $-1$ for sufficiently
small $p$ depending on $\delta$. Indeed the value with unit
atoms at the four midpoints at $\theta=c,h=0$ is
$-4\log2+O(R^2)$ after multiplication by $\sigma_c$. Moving the
probe by at most $aR$ changes this by at most $1/2$ for small $R$,
and the cumulative estimate bounds the change from spreading
the atoms by $O_\delta(p)$.
\item If $aR<\rho(s,c)\le BR$, the change is bounded in absolute
value by
\[
              C_{\delta,p,B}+8\delta\log^+(R/d_c^*).
\]
This is \eqref{weakvalue}, since the four coefficients add to
zero.
\item If $\rho=\rho(s,c)>BR$, then
\[
           |J_c(s)|\lesssim R^2/\rho^2+C_\delta p R/\rho.
\]
For the midpoint atoms use cancellation of mass and first moment
and the second derivative bound for $L_h$. For the error use
the integral bound.
\end{enumerate}
For a probe the total absolute contribution in the last case
is at most
\begin{equation}\label{farfee}
           O(1)+C_2(B^{-1}+C_\delta p)E_\sigma(s)
\end{equation}
for \emph{either} $\sigma$, with $C_2$ absolute.
Indeed for $d(c,\theta)\le2h$ use \eqref{packweak} over an arc
of length $O(h)$ to obtain $\sum R=O(h)$, using the global bound
if $h$ is large. Centers farther than a fixed small constant
also cost $O(1)$ by the global bound. For the rest take dyadic
bands $v<d(c,\theta)\le2v$ on each side separately, with
$d(c,\theta)>2h$. The $3R$-neighborhoods fit between distances
$v/2$ and $3v$, and in fact between $\max(h,v/2)$ and $3v$.
Thus $\sum R/v$ there is bounded by an absolute constant times
the deficit integral on that enlarged band by \eqref{packweak},
choosing $b_0$ equal to the constant preferred by $\sigma$ on
that side. The enlarged bands have bounded overlap. This proves
\eqref{farfee}.
Fix the desired polarity $\sigma$ at a probe. Call a selected
center local if $\rho(s,c)\le BR$. At most one center per scale
is local. In the first case with $\sigma_c=\sigma$ we gain at
least one. Denote the number of these cases by $N_\sigma(s)$.
We bound the possible costs at the other local centers using
the same deficit as in \eqref{farfee}.

Ignore for now scales with $h>\sqrt\tau R$. There are only
$O_{\tau,B}(1)$ such local scales since $h\le BR$, and the
displayed bounds give $O_{\tau,B,\delta,p}(1)$ cost in total.
For a center of the first case with the wrong sign, the
deficit on $[R,M_1 R/2]$ can be made arbitrarily large by choosing
$M_1$ large, since the translated step has wrong orientation
there and the integral of the exceptional portion is at most
$O(\tau)$. In the second case $d(c,\theta)\ge aR/2$ for small
$\tau$. Thus on $[\sqrt\tau R,aR/4]$ both samples in
\eqref{deficit} are on the same side of $c$, and
\[
       \int_{\sqrt\tau R}^{aR/4}
                   e_\sigma(\theta,v)\,\frac{dv}{v}
               \ge \log\frac{a}{4\sqrt\tau}-O(\sqrt\tau).
\]
These intervals across distinct local scales are disjoint if
$2^{-L}M_1<\sqrt\tau$. They pay for all wrong signs and for
$C_{\delta,p,B}$ in the second case with at most $E_\sigma(s)/8$
by taking $M_1$ large and then $\tau$ small.

To pay for the potentially unbounded logarithm at a center of the
second case, consider all dyadic $r$ with
$d_c^*\le r\le uR$. A weak jump at $(\theta,r)$ would be relevant,
since $h\le d_c^*$, and would have excluded the nearest selected
angle. Thus the deficit on each $[r,2r]$ is at least $1/20$.
The dyadic ranges in this argument are disjoint for successive
local centers. Indeed if $R'<R$ is another local scale, then
$R'\le uR$. Its selected center is a relevant weak jump within
$BR'$ of $\theta$. The exclusions at the larger center force
$d_c^*>R'$. Consequently the sum of the terms
$8\delta\log^+(R/d_c^*)$ is at most
\[
       C_3\delta E_\sigma(s)
                +8\delta\log(4/u)\cdot
                           \#\{\text{centers of the second case}\}
\]
with an absolute $C_3$. Include the constant per center in the
previous payment before choosing $\tau$.

The choices of constants can be made in the following order.
First make $\delta$ small, then $B$ large and $p$ small, so the
coefficient of the deficit in \eqref{farfee} and $C_3\delta$
are each at most $1/8$, and the first-case gain holds. Next choose
$u$, then $M_1$ sufficiently large, $\tau$ sufficiently small
and $L$ sufficiently large for all the preceding conditions.
In particular the implicit constants of Lemma~\ref{weakunit}
are independent of $p,B,M_1,\tau,u,L$.
Combining these estimates gives
\begin{equation}\label{afterflip}
       \sigma S(s)\le \ell T-\tfrac12 E_\sigma(s)-N_\sigma(s)+O(1)
\end{equation}
for both choices of $\sigma$. This proves the first part of
\eqref{reduced}.

\subsection{Counting gains}
If the second part of \eqref{reduced} had no fixed positive saving
there would be a sequence of probes and signs with
$\sigma S(s)/T\to1$. By \eqref{afterflip},
$\ell\to1$, $E_\sigma(s)=o(T)$ and $N_\sigma(s)=o(T)$.
There are $\asymp T$ of the selected scales $R$.
All but $o(T)$ satisfy \eqref{pressuretest} since
$\log(n/k_\theta(h))=o(T)$ and the intervals $[R/2,2R]$
have bounded overlap. For any fixed $\xi>0$, all but $o(T)$
also have
\[
                \int_0^{2M_1R}e_\sigma(\theta,v)\,dv\le\xi R.
\]
Indeed ignore $[0,\xi R/4]$ and use $E_\sigma(s)$ on the
remaining intervals, of bounded overlap and with lower ends
above $h$ for large $n$.
If $\theta$ is at least $M_1R$ from either endpoint, these facts
give an eligible center at $\theta$ of the desired sign, taking
$\xi<\tau/4$. Otherwise, except on $O(1)$ scales, it is within
$\xi'R$ of an endpoint, with $\xi'$ as small a fixed positive
constant as necessary. That endpoint is eligible. Indeed the
four smaller windows in the density test remain in the windows
of radius $pR$, the mass estimate changes by at most a factor
two, and translation of the step center costs at most $4\xi'R$
in the exceptional length. Choose $\xi'<\min(p/4,\tau/10,a/10)$.
A selected center of this sign lies within $2\tau R$ of each
eligible one, and $h=o(R)$. Taking also $\tau<a/10$ gives a gain
in $N_\sigma(s)$ on all these scales, a contradiction. This proves
\eqref{reduced} with a saving depending only on the indicated
absolute choices. The preceding subsequence argument therefore
proves Theorem~\ref{strict}.

\section{Real zeros and separated nonreal zeros}\label{realoutside}

The strict improvement extends to arbitrary real roots together
with nonreal roots beyond a small inverse power of the degree.
There is no limit on either population. The exponent in the
separation condition below is existential.

\begin{theorem}\label{allreal}
There are absolute $\alpha,\kappa'>0$ such that
$K_2(R)=O(n^{1-\kappa'})$ if each of the $n=D$ root occurrences
is real or has angular height $|u_i|\ge n^{-\alpha}$.
\end{theorem}

It suffices to rule out a sequence $n\to\infty$ with
$\log K_2(R)\ge(1-o(1))T$, $T=\log n$, and nonreal angular
heights at least $n^{-o(1)}$. Indeed in the negation of the
theorem take both exponents $1/j$ in turn, using the uniform
bound in each bounded degree. We may take subsequences freely.

The nonreal roots have distance at least $n^{-o(1)}$ from $I$.
For example the distance for height $b$ is at least $\cosh b-1$
by the sum of distances to the foci. By Theorem~\ref{awaythm}
we can sign them, up to the possible reservations below, with
log variation $o(T)$ on $I$ and total of modulus
at most one. We cannot simply discard them, since they affect
the growth of the full product.
An exterior real root has angular coordinates $(e,b)$ where
$e\in\{0,\pi\}$ and $b>0$, and gives two equal copies at that end.
Use $b=0$ for the interior list, meaning all roots in $I$,
including its endpoints.

\subsection{Probes and counts}
For each angular occurrence $\psi$ of height $b$, including
nonreal roots, replace
$L_h(\theta-\psi)$ by
\[
 L^*_{b,h}(\theta-\psi)=
  \tfrac12\log\big(2(\cosh b+\cosh h-1-\cos(\theta-\psi))\big).
\]
This is $L_h$ if $b=0$, gives the correct unshifted value for
every $b$, and is nondecreasing for $h\ge0$. Write $U^*(\theta,h)$
for the angular sum less $n\log 2+\log M$. Since
$L^*_{b,h}\le L_{b+h}$, Poisson integration gives $U^*\le nh$.
Use the first height $h$ with $U^*=1$, capped at one, so again
$h\ge1/n$. These heights will be called the basic probes.
In $m_x(r)$ replace squared angular distances by
$d(x,\psi)^2+\min(b,1)^2$.

The angular estimates \eqref{angmass}--\eqref{angempty} hold
at these probes with the modified distances. We detail the
justification. On the cylinder $L^*_{b,h}$ is subharmonic in
$(\theta,h)$, with the usual logarithmic masses for $b=0$.
For $b>0$ its Laplacian at $(v,h)$ is
\[
       \frac{(\cosh b-1)(\cosh h+\cos v)}
            {2(\cosh b+\cosh h-1-\cos v)^2}.
\]
For $0<b\le u$ small, its integral on the disk of radius $u$
about $(0,0)$ has an absolute positive lower bound by restricting
to radius $b$. Jensen on a disk of radius $8u$ at the probe
therefore bounds the number within modified distance $u\ge h$ by
$O(nu)$. For the local version, on a disk of radius $4r$ split
the terms at modified distance $10r$ as in the proof of
\eqref{angmass}. The near terms differ from
$\tfrac12\log(v^2+b^2+h'^2)$ by $O(r^2)$ at height $h'$
in the disk. The far terms have real horizontal linear part,
zero vertical derivative at height zero, and second derivatives
bounded by a constant times the inverse squared modified distance.
As before, compare with the average on the favorable side for
horizontal displacements between $r/2$ and $r$ to get the disk
bound $U^*\le C m_x(r)$ at a basic probe with $h\le r$.
The half-disk argument gives
\[
       U^*(y,v)\le C m_x(r)|v|/r
               \qquad (|y-x|+|v|\le r/2).
\]
Jensen and dyadic summation now give the lower and packing bounds.
For the empty-annulus estimate repeat the symmetric comparison
at displacements $9r/10$ to $r$ for $h\le r/2$.
The positive gain for modified distances $\le r/4$ follows from
$9/10-1/4>\sqrt5/4$ as before.

Use the same endpoint profiles $L_e$, depths $d_e$, and limiting
maximal depths $w_e$ as in Section~\ref{realstrict}, taking zero
for an empty neighborhood. All conclusions of \eqref{strictprof}
and the supplying band argument hold with the modified distances.
At a fixed positive depth a supplying band contains no nonreal
roots and can supply either interior lists, as before, or
individual exterior roots with $b=n^{-t+o(1)}$ giving
$-2\min(t,d_e)T+o(T)$ uniformly. Use whichever set supplies
the required exponent. We can leave at least three quarters of
each interior string up to an additive constant by reserving
only sparse index classes as in Section~\ref{realstrict}.
At each selected depth remove four lists, each of odd cardinality.
Only their orientations need to be decided later.

\subsection{An independent choice of the two starting signs}
Order the real roots from largest to smallest. Thus on the
interior list we use increasing angles. From each end, the
exterior order runs from larger to smaller heights.
We arrange for the alternating signs on the real list to start
with either sign at each end, independently.

If the interior list has $m=n^{1-o(1)}$ occurrences with
$|\cos\theta|\le1/2$, reserve a signed group of total one there
if needed, to make the remaining real length odd for equal starts
and even otherwise. Its signed logarithm can be made $o(T)$
on the basic probes by the odd removal argument of
Section~\ref{realpair}, with a separate sparse index class.
The alternating signs have sum of modulus at most one.
Orient the reserved group to retain this property on the real list.
The nonreal signs may be reversed together to get the required
balance for the full list.

Otherwise suppose $m\le n^{1-\nu}$ with fixed $0<\nu<1$.
For $|\cos\theta|\le2/5$,
\begin{equation}\label{centerlow}
                      h^{-1}\le n^{1-\nu/2+o(1)}.
\end{equation}
Indeed $m_\theta(r)\le 2m+n^{1+o(1)}r^2$ by the separation
of the other occurrences. Take $r$ a small constant times
$\sqrt{(1+m)/n}$ and use the lower mass estimate when $h\le r$.

Throughout, define probe heights and bin evaluations first
for $0\le\theta\le\pi$, and extend them evenly to the circle.
In particular, a modification on a forward interval applies also
on its reflection, raising the same root factors there.
The nonreal roots are tested at their unshifted real arguments
even when there is no modification of the basic heights.

In this second case we may change probes inside $|\cos\theta|<1/4$.
Choose nested closed subintervals $J_0,J_1,J_2,J_3$ there, with
$J_0$ of length $n^{-o(1)}$ and successive buffers of size
at least $n^{-o(1)}$. We specify their choice below, independently of the signs.
On $J_2$ start all terms unshifted and raise only the interior terms with forward angle in
$J_3$, including both reflected occurrences, up to the same total
log threshold or the cap. Call the resulting height $\tilde h$.
Use $\tilde h=h$ elsewhere on the forward half. Thus $\tilde h\ge h$.
In testing the two bins, use the changed evaluation on $J_2$,
and the basic evaluation elsewhere, keeping the nonreal
terms unshifted everywhere in either case. These tests still majorize the original
distances, with product at most $eM$. The points $(\theta,\tilde h)$
are called final probes. Without the change take $\tilde h=h$.

For the alternating interior list, using $L_{\tilde h}$ throughout
in its signed logarithm has error $o(T)$ on $J_2$, also if
the alternation is broken once. Indeed the terms actually left
unshifted have distances at least $n^{-o(1)}$ from these points
in angle. The kernel difference on them is $o(T)$ with total
variation $o(T)$, by monotonicity in circular distance on finitely
many arcs. The analogous error for the alternating exterior terms
is $O(1)$ by monotonicity in the exterior height. The endpoint
reservations have their previous asymptotic responses there,
since they are separated from this central region.

If a point of $J_1$ has distance at least $n^{-o(1)}$ from
all final probes in the metric $\rho$, break the alternation there.
Put all tied occurrences on one side. The two portions start
independently from the ends. On either portion take the cumulative
interior count from its own end less half the starting interior
sign, negating on the portion counted backwards. This gives the
usual forward derivative with at most a bounded extra atom at the
break and its reflection. Their log effect is $o(T)$ by the
clearance of the break and the even extension.

In this case reserve in advance two groups each of total one
up to sign and log variation $o(T)$ to adjust the final load.
If a positive fraction of the roots are nonreal, take two there
before signing the others. Otherwise the earlier odd removal
works for a positive fraction of interior roots, and two individual
exterior roots suffice if a positive fraction are exterior at one
end. Indeed if $w_e=0$ their log variations are $o(T)$, and if
$w_e>0$ Jensen at a deepest probe leaves a positive fraction
with height bounded below. For the interior reservations
we may use a positive fraction with $|\cos\phi|>1/2$,
since $m=o(n)$. Use two sparse index classes and the basic
counts there. The changes in testing these groups on $J_2$
cost $o(T)$ by the integrated cumulative bound, since their
support on either side has fixed clearance from $J_2$.
One may take the groups on a single side with positive fraction.
The two alternating portions have total of modulus at most two.
The remaining nonreal list has total of modulus at most one.
The two additional signs suffice for balance by parity.
For instance a combined total of magnitude three is odd and
can be reduced to one.

\paragraph{A central group when no break is available.}
If there is any central subinterval (in $|\cos\theta|<1/4$) of length $n^{-o(1)}$ is free of interior
roots, take all four intervals within it, so $\tilde h=1$ on
$J_2$ and the break works. Otherwise, passing to a subsequence,
every such interval of a fixed small length contains at least
$n^\delta$ interior roots for some $\delta>0$, by the bound on
the largest gap. We can arrange that $J_0$ and $J_3$ each contain
$n^{\mu+o(1)}$ interior roots for some $\mu>0$. Indeed use
concentric intervals around $\pi/2$, take simultaneous limits of
the log counts to base $n$ at rational radii, and approach a
continuity point of the resulting monotone function from both
sides. Take the radii to their limits sufficiently slowly.
All the choices are in a fixed central subinterval.

Suppose no break works on any further subsequence. For some
$\lambda>0$ every point of $J_1$ is then within $n^{-\lambda}$
of a final probe. Write $N$ for the count in $J_3$. The unshifted
log contribution $f$ of the other roots, with $\log M$
subtracted, extends from $J_2$ as a real analytic function,
holomorphic in a complex neighborhood of radius $n^{-o(1)}$,
with each fixed positive derivative bounded by $n^{1+o(1)}$ on
a smaller such neighborhood. This follows by the buffers and
the height assumption, using the complex logarithms of the
positive analytic squared distances, with the branch real on
the real axis. Large exterior heights cause no increase in
the derivative bounds.

Here we detail the bound needed on $f$. On any interval of
length $r=n^{-\epsilon}$ in $J_1$, $0<\epsilon<\lambda/2$
fixed, approximate $f$ by its Taylor polynomial at the midpoint
of fixed degree $p>2/\epsilon$. The error is $o(1)$ on the
complex disk of radius $2r$. The real average of $f$ on that
interval is at most $O_\epsilon(NT)$ by the norm bound and
integrability of the $N$ remaining logarithms. On the projections
of the indicated nearby probes, $f\ge -O(N)$ because each of
the $N$ lifted log distances is bounded above and the total
reaches the threshold. The projections inside the interval
form an $O(n^{-\lambda})$ net there, using interior points for
the two ends. If $B$ is the polynomial's
real sup norm then the minimum is at least $-C N-o(B)$ by the derivative bound for fixed degree after
rescaling. Its average absolute value is therefore
$O_\epsilon(NT)+o(B)$. Equivalence of norms in fixed dimension
gives $B=O_\epsilon(NT)$, also bounding the modulus on the
indicated disk up to a fixed factor.

Add $\Re f$ to the logarithms of the $N$ ordinary interior
factors at $\cos(\theta+\ii v)$. This subharmonic sum is at
most zero on the diameter and $O_\epsilon(NT)$ on the disk.
In the central part the half-disk bound is
$O_\epsilon(NT|v|/r)$. At final probes with projection within
$r/8$ of $J_0$ and $\tilde h\le r/8$, choose the interval
centered at that projection. The sum there equals
$1+O_\epsilon(NT\tilde h^2/r^2)$ by the real Taylor coefficients
of $f$ and the disk bound. Hence
\[
       \tilde h^{-1}\lesssim_\epsilon NT/r,\qquad
       \#\{i:\phi_i\in J_3,\ d(\theta,\phi_i)\le u\}
                         \lesssim_\epsilon NTu/r
              \quad(\tilde h\le u\le r/8),
\]
where the count follows by Jensen at the probe on a circle
of radius $4u$. For probes with $u>r/8$, use the trivial count. Thus probes that see a
point of $J_0$ at distance $\le u$ satisfy the same count at
all $u\ge\tilde h$.

Letting $\epsilon$ tend slowly to zero gives the bounds
$n^{\mu+o(1)}$ for inverse heights near $J_0$ and
$n^{\mu+o(1)}u$ for these counts. Apply the odd removal proof
to a sparse index class in $J_0$, with effective size
$n^\mu$ and the final probes. Indeed a dyadic class of least
distances $\Delta$ to probes retains $n^{\mu+o(1)}$ points,
and the count bound gives $\Delta^{-1}n^{-o(1)}$ separated
locations if $\Delta$ is polynomially small. Thus the parity
group is available with signed log $o(T)$ as in the first
case. Its support is entirely in $J_3$, as required for the
modified evaluations.

\subsection{The remaining endpoint terms}
For each end choose its starting sign $\eta_e=\pm1$, and let $N_e$
be the remaining exterior count there. Its exterior signs
$\epsilon_j$ alternate starting with $\eta_e$ in order of
decreasing $b_j$. Set $a_e=\eta_e(-1)^{N_e}$.
The derivative description of the interior list now has endpoint
terms $a_e L_{\tilde h}(\theta-e)$, since $a_e$ is the starting
sign of the interior alternation at that end. This remains true
at coincidences by using the ordered occurrences. Use the
piecewise $D_0$ described above if there is a break. In the
unbroken case the signed residual list on the real line is
alternating throughout, and on the forward interval $D_0$ is the
cumulative count of the interior signs less $a_0/2$.
Define $t_j=T^{-1}\log^+(1/\sqrt{2(\cosh b_j-1)})$.
Up to constants independent of the probe, the endpoint term
together with the exterior signed sum at that end is
$-T f_e(d_e)+O(1)$ with
\[
             f_e(t)=a_e t+2\sum_{j=1}^{N_e}\epsilon_j\min(t,t_j).
\]
Indeed $L^*_{b,h}$ has the form
$\tfrac12\log(r^2+\lambda^2)$ with
$r^2=2(\cosh h-\cos(\theta-e))$ and
$\lambda^2=2(\cosh b-1)$. Replacing this by
$\log\max(r,\lambda)$ costs a bounded amount in total since the
error has bounded variation in $\lambda$ and the signs alternate.
Clipping $\log r$ at zero and replacing the clipped value by
$-Td_e$ costs $O(1)$ by the same alternation, or by the slope
bound below. The central modification of the exterior terms costs $O(1)$ as noted above.
The slopes of $f_e$ have modulus one, since away from breakpoints
they equal $\eta_e-2\sum_{t_j<t}\epsilon_j$.
Pass to a limit of these $1$-Lipschitz functions for the choice
$\eta_e=1$. The other choice negates the limit. The parity list
in the central interval affects no exterior signs, and when using
a break the two preliminary lists are fixed before this step.

Put $A_e(t)=1+t-L_e(t)\ge0$. There exists a function $F_e$ with
$F_e(0)=0$, $|F_e(t)-F_e(s)|\le |L_e(t)-L_e(s)|$ and
\[
                         |f_e(t)-F_e(t)|\le A_e(t)
                   \qquad (0\le t\le w_e).
\]
Indeed $t-s\le A_e(t)+A_e(s)+L_e(t)-L_e(s)$ for $s\le t$.
Take the supremum over $s$ of
$f_e(s)-A_e(s)-|L_e(t)-L_e(s)|$ as in \eqref{lip}.
We will choose the common sign of $f_e,F_e$ independently at
each end below. Use the endpoint menus for the correction
$TF_e$ on that side. The same four-list choices with reflection
work for the individual exterior roots as well.

For precision, the menus may have mesh tending to zero sufficiently
slowly and hence errors $o(T)$. One can choose them before passing
to the limits of the two $f_e$, since at each fixed mesh the
approximation works for every target Lipschitz in $L_e$ vanishing
at zero. Use diagonal selection over the meshes to keep the total
errors $o(T)$, including the errors for exterior individual
responses on the central region. The sparse index restrictions
persist for all meshes. For exterior bands ensure disjointness
from the preliminary flat lists whenever those are needed, using
the macroscopic exterior roots at ends with $w_e>0$.

\subsection{Excluding a saturated interior contribution}
Use the reversals giving \eqref{afterflip} with the following
changes. Use final probes in the tests for relevant weak jumps
and in \eqref{deficit}, with $\tilde\ell=\log_n(1/\tilde h)$.
Use all scales $R=2^{-jL}$ between $(\log n)^2/n$ and $1/\log n$,
and only forward centers at least $M_1R$ from both ends
with their reflections. In the case of \eqref{centerlow} also
exclude centers with $|\cos c|\le1/3$. In the eligibility condition use the modified mass,
require the counts in the four windows from \emph{interior} angles,
and replace $kR\ge n^{1/6}$ by $kR\ge\log n$.
All arguments through \eqref{afterflip} remain valid. Indeed
the proof uses the count estimate at a basic probe with the same
projection and no larger height, and the number of pairs still
tends uniformly to infinity. At a break the alternating strings
can be paired separately at a loss of only two indices. For an
eligible center close to a final probe the required mass comparison
still holds by the modified distance definition.
The gains are needed only outside this
excluded region with a fixed margin. On $J_2$ the actual changes
from all reversals total $O(1)$ by the distant estimates and
\eqref{packweak}, since their centers stay at fixed distance.
Here using zero height instead of $\tilde h$ makes no difference
to the bounds on the smooth kernels. Thus after the reversals,
for the integral term with the full interior kernel at the final
heights,
\[
          \sigma S(s)\le\tilde\ell T-\tfrac12 E_\sigma(s)
                                  -N_\sigma(s)+O(1).
\]
For each probe take the nearer endpoint and write $d$ for its
limiting depth, $l$ for the limit of $\tilde\ell$ and $l_0$ for
the limit of $\ell$, passing to subsequences. The full signed log,
after subtraction of a common constant and division by $T$, has
absolute limiting value at most
\[
               l+A_e(d)\le l_0+1+d-L_e(d)\le1.
\]
Equality requires $l=l_0=L_e(d)-d$ and $E_\sigma,N_\sigma=o(T)$
for a suitable sign $\sigma$ whenever $l>0$.

Suppose equality occurs with $l>d$. We show this is impossible.
The basic and final heights agree along this subsequence, after
discarding finitely many indices. When we use a central modification, \eqref{centerlow} excludes
$|\cos\theta|\le2/5$ in that case, since there $d=0$ would
require $l_0=1$.

Put $r_0$ equal to a sufficiently small constant times
$\min(1,\rho(s,e))$. Thus $r_0=n^{-d+o(1)}$,
$h=n^{-l+o(1)}$, $d(\theta,e)\gg h$, and
\[
                 m_\theta(r_0)\le n^{l-d+o(1)}
\]
by the endpoint profile and comparability at comparable radii.
Here and below the center may depend on $n$. Use any fixed
$0<\omega<(l-d)/4$ and scales
\[
                 h n^\omega\le R\le r_0 n^{-\omega}.
\]
There are $\gtrsim_\omega T$ such scales in our progression.
We justify that the four-window density test succeeds on all but
$o(T)$ of them. This time all the non-interior roots can give a smooth
linear term that must be subtracted.

Use $V$ and $k_x(v)$ from Section~\ref{realstrict} for the true
unshifted log, so the Poisson formula gives the angular sum with
kernels $L_{b+v}$, denoted by $U_P(x,v)$ after normalization.
Set
\[
   A=\sum_{\psi\ {\rm non\mbox{-}interior}}\partial_b L_b(\theta-\psi),
                    \qquad k^*(v)=k_\theta(v)-A.
\]
For $0\le v\le 2r_0 n^{-\omega}$ the difference
$U_P(\theta,v)-U^*(\theta,v)-Av$ is
$n^{o(1)}O(m_\theta(r_0)v^2/r_0^2)$ by the second derivative estimates
on the non-interior terms. Their modified
distances are at least $r_0 n^{-o(1)}$, and their squared inverse
distances sum to at most $n^{o(1)}m_\theta(r_0)/r_0^2$. Also $n r_0^2\lesssim m_\theta(r_0)$.
At $v=h$ the error is $o(1)$, whence $k^*(h)\gtrsim1/h$.
The local disk bound gives
$k^*(v)\lesssim m_\theta(r_0)/r_0$ up to twice the largest
indicated scale. Use here $U_P=nv-\sinh(v)(n-k_\theta(v))$
and $0\le k_\theta(v)\le n$ for $v\ge h$, which follows at $h$
from $U_P(\theta,h)\ge1$ and thereafter by monotonicity.
Thus $k^*$ is increasing and has logarithmic variation $o(T)$
on the range in use.

For clarity take a sequence of the displayed scales along which
$k^*(2R)/k^*(R/2)\to1$ and put $k=k^*(R)$.
The proof of the four-window estimate now applies to the
\emph{interior} derivative alone. Indeed for fixed $a,t$, $t>0$,
the contribution of all non-interior derivatives at
$(\theta+aR,tR)$ differs from $A$ by
$n^{o(1)}O_{a,t}(m_\theta(r_0)R/r_0^2)=o(k)$, and $nR^2=o(k)$.
The pressure difference controlling Taylor errors is unchanged
by subtraction of $A$. Consequently the interior derivative is
\[
             (1+O_t(R^2))(k+aB_R)+o(k),
                 \qquad B_R=R\partial_\theta k_\theta(R).
\]
It is nonnegative, so again $B_R=o(k)$.
For the non-interior terms the contribution to $m_\theta(R)$ is
\[
          O(n^{o(1)}m_\theta(r_0)R^2/r_0^2)=o(kR).
\]
The limiting interior
measure is therefore $du/\pi$ by the same Poisson calculation,
and $kR\gtrsim n^\omega$. The number of failed tests is $o(T)$,
since otherwise some failing scales would have the ratio tending
to one by the logarithmic variation bound.
As $E_\sigma=o(T)$, the counting argument for \eqref{reduced}
gives $\gtrsim_\omega T$ gains. No endpoint centers are needed
since $R=o(r_0)$. This contradicts $N_\sigma=o(T)$.

Finally, $d>0$ implies $l=l_0\ge d$, and if $d=0$ equality in
the full bound requires $l=1$. The only remaining equality case
therefore has $l=d>0$. Now $L_e(d)=2d$ forces $w_e=d$ by
$L_e(d)\ge w_e+d$. At any such probe $S_0/T$ has the same
limit as $S_0(e,n^{-w_e})/T$. Indeed outside twice the larger
of the two probe distances to the endpoint the integral kernels
differ by a bounded amount in integral norm, by the derivative
bound used in Theorem~\ref{finepair}. Inside, the cost is
$O(1)+o(T)$ since all three scales $\rho(s,e),h,n^{-w_e}$
have the same logarithmic depth.

For each end with $w_e>0$, take a subsequential limit $b_e$ of
this virtual endpoint value divided by $T$, initially using
$\eta_e=1$. This uses the unmodified alternating list after the
reserved indices have been removed. Reversing the starting sign
negates $b_e$, independently of choices at the other end. Indeed
the alternating signs in a fixed neighborhood of $e$ are determined
by this starting sign alone, since any parity list that depends on
the choice is in $[-1/2,1/2]$ in the physical variable. In the
case of a break the two flat reservations are fixed, and
$D_0$ outside the neighborhood costs $O(1)$ at the virtual
probe. Choose the starting signs and the corresponding signs of
$f_e,F_e$ so that
\[
                         b_e-f_e(w_e)+F_e(w_e)\le0
\]
at both ends. This choice precedes the local reversals.

If the positive extreme had limiting value one, then
$E_+,N_+=o(T)$ there. The actual reversals change $S_0$ by
$o(T)$ at this probe. Indeed the estimates leading to
\eqref{afterflip} bound all costs in absolute value by
$O(1+E_+)$ apart from the $N_+$ gains, each of modulus at most
four. The limiting value at that end is therefore the nonpositive
quantity just displayed. This excludes the positive extreme.
The assumed costs require a range at least $(2-o(1))T$ since
the product of the shifted factors is at most $eM$.
The negative extreme is bounded below by $-(1+o(1))T$, so this
is a contradiction and proves Theorem~\ref{allreal}.

\begin{cor}\label{realtransfer}
Let $\alpha,\kappa'$ be as in Theorem~\ref{allreal}.
If each root is real or has angular height in
$[0,b]\cup[n^{-\alpha},\infty)$, then
$K_2(R)\le e^{nb}O(n^{1-\kappa'})$. In particular the same
power saving holds with a changed constant for $b=O(1/n)$.
\end{cor}
\begin{proof}
Project only the nonreal roots of angular height at most
$b$ onto the interval at the same angles. This can only decrease the whole norm. Partition the
resulting list by Theorem~\ref{allreal}. For each bin of
degree $d$ use its polynomial in the disk as in
Theorem~\ref{anchors}. At radius $e^{-b}$ its modulus times
$e^{db}$ dominates the original bin modulus, including for the
roots left unchanged. The maximum modulus principle
and the sum of degrees prove the assertion.
\end{proof}

\section{A square-root bound at a coarser mesh}\label{strictmesh}

We now combine the choice of cuts with the power saving. This
removes the subpower loss at angular spacing $n^{-1/2}$ and
allows a small fixed increase in that spacing.

\begin{theorem}\label{strictmeshthm}
There is an absolute $\nu>0$ such that under the hypotheses
of Theorem~\ref{finepair}, if $G\le n^{-1/2+\nu}$ then
$K_2(R)=O(\sqrt n)$. One may also allow angular heights
at most $B/n$ for fixed $B$, using the projected angles.
\end{theorem}

\begin{proof}
For the real list let $H\to0$ with $H\ge G$ and $Q=nH\ge\sqrt n$.
We prove $K_2\le C Q^{1-\delta}$ for an absolute $\delta>0$.
Use the real probes of Theorem~\ref{finepair}, with the same
odd removal when needed, restricted to indices $0\bmod 8$.
In particular the remaining pairs span at most $2H$. The kernels
and pressure estimates throughout use the original root list.

We first choose cuts between pairs. On $[0,\pi]$ take targets
at equal spacings between $90H$ and $100H$, including the
endpoints, which stay fixed. Each internal target $b$ can be
moved by at most $12H$ to a cut $c$ of one of the following
kinds. Here $\lambda>0$ is a small absolute constant.
\begin{enumerate}
\item There are no remaining roots within distance $H/4$, or
there is no probe within $\rho(s,c)\le\lambda H$.
\item For all $0<r\le H$ there are at least
$c_0 m_c(H) r/H$ original angles within distance $r$,
for an absolute $c_0>0$.
\end{enumerate}

To verify the claim, if a subinterval of length $3H$ in
$[b-10H,b+10H]$ contains no remaining roots, cut at its midpoint.
It cannot be crossed by a pair. Otherwise take remaining roots
in $[b-6H,b-3H]$ and $[b+3H,b+6H]$. A cut may be made at either
root, placing it just before or after that occurrence for even
parity. If neither gives the first alternative, take the two
nearby probes. Their projected angles $x_\pm$ are separated by
at least $5H$ and their heights are at most $\lambda H$.

Let $J=[b-10H,b+10H]$. We claim that the number of original
angles in $J$ is at least a constant times $m_b(H)$.
For every original angle $\psi$ outside $J$, the second derivative
of $L_0(x-\psi)$ is
$-1/(4\sin^2((x-\psi)/2))$. On $[x_-,x_+]$ its negative is
comparable to $d(b,\psi)^{-2}$. At every point of $[b-H,b+H]$
the gain over linear interpolation of the two real values is
at least $c H^2/d(b,\psi)^2$. The change at the two shifted
probes costs $O(\lambda^2 H^2/d(b,\psi)^2)$ by the cosine formula.
Choose $\lambda$ small enough to retain half the gain. On each
inside angle the loss on average over $[b-H,b+H]$ is at most a
constant by rescaling and log integrability. The sum of the
interpolated probe logs gives the full log value $\log M+1$
after including the common normalization. The unshifted values are
bounded above by $\log M$, proving the claim. In particular the
remaining count in $J$ is comparable with $m_b(H)$ from below,
by the sparse removal and the two chosen roots. As in the interval
covering argument of Lemma~\ref{densityunit} there is a remaining
root in $J$ with count at least a fixed multiple of the remaining
population times $r/H$ for every $r\le H$. This works with
multiplicities and requires no separation. Cut at that root.
Comparison of the masses at distance at most $10H$ proves
the second alternative.

Write $T'=\log Q$ and set $\ell_s=\log^+(H/h)/T'$.
Consider the profiles $L_c(t)$ from Theorem~\ref{finepair},
taking subsequences for individual sequences of cuts. At a cut
of the second kind we have
\[
                    L_c(t)=L_c(0)+t,\qquad 0\le t\le w_c.
\]
Indeed the lower bound follows from the local count just obtained.
For $t<w_c$ take a deepest probe and use \eqref{angcount} at
outer scale $H$ and dyadic summation to obtain
$m_c(r)\lesssim m_c(H)r/H$ at $r=HQ^{-t}$, proving the reverse
bound. At either endpoint we still have
$L_c(0)\le1$, $L_c(t)\le 1+t$ and
$\ell_s+t_s\le L_c(t_s)+o(1)$ at nearby probes,
where $t_s=\log(H/\rho(s,c))/T'$ at $\rho(s,c)\le H/4$.

In each chunk sign the remainder alternately with initial sign
$\eta_j$. Keep these signs free until reserving the corrections
below. As before the cumulative count $C$ takes values $0,\eta_j$,
with zero at each cut index. Use $\eta_{\rm first}=1$ and $\eta_{\rm last}=-1$.
Choose the intervening signs to oppose the running primitive.
The last chunk can increase its magnitude by at most $124H$,
so $\int_0^x C=O(H)$. Extend $C$ oddly as before. On the forward half put $D_0=C-\eta_j/2$
in chunk $j$ and reflect oddly. It has modulus $1/2$ almost
everywhere. The piecewise constant part $C-D_0$ has jump $b_c$
in $\{0,\pm1\}$ at each cut. At $0$ its jump is $\eta_{\rm first}$, and at
$\pi$ it is $-\eta_{\rm last}$ by odd reflection. Thus both
jumps are $+1$.
Uniformly at all probes,
\[
 \int C(\theta-v)L'_h(v)\,dv
     =\int_{-H}^{H} D_0(\theta-v)L'_h(v)\,dv
                    - b_c t_s T'+O(1),
\]
using the last term only within $H/4$ of a cut. The part outside
$[-H,H]$ is bounded by the primitive estimate. Inside use oddness
and integrate the single jump explicitly. At an internal cut
with a root-free $H/4$-neighborhood the left side is $O(1)$
throughout the nearer $H/8$-neighborhood, by vanishing of $C$
there and the primitive estimate outside.

For each second-kind cut reserve the four-list menus of
Theorem~\ref{finepair} to add $b_c t_s T'$ up to $o(T')$ at the
nearby probes. This target has Lipschitz constant one in $L_c$
by the displayed equality. At the endpoints instead add
\[
                (L_c(t_s)-1)_+T'+o(T').
\]
Use no lists at first-kind cuts. The simultaneous construction
in Theorem~\ref{finepair} applies without change to these choices.
Every chunk loses an even number and one can restrict the menus
to the sparse index class $4\bmod8$ of the original list.
The menu for an interior cut supports both signs and zero.
The error $o(T')$ follows by diagonal selection of the mesh
tolerance tending to zero, with the integral error $o(H)$
per cut. In particular $T'\ge(\log n)/2$ absorbs the summed
distant errors. The odd adjustment is $o(T')$ as well.

Apply the sign reversals of Section~\ref{realstrict} to the
resulting $D_0$, with scales $R=2^{-jL}$ in
$[H Q^{-2/3},H Q^{-1/3}]$, requiring $kR\ge Q^{1/6}$.
A small window meets at most one cut, so one can pair separately
on each side at a loss of at most two indices. For the truncated
integral use $\int_h^H e_\sigma(\theta,v)\,dv/v$ for the deficit
when $h<H$, and zero otherwise. The estimates through
\eqref{afterflip} still hold with this deficit and
$\ell_s T'$. For clarity, centers at horizontal distances
larger than $H/4$ in the tail estimate now cost $O(1)$:
at each scale their separation is at least $M_1R/2$, which
alone would give a logarithmic sum. We explain the needed
cancellation below.
For this we use two choices of placement at every nonendpoint
center of a reversal. Require the same lower counts also in
windows obtained by shifting both inner midpoints by $+\xi R$
or both by $-\xi R$, with $0<\xi\le10^{-3}$. Keep the two outer
midpoints fixed. The four-window proof applies to any such fixed
finite collection of windows, by the same limiting density.
Use the original unshifted placement at an endpoint. Take $p$
small enough compared with $\xi$ after $\delta$ in the signed
unit estimate has been fixed. The packing and exclusion estimates
are the same for the new arcs. At a local probe with
$\rho(s,c)\le aR$ the change in the unit-atom estimate from
the small shifts is at most $1/10$, by the derivative bound.
The other local estimates only change by absolute constants.

The first signed moments about a nonendpoint center in the two
variants have opposite signs and are $O(R)$. Indeed the ideal
moments of the changes from the four atoms are $\pm4\xi R$
up to orientation, with error $O_\delta(pR)$ by the cumulative
estimate. By considering centers from left to right on each
scale, choose the variant opposing the running first moment.
This keeps the sum on any forward interval $O(R)$, and reflection
gives the same conclusion on every arc. The moment at an endpoint
vanishes by symmetry.

In the last case of the change estimate for $\rho(s,c)>BR$,
one may subtract the first moment times the derivative in the
source coordinate at the center. The remainder is $O(R^2/\rho^2)$
by Taylor expansion and the integral bound for the spread atoms.
The constant is absolute for $C_\delta p$ small.
Over all such centers on one scale the derivative terms sum to
$O(1/B)$ by partial summation. Indeed on the arcs where
$\rho>BR$ the derivative has supremum and total variation
$O(1/(BR))$. For centers with $d(c,\theta)>H/4$ the same
calculation costs $O(R/H)$, and the remainders there also cost
$O(R/H)$ by spacing.

For centers nearer than $H/4$ use the original proof of
\eqref{farfee}, with an extra $O(\xi R/\rho)$ term due to the
shifts if one ignores moment cancellation. Take
$\xi$ sufficiently small after the absolute
constant in \eqref{farfee} is known. This is compatible with the
choice of $p$. Thus on the near portion the original deficit charge
still works, by taking $B$ large and then $\xi,p$ small. On the
distant portion the just proved $O(R/H)$ sums to $O(1)$.
The same estimate, with $H/4$ replaced by $H/16$, shows that
reversals cost $O(1)$ in the $H/8$-neighborhood of a root-free
cut since every reversal center is then farther than $H/16$.
This proves the stated localization.

As in the counting argument for \eqref{reduced}, a sequence along
which the truncated integral including reversals approaches $T'$
in absolute value must have $\ell_s\to1$, deficit $o(T')$ and
only $o(T')$ gains. But $\log(nh)=o(T')$ then, so the pressure
test succeeds on all but $o(T')$ scales. Indeed $nR^2=o(k)$
on these intermediate scales for $k\gtrsim 1/h$, and
$kR\ge Q^{1/3-o(1)}$. The same four-window argument applies.
Thus we have a contradiction as before and a uniform strict
saving on the truncated integral. Its absolute value is also
at most $\ell_s T'+O(1)$.

At a first-kind cut without nearby probes the jump costs only
$O_\lambda(1)$ and at a root-free cut the total is already bounded
in the smaller neighborhood. At a second-kind cut the jump has
been canceled up to $o(T')$. At an endpoint the remaining
contribution is between $(\ell_s-1)T'$ and zero, up to $o(T')$.
Thus the full signed sum ranges from at least $-(1+o(1))T'$ to
at most $(1-\alpha+o(1))T'$ for some absolute $\alpha>0$.
This yields the claimed $O(Q^{1-\delta})$ for some $\delta>0$,
by the same subsequence argument as before. Set $H=n^{-1/2+\nu}$
with $0<\nu<1/2$ small enough that $(1/2+\nu)(1-\delta)\le1/2$.
For roots of the stated
heights project all angles as in Theorem~\ref{mesh}. Evaluate each
of the resulting real bin products at angular height $B/n$.
These moduli dominate the original ones and cost at most a factor
$e^B$ together by the ellipse bound. The projected whole norm
does not increase.
\end{proof}

\section{Returning from projected angles}\label{transfersection}

For nonzero heights we need a comparison that uses cancellation.
Lifting all the factors at once can cost an exponential
when the height exceeds $1/n$. We instead lift only a signed
logarithm, keeping the unsigned growth estimate separate.

Use the kernels
\[
 L^*_{b,h}(v)=
 \tfrac12\log\big(2(\cosh b+\cosh h-1-\cos v)\big),
               \qquad L^*_{0,h}=L_h .
\]
A root $\cos(\phi+\ii b)$ contributes
$L^*_{b,0}(\theta-\phi)+L^*_{b,0}(\theta+\phi)-\log2$
to the log modulus at $\cos\theta$. Both kernels increase
with $h\ge0$.

\begin{lemma}\label{lifting}
Let $0<a\le H\le 1/100$ and $0\le b_i\le H$ on a list of
angles $\phi_i\in[0,\pi]$. Order them, fixing ties. Give
them signs $\sigma_i$. Suppose on every consecutive string
of span at most $H$ the signed sum has modulus at most $K$.
There are signs $\epsilon_i$ of the same total satisfying,
simultaneously for all $\theta$ on the circle and $a\le h\le1$,
\begin{equation}\label{liftcost}
\left|\sum_i\big\{\epsilon_i L^*_{b_i,h}(\theta-\phi_i)
             -\sigma_i L_{\max(h,H)}(\theta-\phi_i)\big\}\right|
            \le C K(1+\log(H/a)).
\end{equation}
The same signs work at $h=0$ when all angular distances
$d(\theta,\phi_i)$ are at least $10H$. The reflected estimate
uses $-\theta$.
\end{lemma}

\begin{proof}
Partition the forward half into consecutive intervals of length
$H$, shortening the last one as necessary. Within each interval
the cumulative signed count crosses at most $K$ distinct
half-integer levels, since the difference between any two of
its values has modulus at most $K$. At each level the crossing
signs alternate. Work separately with the first such subsequence
in each interval, the second subsequences and so on, with empty
subsequences as needed. This reduces the proof to alternation
inside each interval, with no relation between different intervals.

First replace the given signs in each interval by numbers
$\lambda_i\in[-1,1]$, at most two nonzero, preserving the sum
and the first moment in $\phi_i$. For even size the alternating
first moment is between zero and the signed difference of the
two extreme angles, by adding disjoint gaps. For odd size with
first sign positive the moment is between the two extreme
angles, by pairing from either end. Use the extreme indices,
negating in the other odd case. This includes ties and singletons.

We round the $\lambda_i$ to signs by a floating variable argument.
Use squares in $(\phi,b)$ of side $H$ above our intervals and
dyadically subdivide to side at most $a/16$. Process these trees
from the leaves up. In each square preserve all six real moments
of total degree at most two while moving fractional variables
along null directions to the boundary of the cube, until at most
six are free. At the top of an interval keep its signed sum and
first horizontal moment until at most two variables remain free.
In the entire construction a variable on the boundary never moves.

We can now round the remaining variables, preserving the total in
each interval and keeping the running first moment error over
completed intervals bounded by $2H$. Indeed a lone fractional
variable is impossible by parity and the last two fractional
values sum to zero. Their possible integral completions bracket
the desired moment with span at most $2H$. Oppose the running
error, as in Section~\ref{dense}. In each square of side $r$
throughout the trees the final error against any quadratic $Q$
is bounded by $12\sup|Q|$ there, since the six moments were
unchanged until at most six variables remained. At the leaves
also impose moments through order $j$ for decreasing $j$,
starting at the larger of two and the population of the leaf.
Thus the analogous bound against a polynomial of degree $j\ge2$
there is $(j+1)(j+2)\sup|Q|$, including the trivial case of
higher degrees.

Here are details of the analytic estimate for these errors.
Write $f(\phi,b)=L^*_{b,h}(\theta-\phi)$, and let $u\in(0,1]$
be the distance of the center of a square to the singularity
using horizontal circular distance, vertical coordinate $b$ and
height $h$ in quadrature, capped at one. For $r\le c u$,
with sufficiently small absolute $c$, the homogeneous Taylor
parts of positive degree $j$ have norm on the square at most
$C(C_0 r/u)^j$. Indeed the argument of the logarithm at the
center is comparable with $u^2$. On a complex polydisk of
radius $c_1u$ its relative change is at most $1/2$ by the
elementary derivatives of cosine and hyperbolic cosine.
Apply the Cauchy estimates to the log difference. Choose the
leaf cutoff $c_2a$ in place of $a/16$ if necessary, with
$c_2$ an absolute positive constant small enough for convergence
and for the following tests.

On each square use the quadratic Taylor test if $r\le c u$,
and the constant $\log r$ otherwise. On a child of side $r$,
the difference of the two tests has supremum
$O((r/(u+r))^3)$, with $u$ now measured at the child.
Indeed if both use Taylor tests this is the sum of the two
remainders. At a change of rule $u\asymp r$ and both tests are
$\log r+O(1)$ on the child. For two constants the assertion
is immediate by the same upper bound $u=O(r)$.
The sum of these bounds over a level is $O(1)$ by planar
packing, since the inverse third power is summable in dimension
two and the rectangle is bounded. At the final level use the
higher moment bounds to sum the Taylor series starting at
degree three, for another total $O(1)$. These comparisons
telescope against the final errors $\epsilon_i-\lambda_i$.
In the unshifted case with the indicated clearance ignore
empty squares and take the same leaf cutoff, since nonempty
squares then stay away from the singularity.

At the top level the constant terms cancel on each interval.
The linear terms in $b$ have total error $O(1)$ by
$|\partial_b f|\lesssim H/u^2$ on the Taylor squares, and
the quadratic terms likewise by the sum of $H^2/u^2$.
The horizontal linear coefficients, with zeros for constant tests,
have supremum and total variation $O(1/H)$ along the centers.
Indeed they are the samples of a multiple of
$\sin v/(\cosh(H/2)+\cosh h-1-\cos v)$ truncated on one arc,
and this function has a bounded number of monotonicity intervals.
Summation by parts with the running moment bound costs $O(1)$.
This accounts for the comparison with the sparse fractional
coefficients, at a cost $O(1+\log(H/a))$ in total.

Finally on those at most two coefficients per interval changing
$f$ to the projected kernel at height $\max(h,H)$ costs
$O(1+\log(H/a))$ on the constantly many intervals within $10H$,
and $O(H^2/d^2)$ per interval at distance $d>10H$.
The latter costs sum to $O(1)$. For this projected kernel
the change from $\lambda_i$ back to $\sigma_i$ costs $O(1)$.
Indeed in each interval both the mass and first moment of the
difference vanish and its absolute cumulative count is bounded.
Subtract the linear Taylor polynomial at the center and integrate
by parts for an error $O(H^2/(H+d)^2)$ per interval.
This proves \eqref{liftcost} after summing the subsequences.
\end{proof}

The logarithmic order in the lemma cannot be reduced in general.
Take two equal angles with opposite signs and heights $0,H$.
Any preserving choice has one of each sign. At that angle and
$h=a$ the projected sum vanishes and the magnitude of the
actual discrepancy is
\[
              \frac12\log\left(1+
                    \frac{\cosh H-1}{\cosh a-1}\right).
\]
This concerns the comparison of signed logarithms alone.

\subsection{Two ranges of nonreal heights}

We can now enlarge both results concerning small heights by a
positive power of the degree. The exponents are absolute and
not numerically specified.

\begin{theorem}\label{twobands}
There are constants $\alpha,\kappa,\nu>0$ such that the following
statements hold for $n=D$.
\begin{enumerate}
\item If every root occurrence is real or has angular height in
\[
           [0,n^{-1+\alpha}]\ \cup\ [n^{-\alpha},\infty),
\]
then $K_2=O(n^{1-\kappa})$.
\item If every angular height is at most $n^{-1+\alpha}$ and
$G\le n^{-1/2+\nu}$ with $G$ computed on the projected
angles as in Theorem~\ref{finepair}, then
$K_2=O(n^{1/2-\kappa})$.
\end{enumerate}
\end{theorem}
\begin{proof}
If the first claim fails, take positive exponents tending to zero
and a sequence with $\log K_2\ge(1-o(1))T$, $T=\log n$.
There are then three lists. The interior list consists of the
roots on $I$ and the shallow nonreal roots of angular height
at most $B=n^{-1+o(1)}$, where we take $B\ge1/n$. Use their
projected angles for ordering. The other two lists consist of
the exterior real roots and the nonreal roots of angular height
at least $n^{-o(1)}$, respectively. In the second claim the
same argument would give a sequence with all heights
at most $B$. In this case put \emph{every} occurrence on the
interior list, including any real roots $\pm\cosh b$ with
$0<b\le B$. We would have
$G\le n^{-1/2+o(1)}$ and $\log K_2\ge(1/2-o(1))T$.
We treat both sequences and may decrease the common exponents
at the end. In particular the letter $B$ here denotes a height
and is independent of the subdivision constants in the earlier lemmas.

\paragraph{Two sets of evaluations.}
Use the true root heights and $L^*_{b,h}$ for the basic probes
including every list in the threshold and mass estimates of
Section~\ref{realoutside}. In testing the bins, use the basic
kernel at the actual height $b$ on both the interior list
and any exterior real list. Keep the nonreal roots in the
distant list unshifted throughout, as the variation estimate
of Theorem~\ref{awaythm} is on $I$. When the central modification
is made in the first argument, on $J_2$ use $L^*_{b,\tilde h}$
for both occurrences of the interior roots in $J_3$. All others
are unshifted there. Use even extension as before. This is the
actual majorization of the two bins, with product at most $eM$.
For the second argument make no central modification, using
$\tilde h=h$. Write
\[
          h_0=\max(h,B),\qquad h_1=\max(\tilde h,B).
\]
In the \emph{signed} argument on the interior list instead use
the projected angles at heights $h_0,h_1$ in place of
$h,\tilde h$ respectively. The height floor changes logarithmic
depths by at most $\log(nB)=o(T)$ in natural units. We shall
verify the required local signed count before passing from
this argument to the actual evaluations.

All upper counts for interior angles at a probe of height
$h_0$ or $h_1$ on scale $u$ at least that height apply to
the projected locations. The actual modified distances are
at most $\sqrt2 u$ for projected distances at most $u$.
Use the basic count at the same projection, enlarging the
outer radius by a constant if needed. Likewise for $r\ge h_0$
the lower mass estimate $m_\theta(r)\gtrsim r/h_0$ holds.
For scales with $r/B\to\infty$, actual and projected distances
in the interior contribution to $m_\theta(r)$ give a ratio
tending to one. Thus all endpoint profiles, available bands and
odd removals still work. In detail, for positive band depth
$t<w$ the radius exceeds $B$ by a positive power, since $w\le1$
in the depth units of the first argument. The same holds with
radius $HQ^{-t}$ and $w\le1$ in the second, taking
$H=\max(G,n^{-1/2})$ and $Q=nH$. The empty-annulus argument
uses the actual mass. The supplying interior angles at those
radii have the same depth under projection. Each least-distance
selection for these angles uses probes of height at least $B$,
so its chosen separated subset has separations at least
a constant times $B$, or the selection is a singleton. The
same applies to the odd removals.

\paragraph{A central modification.}
In the first argument when \eqref{centerlow} is used, the
basic heights throughout that central region exceed $B$ by
a positive power. The proof of \eqref{centerlow} counts the
central roots by their projected locations and is unchanged.
The construction of $J_0$ through $J_3$, including the possibility
of a break, still applies. In the case of no break the analytic
background $f$ has the same derivative bounds by the buffers.
In the disk argument for the $N$ central roots replace their
logarithms by the two $L^*_{b,v}$ terms per root with the
usual constant $-\log2$. This sum plus $\Re f$ is subharmonic,
unchanged on the diameter, and still has the required upper
bound since the heights are small. The average argument for the
Taylor polynomial only uses a lower bound on the real central
logarithms, for which projection suffices. Jensen on a circle
of radius $8u$ now uses the positive Laplacian masses as in
Section~\ref{realoutside}, taking $u\le r/32$ in the local
argument and the trivial count for larger $u$. This gives the
same estimates for the central parity group. In applying the
alternation to the signed sum, we use the floor also on the
comparison kernel on $J_2$. Terms outside $J_3$ have the buffer
clearance and the same bounded variation estimates up to $o(T)$.

\paragraph{Window counts at a putative extreme.}
In the first argument keep the original alternating exterior
signs and tests. Replacing their testing height by $h_0$ in
the endpoint calculation costs $O(1+\log(nB))$ by alternation
in the height parameter $b$, since the change is monotone.
The same error per selected exterior root is harmless on each
fixed endpoint mesh. In the reversal construction take the
lower scale cutoff $B(\log n)^2$ in place of $(\log n)^2/n$.
Use $h_1$ in the relevant jump tests and the deficit. The count
bounds above verify the pair and exclusion estimates, including
the bounds for the distance to the nearest retained angle.
Thus the same inequalities apply to the projected signed sum.

Suppose a limiting absolute extreme of one occurs with $l>d$
in the notation of Section~\ref{realoutside}. Use the same
$r_0,\omega,A,k^*$ and window scales
\[
             h_0 n^\omega\le R\le r_0 n^{-\omega}.
\]
There are still $\gtrsim_\omega T$ scales. We justify the
pressure calculation at these scales. At $v=h$ the interior
difference between the Poisson sum and the basic sum is now
nonnegative, which suffices for $k^*(h)\gtrsim1/h$ because the
non-interior Taylor error is still $o(1)$. For $v\ge h_0$ up
to twice the largest scale in use, the extra interior difference
is bounded by
\[
  0\le\sum_{\psi\ {\rm interior}}(L_{b+v}-L^*_{b,v})(\theta-\psi)
       \lesssim (B/v)m_\theta(v)
       \lesssim B m_\theta(r_0)/r_0 .
\]
The first bound follows by comparing the log arguments and
the last from the local count and dyadic summation. Hence the
upper bound on $k^*(v)$ on the required range is unchanged.
Its logarithmic variation there is still $o(T)$.
For fixed horizontal displacement $aR$ and vertical argument
$tR$, $t>0$, the interior derivative is a sum of kernels
$\partial_v L_{b+v}$ with $v=tR$. Each is within a factor
$1+O_t(B/R)$ of the projected one by the explicit hyperbolic
formula. The derivative is positive and the same limiting
measure follows. Thus the reversal gain excludes this extreme.
When $l=d$ the endpoint and parity argument is unchanged,
using the heights with floor in the virtual probe comparison.

For the second argument use the cuts of Section~\ref{strictmesh}
at scale $H$ and all signed estimates at $h_0$. For angles
outside the interval $J$ there, the second derivative
of $L_b$ on the chord still has negative sign and the required
size, since $b\le B=o(H)$. At the two nearby basic probes the
error compared with unshifted values is still
$O(\lambda^2 H^2/d^2)$ at exterior angular distance $d$.
Inside $J$ the unshifted log average is bounded below by
projection and the test logarithms are bounded above as before.
The two probes are uncapped and use the actual threshold.
This proves the same cut alternatives. In the second-kind
profile calculation take $r=HQ^{-t}$ with $t<w_c$ as above,
so that the lower count inside $r$ still bounds the mass up to
an absolute factor. At the positive depths used for corrections
the reservations and signed estimates therefore apply.

Here $T'=\log Q=(1/2+o(1))T$. At an extreme of the truncated
integral with modulus $(1-o(1))T'$ we must have
$h_0=n^{-1+o(1)}$. The window scales exceed $B$ by a positive
power. Use $A=0$ and the true Poisson sum, so $k_\theta(h)
\gtrsim1/h$ by nonnegativity of the interior difference.
The derivative comparison just proved gives all the same window
counts, now using $k_\theta\le n$ for the upper bound.
The first-moment choices and all deficit payments involve
only the projected signed sum and hence give the same
contradiction. As in Section~\ref{strictmesh} the two extreme
values for the full signed sum consequently have difference
at most $(2-\delta)T'$ for some $\delta>0$ along a subsequence.

\paragraph{Checking the transfer.}
We give the local count bound for \emph{all} projected
signs constructed above. On any consecutive string of span
at most $B$, the alternating remainder has bounded signed
sum, including at a break or cut. Cuts in the second argument
are separated by much more than $B$. Each endpoint or cut
menu and each preliminary parity group contributes a bounded
number of occurrences for fixed mesh parameters, by the
separation noted above. In the second argument the menu
supports are inside the disjoint $H/8$ neighborhoods of the
cuts. There are only a bounded number of groups at any one cut
for a fixed mesh.

The reversed groups in the same short string involve at most
one selected center on one scale. Indeed at the smaller scale
$R'$ that center is a relevant weak jump. Its changed indices
are within $3R'$ of it and the earlier exclusion removes its
$10B_0 R'$ neighborhood, with $B_0$ denoting the large
exclusion parameter of Section~\ref{realstrict}. Here $R'\gg B$
and the spacing of scales is as in that section. Centers on
the same scale are separated as before. In a single reversed
group only boundedly many chosen indices can be in our string.
In the proof of Lemma~\ref{weakunit}, in original coordinates,
every stopped cell has length at least a constant times
$\max(B,1/k)$, with constants depending on the fixed subdivision
and window parameters. Indeed the final size is at least a
constant times $1/k$, and a parent of length below $B/3$
would already have stopped by the probe height floor. Each
cell contributes at most one index, displaced by at most
$C_1/k$. This proves the asserted bound.

Consequently, for fixed parameters, Lemma~\ref{lifting} with
$a=1/n$ changes the signed log by $O(1+\log(nB))=o(T)$.
For the central modification apply it separately inside $J_3$
and to its complement. On $J_2$ the latter uses the unshifted
estimate with the buffer clearance. Comparing the unshifted
projected kernel with the projected kernel at height $B$ on
that complement costs $o(T)$ as well. For example, on intervals
of length $B$ use summation by parts with the bounded local
counts and the size and variation of the difference, which
are $O(B^2/d^2)$ at distance $d\gg B$. If the complement is
disconnected treat its two intervals separately. Every total
count is preserved. Mesh parameters can tend to their limits
sufficiently slowly in the diagonal arguments, so the cost
remains $o(T)$. The true tested products still have modulus at
most $eM$. In the first case the range is strictly below $2T$
by a fixed fraction along a subsequence, and in the second it
is strictly below $2T'$. Taking the two maxima contradicts the
assumed costs and proves the theorem.
\end{proof}

\section{Certifying two-bin optima by half-products}\label{join}

A good upper bound alone does not usually identify a minimizer.
We give a complementary optimization algorithm. Its certificate
stores pairs of real evaluation points. Every pair is applied to
\emph{every} partition, so one pair can exclude allocations having
no common prefix in a search tree. This uses the meet-in-the-middle
principle of Horowitz and Sahni \cite{HS} and orthogonal range
searching \cite{Bentley}. The reduction below concerns the
continuous norm, including algebraic roots enclosed in disks.

Write $n=D\ge2$, $m=\lfloor n/2\rfloor$. For odd $n$ use the smaller
bin as $A$. For even $n$ require that the first occurrence be in $A$.
Then $|A|=m$ and there are $\binom{n}{m}/(1+\mathbf1_{2\mid n})$
possibilities. Let $U>0$ be a certified upper bound on the product
of the two squared monic norms of an incumbent. Normalization by the
whole polynomial is common to all choices. For $t\in I$ let
$0\le v_i(t)\le|t-z_i|^2$ be rational lower bounds.
For a pair $x,y\in I$ the inequality
\begin{equation}\label{cut}
               \prod_{i\in A}v_i(x)\prod_{i\notin A}v_i(y)
                       \ge T
\end{equation}
proves a lower bound $T$ on the product in question.
For example, for a disk of radius $4/B$ and center $(a+\ii b)/B$
with $b\ge0$, take
\[
           v_i(t)=B^{-2}\big((|Bt-a|-4)_+^2+(b-4)_+^2\big),
                 \qquad c_+=\max(c,0).
\]
These values require only integers at points on the corresponding
dyadic grid.

\begin{theorem}\label{jointhm}
Given $s\ge1$ fixed probe pairs and a threshold $T>0$, the
$Z$ assignments escaping \eqref{cut} at all pairs can be reported
using $O_s(2^{\lceil n/2\rceil} n^s+Z)$ arithmetic and comparison
operations, reporting pairs of subset indices. For rational sample
bounds the numbers used in comparisons have bit length polynomial
in the data length. If each escape has the same objective as the
incumbent, then $T=U$ certifies an exact winner and $T=U/(1+\eta)$
certifies relative factor $1+\eta$ in squared cost for $\eta>0$.
\end{theorem}
\begin{proof}
Split the indices into two groups of sizes $m$ and $n-m$ independently
of any allocation. For a subset of either group compute the vector
of products on the left of \eqref{cut} using only indices from that
group. Respect the first-index rule within its group. Pair lists
by complementary subset sizes totaling $m$. An assignment with
left and right vectors $a,b$ escapes all cuts precisely when
$a_j b_j<T$ for all $j$. For fixed $a$ this is a query in a
product of initial intervals of the ordered coordinates of $b$,
with no restriction in coordinates where $a_j=0$.

For completeness, store the right list by first coordinate in a
balanced binary tree, storing a structure for the remaining
coordinates at every node. Each initial interval is a disjoint
union of $O(\log(2N))$ canonical subtrees for a list of size $N$.
Iterating and reporting entire contiguous blocks in the last sorted
array costs $O_s(\log^s(2N))$ per query plus the output.
Sorting recursively costs $O_s(N\log^s(2N))$ by induction on
dimension, since each level has total list length $N$.
This bound also works with ties by strict threshold comparison.
Each subset is used in only one pair of lists. The stated bound
follows, including $O_s(n)$ operations to form each vector.
Comparisons need products of at most $n$ sample bounds and a
threshold, with denominators clearable by multiplication.
Finally a covered assignment cannot improve on $T$, and the
others have precisely the incumbent's cost. This proves both
guarantees even if $U$ itself is a loose enclosure in the
exact-winner test.
\end{proof}

\paragraph{Implementation.}
The executable version uses bit sets in place of range trees. For
each pair, sort the right half-products. Sweep the left products
in monotone order, taking the corresponding initial segment of
right partners by cross multiplication. Intersect this mask with
the partners still possible in each row. A sweep needs a linear
number of threshold comparisons after sorting. The bit sets can
still require one bit per partition and comparisons are on large
integers. The bound of Theorem~\ref{jointhm} is for the range-tree
version only.

The producer chooses additional pairs from grid maxima on surviving
assignments. For a candidate not disposed of this way it encloses
both continuous norms, optionally improves $U$, and uses the lower
samples from these enclosures. If the test at $U$ fails, the
program can switch to the relative test. It rebuilds its masks
when the threshold changes. The checkpoint retains the input,
root enclosures, incumbent, list of pairs and comparison mode.
It requires no search-tree path. The checker uses a different split
of the index set, the opposite sweep and unrounded integer lower
numerators. It checks the roots, the continuous upper bounds and
the entire coverage anew. Equality of costs can be proved by
permutation of bins, repeated roots and, for even inputs, reflection
within a bin. The common-maximum and unit lower bound tests of
\cite{D} remain available. Insufficient numerical separation can
require increased precision.

The number of cuts needed and the number of escaping assignments
are data dependent. No polynomial bound on the total search
time is asserted.

\section{Small searches and certified costs}\label{tests}

We use the two-thread inputs of \cite{D} as a development set.
The examples there include two Chebyshev-related controls, filters
for entropy, damping and oscillations, and repeated-root inputs.
We also fixed a second set of fourteen filters after tuning the local
search. All computations here are classical.

\paragraph{Inputs and errors.}
Let $d$ be the degree of the root list's monic product and hence
half the actual degree of the nonnegative input. On $[0,1]$
we use the following additional targets, with the same factor
norms on $[-1,1]$ as elsewhere.
\begin{itemize}
\item For $\exp(-b x^2)$ take the Taylor sum through $(x^2)^d$
at $(d,b)=(14,3),(22,4)$. The uniform error is at most
$b^{d+1}/(d+1)!$.
\item For $1/(1+b x^2)$ take
$(1-v)\sum_{i=0}^d v^i(1-x^2)^i$, $v=b/(1+b)$, at
$(14,2),(22,3)$. The geometric tail is at most $v^{d+1}$.
\item For $\cos^2(bx)$ use $(18,3)$, $(18,5)$, $(22,5)$ and $(22,7)$.
For $\sin^2(bx)$ use $(11,2)$, $(15,4)$, $(19,5)$ and $(21,7)$.
Square the Taylor polynomial of the unsquared function through
degree $d$. The next coefficient vanishes, so Taylor's theorem
and the difference of squares give error at most $r(2+r)$
with $r=b^{d+2}/(d+2)!$.
\item For entropy in nats use $d=14,22$, $c_j=4^{-j}\binom{2j}j$,
$h_j=\sum_{i=1}^j(2i-1)^{-1}$ and
$R(x)=\sum_{j=0}^d c_j(h_{d+1}-h_j)(1-x^2)^j$.
Use the offset $h_{d+1}$ and subtract $\tr(\rho^2R(\rho))$.
With every nonzero eigenvalue at least $\gamma=1/3$ the trace bias
is at most
$c_{d+1}(1-\gamma^2)^{d+2}/((2d+3)\gamma^3)$.
Indeed the infinite series is $(h_{d+1}+\log x)/x$ by differentiation
of the binomial series in its exponent. The first omitted term
vanishes and later coefficients have magnitude at most
$c_{d+1}(j-d-1)/(2d+3)$. Sum the tail and multiply by $x$.
The cutoff restricts this test to rank at most three.
\end{itemize}
All other uniform errors bound trace bias after multiplication
by $x^2$ and summation over the spectrum of a density matrix.
For each rational input global nonnegativity is also checked through
its root certificate.

\paragraph{Tested procedures.}
The polynomial-time search of Section~\ref{effective} is an existence
construction with large parameter ranges. We test a small selection
of reversible lists. The pool for singleton reservations consists of
the two closest roots to each of $-1,0,1$ and a root of largest
imaginary part. Try subsets of at most four singletons with the
parity needed to leave an even remainder. Also try a triple or
quintuple at either end or the middle of the ordered real parts,
with alternating signs, adding an outside singleton from the pool
if necessary. Run the exchange rule on the remainder and score
all balanced orientations on a cosine grid. We keep the four best
distinct proposals, or all if fewer.

We add the angular construction with all indices, and a version
with height cutoff $1/d$ using the signed Poisson fields.
The latter uses approximate angles, midpoint integration and
completion to the required loads. Its cutoff can be smaller than
the sufficient one in Theorem~\ref{anchors}. These are proposals
only. From these starts we try single-swap descent, including
transfers where feasible. We compare continuous upper bounds for
the resulting candidates and the starts. From the best, try
moves removing at most two indices per bin for $d\le48$, then
at most three for $d\le24$, keeping legal loads. The latter two
passes are skipped once the upper estimate on squared cost is
within a factor $1+2^{-20}$ of one. A pass takes at most $d$
steepest improving grid steps. The grid has $\max(48,3d)+1$
points. Each pass retains the previous candidate if the new
continuous upper bound is worse.

\paragraph{Controls.}
The sample pool uses 1,024 balanced shuffles per input, seeded
with $20261105$. Its continuous best is certified up to a
factor $1+2^{-24}$ in squared cost. The previous multistart
single-exchange procedure uses up to four distinct sampled starts
and deterministic proposals \cite{D}. The matched control runs the
same deeper moves starting from that multistart winner.
The joint control takes the smaller verified upper bound from the
sample pool and the matched three-swap search. We also combine the
two three-swap searches, with and without the pool. These are
retrospective comparisons. Classical running times can differ.
The norm tolerances used for selecting finalists are $2^{-32}$
for the new starts and $2^{-36}$ for the controls. Repeating the new
selection at $2^{-36}$ changes the winning proposal on just one
development case (the rational filter with $d=16,b=1$). Both
allocations there meet the table's threshold. All fourteen final
held-out allocations agree.

\paragraph{Verification.}
The comparisons use unnormalized inputs with the common scaling
divided out. Root disks are verified with multiplicities, and the
nonnegative real quadratic factors associated with a proposed bin
give its squared norm. The producer uses Bernstein subdivision.
The separate checker verifies polynomial data, samples for lower
bounds and interval inequalities for upper bounds. It also checks
the reference optimum by the unit lower bound or by replaying
search coverage, including unequal bin sizes at odd $d$. In
particular the grid used to propose moves never certifies a
continuous maximum. These are the procedures of \cite{D}.
Here each performance ratio is bounded by the achieved upper
bound divided by the certified lower bound on the optimum.
An entry at the precision threshold need not identify an exact
minimizer.

\begin{table}[tb]
\caption{Number of costs certified within a factor $1+10^{-8}$ in
\emph{squared} cost of the optimum, and upper bounds on the worst
\emph{unsquared} ratio in each set. The reserve start row uses the first
grid-ranked proposal from the reversible lists alone.}\label{numbers}
\centering
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
 &\multicolumn{2}{c}{Development}&\multicolumn{2}{c}{Held out}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Procedure & of 16 & worst & of 14 & worst\\
\midrule
Sample pool & 10 & 1.577310 & 4 & 1.741736\\
Previous multistart & 11 & 1.387900 & 7 & 1.732917\\
Matched, two swaps & 11 & 1.387900 & 10 & 1.626343\\
Matched, three swaps & 12 & 1.000540 & 12 & 1.000170\\
Joint control & 13 & 1.000027 & 13 & 1.000012\\
\addlinespace
Reserve start & 8 & 2.621796 & 0 & 1.945884\\
Reserve and angular, one swap & 14 & 1.391004 & 7 & 1.945884\\
Reserve and angular, two swaps & 15 & 1.391004 & 11 & 1.024905\\
Reserve and angular, three swaps & 16 & 1.000001 & 12 & 1.024905\\
Both three-swap searches & 16 & 1.000001 & 13 & 1.000011\\
Both searches and pool & 16 & 1.000001 & 13 & 1.000011\\
\bottomrule
\end{tabular}
\end{table}

On the held-out set the new starts followed by deeper swaps
strictly beat the matched control on both Gaussians. The control
wins on the degree-$44$ cosine square with $b=7$.
There the new cost divided by the optimum lies between $1.02490$
and $1.02491$. The corresponding ratio of fourth powers lies
between $1.1034$ and $1.1035$. Against the joint control the
only strict held-out gain is the degree-$44$ Gaussian with $b=4$.
The smaller Gaussian has overlapping enclosures. Adding the new
starts to the joint control leaves its held-out success count
unchanged. The reserve start alone misses every held-out threshold.

\paragraph{Measurement interpretation.}
For raw input use
$A=\norm R\, K_k(R)^2$. At statistical tolerance $\xi$ and failure
probability $\delta$, Hoeffding's inequality \cite{Hoeffding}
gives the sufficient count
\[
             \left\lceil 2A^2\log(2/\delta)/\xi^2\right\rceil
\]
for independent outcomes
in $[-A,A]$. The comparison of fourth powers concerns the
expression before rounding. These are guarantees for an ideal
bounded estimator. They omit state preparation, implementation
error, decoherence and any variance reduction on a particular
state. The proposal tests compare direct allocations of the same
polynomial. Sections~\ref{joint} and~\ref{extra} consider
signed bases, serial comparisons and the walk-query assumptions
of \cite{D}. These results give no device-level speedup guarantee.

\section{A two-thread comparison with mixed estimators}\label{joint}

Separate tests against a serial method and against a parallel
basis need not imply an advantage over mixtures of the two.
We give an exact comparison under a common depth cap and then
a result with no cap under a different charge for serial calls.

Use the ideal observable $\tr(\rho^2 R(\rho))$. A parallel
word $w$ is a multiset of positive integers, with response
$x\prod_{j\in w} T_j(x)^2$. Its depth is the least peak sum in
a packing of the letters into two bins. The empty word costs
depth zero. A serial response is a real polynomial of norm at
most one on $[-1,1]$. For either atom with response $H$ the mean is
$\tr(\rho H(\rho))$ with outcomes bounded by one in absolute
value. The parallel response uses the two-copy test of \cite{M}.
We allow all finite identities
\begin{equation}\label{hybridmix}
           xR(x)=c+\sum_j \lambda_j H_j(x)
\end{equation}
with a free constant. Equality of the trace means in every
dimension suffices by considering maximally mixed states at
all ranks. Write $d_j\in\mathbb Z_{\ge0}$ for the charged depth of $H_j$. Use
\[
     A=\sum_j|\lambda_j|,\qquad
     W=\left(\sum_j|\lambda_j|\sqrt{1+d_j}\right)^2 .
\]
The amplitude $A$ follows by sampling proportionally to absolute
coefficient. The expression $W$ is the least product of the
usual second-moment upper bound and mean charge, by
Cauchy--Schwarz with probabilities proportional to
$|\lambda_j|/\sqrt{1+d_j}$. The two objectives use different
sampling rules.

For $0<t<1/3$ use $z=T_2(x)=2x^2-1$,
$F=(z+t)/(1+t)$ and $R=F^4$. The direct split uses $F$ twice
and has $A=K_2=1$, $W=3$ at depth two. An ideal rotation
realization appears in \cite[Sec.~9]{D}. This is a filter with
a zero at $x^2=(1-t)/2$. We use its polynomial exactly.

\begin{theorem}\label{mixcap}
Allow depths up to two, including every serial polynomial of
degree at most twice its charged depth. Put
\[
       a=1+\frac{4t(1-3t)}{(1+t)^4},\qquad
       b=\frac{t^4+2t^3}{(1+t)^4}.
\]
Over \eqref{hybridmix} the minimum amplitude is $a$ and the
minimum $W$ is $(b+\sqrt3(a-b))^2$. At $t=1/9$ these are
$1493/1250$ and $4.27402114\ldots$.
\end{theorem}
\begin{proof}
One expansion attains both prices. Before division by $(1+t)^4$
it is
\[
 x(z+t)^4=x\big((1-2t)z^4+8t x^4z^2
           +(6t^2-2t)z^2+t^4+2t^3\big)+2t^3 T_3(x).
\]
Use the empty word for the $x$ term and a depth-two serial
response for $T_3$. Only the $z^2$ coefficient is negative.

For the lower bounds discard the even part of the identity,
then apply the functional with values on $x z^j$, $j=0,\ldots,4$,
given by
\[
                  1,\quad (1+p)/2,\quad -p,\quad 2p,\quad p
\]
where $p=1$ for amplitude and $p=\sqrt3$ for the square root of
$W$. For the serial cubic odd part this is evaluation at $1,1/2$
with weights $(2+p)/3,2(1-p)/3$. Their absolute sum is $p$,
and the price on $x$ is one. Every allowed word is
$x^{2a'+1}z^{2b'}$ with $a'+2b'\le4$. Its value in the
corresponding row is, in increasing order of $a'$,
\[
\begin{array}{c|ccccc}
 b'=0 & 1 &(3+p)/4&1/2&(5+p)/16&(3+5p)/16\\
 b'=1 &-p &p/2&p\\
 b'=2 &p
\end{array}
\]
by $x^2=(1+z)/2$. These are bounded in modulus by the respective
prices, including the depth-one entries $a'=1,2$ of the first
row. The functional gives the signed price on every term in the
displayed expansion, proving the result.
\end{proof}

For $t=1/9$ the sufficient counts from Section~\ref{tests} at
accuracy $0.01$ and failure probability $0.05$, using
$\log 40<3.689$, are therefore $73\,780$ for the direct
response and $105\,254$ at the optimal relaxed mixed amplitude.
These are values of the same conservative prescription.
The relaxation permits $T_3$ at charged depth two, so achievability
of the mixed optimum at that charge is a mathematical comparison.
The identity \eqref{hybridmix} and the depth cap are essential
qualifications.

\begin{theorem}\label{mixuncap}
Remove the depth cap, now charging a serial polynomial of degree
$d$ at depth $d$. For $0<t\le1/12$ the infimum of $W$ over
\eqref{hybridmix} is strictly greater than three. At $t=1/25$
it is at least $3.00509$.
\end{theorem}
\begin{proof}
Use the odd part of each response. Define
\[
 \begin{split}
 u&=(4,8,13,17,20)/20,\qquad
 v=(-210,-87,6,-1285,2647),\\
 B(P)&=\sum_{i=1}^5 v_iP(u_i),\qquad m_j=B(x z^j)\quad(0\le j\le4).
 \end{split}
\]
We verify that $L=\sqrt3\, B/m_4$ is feasible, where $m_4>0$.
For the nine words at depths through two use the binomial
expansion or substitute directly to check
\[
         3B(x^{2a'+1}z^{2b'})^2\le (1+d)m_4^2.
\]
Here $d=2$ for $b'>0$, and $d=\lceil a'/2\rceil$ otherwise.
At all depths at least three the absolute value of $B$ on a
word is at most $\max_{\sigma=\pm1}\sum_i(\sigma v_i)_+u_i$,
since the product of squares is in $[0,1]$. This maximum times
$\sqrt3/m_4$ is less than two.

For serial odd parts through degrees $d=1,3,5,7$, respectively,
interpolate on the following points $y$ specified by $60y$,
using one row at a time.
\[
              (60),\quad(60,30),\quad(60,47,46),\quad(60,51,52,17).
\]
The absolute sum of the interpolation weights for $B$ satisfies
\[
        3\left(\sum_y\left|B\left(
          \frac{x}{y}\prod_{v'\ne y}\frac{x^2-(v')^2}{y^2-(v')^2}
                                 \right)\right|\right)^2
                   \le (1+d)m_4^2 .
\]
In the product $v'$ runs over the other nodes of the same row.
This also covers the next even degree. From degree eight on
use $3(\sum |v_i|)^2\le9m_4^2$. Constants vanish in taking
odd parts.

Finally
\[
 \frac{L(xR)}{\sqrt3}
      =1+\frac{t}{(1+t)^4m_4}
              \sum_{j=1}^4\binom4j (m_{4-j}-m_4)t^{j-1}.
\]
The cubic in this expression has positive constant term and
negative remaining coefficients, and is positive at $1/12$.
All these numerical inequalities are rational substitutions.
The checker \texttt{two\_mix.py} also verifies
$3.00509<L(xR)^2<3.00510$ at $1/25$. Since $\sqrt W\ge L(xR)$
this proves the bound.
\end{proof}

The second comparison includes randomized serial Chebyshev
orders and arbitrary finite cancellations among words. If
serial degree $2d$ is allowed at depth $d$ without the cap,
\cite[Sec.~9]{D} instead gives a cheaper mixture. Neither
theorem excludes biased approximations, adaptive strategies,
other parallel primitives or improvements in the actual variance.
The charge counts queries under the stated rules. It does not
price copies, state preparation, gates or hardware time.

\subsection{A separation for a squared sine with trace bias}\label{sineadv}

The following example uses a filter from the held-out set.
Let $P$ be the degree-$15$ Taylor polynomial of $\sin(4x)$,
$R=P^2$, and $R_*(x)=\sin^2(4x)$. The direct certificate for
$R$ has definite parity in both bins, query depths seven and
eight, and amplitude below $1.11456$. Its trace bias relative
to $R_*$ is less than $10^{-4}$.

\begin{theorem}\label{sineclaim}
Consider any finite mixture as in \eqref{hybridmix}, with parallel
words of arbitrary degree, serial polynomials of degree at most
eight, and a free offset.
For the exact polynomial $xR$ its amplitude exceeds $1.501$.
For an approximation $G$ with odd serial polynomials suppose
\[
     \big|\tr(\rho G(\rho))-\tr(\rho^2 R_*(\rho))\big|\le\beta
\]
for density matrices of every finite dimension. Then
\[
                  A>1.501-0.0033-34\beta .
\]
In particular $A>1.46$ at $\beta=0.001$ and $A>1.15$
even at $\beta=0.01$.
\end{theorem}
\begin{proof}
Let $d\mu$ denote normalized angular measure on $x=\cos\theta$,
$0\le\theta\le\pi/2$. For an even polynomial $Q$ write
$c_j(Q)$ for its coefficient of $T_{2j}$. Use
\[
 \begin{split}
      S&=\{4,6,7,9\},\qquad
      B(x)=x^{-2}\sum_{j\in S}T_{2j}(x)
           =4\,\frac{T_{13}(x)}x\,\frac{T_3(x)}x T_2(x),\\
      L(xQ)&=Q(1)-4\sum_{j\in S} c_j(Q)
           =Q(1)-8\int x^2 Q(x)B(x)\,d\mu .
 \end{split}
\]
The last formula defines $L$ also for continuous $Q$.
For an odd serial polynomial through degree eight it is evaluation
at one. For a word $Q=\prod_{a\in w}T_a^2$, the numbers $c_j(Q)$
are the probabilities of $|X-X'|=j$, where $X,X'$ are independent
sums of random subsets of the letters, each included with probability
$1/2$ independently. This follows by expanding each factor as
$(2+e^{2\ii a\theta}+e^{-2\ii a\theta})/4$.
The set $S$ is sum-free. As in \cite{D}, join possible subset sums
when their absolute difference belongs to $S$. There is no triangle,
so the neighbor masses of adjacent vertices sum to at most one.
For the random neighbor mass $Z$ this gives $2\mathbb E Z^2
\le\mathbb E Z$ by averaging on edges, hence $\mathbb E Z\le1/2$.
Thus $|L(xQ)|\le1$ on every word. For an exact identity take
odd parts first. Direct rational expansion gives
\[
             L(xR)=\frac{611961845997088144}{407698691540765625}
                     >1.501.
\]

In the biased case write $G=c+xQ$ with $Q$ even. Set
$k(x)=\min(64,\lfloor1/x\rfloor)$ for $0<x\le1$. Use a density
matrix with $k(x)$ equal eigenvalues $x$ and distribute the
remaining mass equally among $N$ other eigenvalues. Sending
$N$ to infinity gives
\[
     e(x)=c+k(x)x^2(Q(x)-R_*(x)),\qquad |e(x)|\le\beta .
\]
In particular $|c|\le\beta$ by sending $x$ to zero.
With $J=\int B/k\,d\mu$ and $H=\int |B|/k\,d\mu$ this yields
\[
   |L(xQ)-L(xR_*)|\le (1+8H+|8J-1|)\beta .
\]
The Taylor bound gives $|L(xR_*)-L(xR)|<33\cdot10^{-4}$
from $|x^2 B|\le4$.

For reproducibility we bound $1+8H+|8J-1|<34$ by a rational
midpoint rule. With $x=2u/(1+u^2)$ one has
$d\mu=4\,du/(\pi(1+u^2))$ on $[0,1]$ up to orientation.
The polynomial $B$ has degree at most 16 and norm at most 156,
since $|T_j(x)/x|\le j$ for odd $j$ by the multiple-angle
sine inequality. Thus its variation is at most $16\cdot312$
by monotonicity between critical points. Taking absolute values
cannot increase variation. Multiplication by $1/k$ and by
$1/(1+u^2)$ adds at most $2\cdot156$ since both are monotone
with values in $[0,1]$. Before multiplying by $4/\pi$, the error
of $N=32768$ equal midpoint panels with ordinates rounded down
at $2^{-24}$ is at most
\[
                   \frac{18\cdot312}{2N}+2^{-24}.
\]
Indeed the two half panels each contribute at most their length
times their variation. Using $4/\pi<40/31$ gives
$0<J<0.821$ and $H<3.221$ by integer arithmetic in
\texttt{sine\_gap.py}. These bounds suffice.
\end{proof}

With the same $0.01$ sampling tolerance and $95\%$ coverage, the
direct prescription uses $91\,653$ trials. At allowed trace bias
$0.001$, the lower bound $1.46$ makes the same prescription
at least $157\,270$ trials in the stated mixture class. This
compares the bounded-outcome guarantees. The direct test uses
two copies on every trial. The bound on biased mixtures requires
the odd serial restriction and validity over all dimensions,
and the comparison does not cover a higher serial degree cap.

\section{Optimization and implementation on the filter set}\label{extra}

\subsection{Proof sizes and verification}
We applied Section~\ref{join} at the same five starting proposals
as the reference search, with $1\,024$ shuffles, $128$ bits for
root centers, relative norm tolerance $2^{-36}$ for the squared
norms and relative gap $2^{-24}$ for the squared cost.
In addition to the previous thirty cases we tested four larger
ones. In the notation of Section~\ref{tests} these are entropy
at $d=28$, the rational filter at $(30,3)$, the cosine square
at $(28,7)$ and the sine square at $(29,7)$.
The same coefficient and error formulas apply.

For the thirty common inputs the older transcripts include
$540\,217$ search nodes and $7\,397$ distinct evaluation pairs
summed over cases. The new checks use $250$ pairs.
The full files occupy $2\,656\,937$ and $136\,444$ bytes,
respectively, in the repository encodings. These are sizes of
saved proofs. The older files can include additional baseline
evidence, and one new pair can require processing exponentially
many half-products. No timing conclusion follows.

For example, for the rational filter at $(22,3)$ the previous
tree had $218\,103$ nodes and $1\,205$ distinct pairs.
Here nine pairs leave just one of $352\,716$ partitions.
A standalone checker also recovers the roots by isolating
the nontrivial zeros of the geometric sum after the change
of variable $v=(3/4)(1-x^2)$. It uses Taylor disk bounds,
a second polynomial subdivision test for the norm upper bounds
and explicit enumeration at rounded-down sample values, with
no calls to the search code. In order, the numbers excluded are
\[
 177\,223,\quad11\,293,\quad139\,805,\quad13\,984,\quad
 9\,576,\quad806,\quad25,\quad2,\quad1 .
\]
The normalized minimum satisfies
$1.387268256142\le K_2^2\le1.387268256153$.
On the degree-$60$ rational filter, ten pairs leave one assignment
out of $77\,558\,760$. On the degree-$58$ sine square, twenty-one
pairs leave four equivalent assignments from the same number.

The first pass proves a minimizing assignment for $31$ of the
$34$ inputs. On the remaining three it proves the requested
relative gap. We also made separate checks on these inputs.
At $160$ bits for the root centers, $62$ bits of
norm accuracy and $48$ gap bits the entropy filter at $d=24$
has cost exactly one, while for the Gaussian at $(22,4)$
the tighter search proves a minimum
with $1.000000000592\le K_2^2\le1.000000000593$. Thus numerical
closeness alone would have concealed a strict gap above one.
For the entropy filter at $d=28$ a substitution gives the exact
value one as explained below. Thus a minimizing assignment is
certified for each of the $34$ inputs. The additional resource
comparison retains the initial Gaussian allocation at its
certified tolerance. The tightened minimum is reported separately.

\subsection{Accounting for parity}
In the controlled involution model of \cite{D}, a bin of degree
$r$ costs $r$ queries when its polynomial has definite parity and
$2r$ under the general synthesis. In the former case the selector
$\operatorname{diag}(W,W^\dagger)$ uses one involution and the
known signal reflections. The latter prescription uses $r$
selectors for each direction. Here $W$ in the selector denotes
the walk, independent of the weighted cost symbol.
These charges refer to a specified synthesis. They need not be
minimal among all quantum implementations.

Reflection of the disks for an even input and uniqueness of
their roots certify opposite pairs when the reflected centers
match. Within a bin one can then conjugate the roots as needed
to obtain a symmetric zero list, provided each nonzero pure
imaginary type has even count. Zero roots impose no restriction.
On eleven of the eighteen additional filters, $d$ is even,
$m=\lceil d/2\rceil$ is odd and $R(0)>0$. Both bins must have
degree $m$, and neither can have odd parity, so both pay $2m$
under this rule.

There is a useful alternative when $d=2m$, $m$ is even and
$R(0)>0$. Write $R(x)=S(T_2(x))$. Both bins have definite parity
precisely for an even realization, and these realizations
correspond to direct factorizations of $S$ into bins of degree
$m/2$ by substitution. Indeed an even polynomial is a polynomial
in $T_2$, and $T_2(I)=I$. The equality for $S$ on $I$ implies
the polynomial identity on the line. If $S$ fails whole-line
nonnegativity such a realization is impossible. Otherwise its
best cost is exactly $K_2(S)$. Thus in the normalized model the
optimal weighted charge under the parity rule is
\[
         \min\{(1+2m)K_2(R)^4,(1+m)K_2(S)^4\},
\]
with the second term omitted when infeasible. The first term
uses an amplitude minimizer at its general upper charge. If
that minimizer has definite parity, the second term already
gives its lower charge. At $d=28$ for entropy, both reduced
squared moduli attain their maxima at $-1$, proven by
nonnegativity of $(Q(-1)-Q(2t-1))/t$ on $[0,1]$ for each
squared modulus $Q$. The removable value at zero is included
by polynomial division. Composition then gives depth $14$
and a common maximum at zero. On the remaining six inputs the
original allocated factors admit definite parity.

\subsection{The comparison dictionaries}
The eighteen inputs consist of the fourteen held-out filters
and the four larger cases. For each, price the signed words
of Section~\ref{joint} at both $m$ and $2m$ as maximum allowed
depths, optimizing amplitude and weighted cost separately.
We compare also with the descending expansion from
\cite[Appendix~E]{M}, the cap-respecting recurrence of \cite{D}
and an additional dictionary at $m$ allowing mixtures with
serial Chebyshev orders at the same maximum depth.
A single serial response $xR$ of depth $2d+1$ and its randomized
Chebyshev expansion give further baselines.

Here is the change to the optimization in \cite{D} for the
additional dictionary. In exact identities only odd serial orders
are needed by taking odd parts. With $x=(z+z^{-1})/2$, add the
columns $T_{2j+1}(x)/x$ for $2j+1\le m$. Their coefficients at
$z^{2i}$ for $0\le i\le j$ are $(-1)^{j-i}$ by the product
formula, and higher ones vanish. Each serial order costs its
full degree. The checker multiplies back by $x$ and verifies the
identity in ordinary powers. For a dual with weights $y_j$ on
the nonnegative even Laurent indices, the serial values obey
$v_1=y_0$, $v_{2j+1}=y_j-v_{2j-1}$. One checks both signs of
each constraint, as well as the original word constraints.
At $m=15$ there are $26\,244$ words and eight odd serial orders.
At twice that word cap there are $6\,498\,054$ words.

For the three dictionaries the supplied $108$ linear programming
certificates have exact amplitude prices and rigorous brackets
for weighted prices. For a lower bound round the square roots
down at $2^{-24}$ before optimization. For an upper bound verify
the primal with prices rounded up at $2^{-40}$. For the mixed
dictionary we also supply a lower bound when the serial side
is enlarged to all contractions of corresponding degree on $I$.
For each odd degree $r$ represent the dual on the odd subspace through
degree $r$ by a rational sum of evaluations
on $[0,1]$, checking every odd Chebyshev moment through $r$.
If the absolute sum of weights exceeds the price at $r$, the
ratio is an upper bound on the necessary dilation at that degree.
Divide the whole dual by the maximum of one and these ratios.
Taking the next even degree does not change the odd subspace.
This gives feasibility without claiming optimality for the
enlargement. Theorem~\ref{sineclaim} gives a stronger separate
certificate for one case.

\begin{table}[tb]
\centering\small
\caption{Selected sufficient trial counts. Direct uses the
implemented amplitude. Words allows all two-bin words up to
$2m$. Mixed uses words and serial Chebyshev orders up to $m$.
Serial uses the single polynomial at depth $2d+1$.
The letter $h$ is the direct query depth.}\label{extratable}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Input $(d,b)$ & $m$ & $h$ & Direct & Words & Mixed & Serial \\
\midrule
Gaussian $(14,3)$ &7 &14 &73\,781 &280\,608 &10\,491 &4\,524\\
Rational $(22,3)$ &11 &22 &141\,611 &225\,261 &18\,640 &6\,149\\
Entropy $22$ &11 &22 &6\,719\,729 &4\,978\,934 &902\,624 &479\,582\\
Entropy $28$ &14 &14 &2\,700\,866 &6\,568\,284 &1\,037\,019 &524\,171\\
Cosine $(22,7)$ &11 &22 &1\,212\,233 &490\,392 &322\,118 &60\,184\\
Cosine $(28,7)$ &14 &14 &232\,158 &490\,490 &296\,526 &60\,191\\
Sine $(15,4)$ &8 &8 &91\,653 &282\,564 &167\,759 &24\,209\\
Sine $(21,7)$ &11 &11 &173\,750 &446\,781 &307\,626 &34\,181\\
Sine $(29,7)$ &15 &15 &128\,509 &446\,980 &112\,451 &34\,181\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Results and scope}
Using the same statistical prescription as
Theorem~\ref{mixcap}, direct implementation has the smaller
count against the descending recurrence on all eighteen cases.
It has the smaller count on fifteen against the optimized
word dictionary at either cap. Against the mixed dictionary
at $m$, only three of the eighteen retain this advantage,
namely the two sine squares at $(15,4)$ and $(21,7)$ and the
cosine square at $(28,7)$. On all three, the direct query
depth is also $m$. On every case the optimized mixed weighted
proxy is smaller than the direct proxy. The mixed counts,
expected copies and expected queries in the accompanying table
files use an amplitude-minimizing expansion. The weighted column
uses its own optimization. The single serial response always
has a smaller sufficient count but uses greater query depth.
These are retrospective tests of the methods, with no
sampling model for the input family.

For example, for the sine square at $(15,4)$, the mixed
amplitude solution gives expected total copy and query counts
below $329\,234$ and $580\,493$ at the displayed number of trials.
The direct costs are $183\,306$ copies and $1\,374\,795$ queries.
Thus fewer independent trials and fewer supplied copies here come
with a larger total number of walk queries. The direct weighted
proxy is about $11.18$ against $8.47$ for the expansion optimized
for that proxy.

The direct gate files use the rotation construction of \cite{D}
and a shrink factor $1-2^{-40}$. Every response is checked
against the chosen allocation, and every rotation is checked
for exact unitarity. Expansion of the resulting Laurent response
bounds the uniform error by the sum of coefficient errors.
For the sine square at $(15,4)$ the realization uses seventeen
single-qubit rotations across two threads and fifteen selectors.
Its uniform implementation error is below $1.31\cdot10^{-35}$.
Across all eighteen cases the implementation errors are less
than $3\cdot10^{-33}$. The ideal model allows exact rotations with rational real and
imaginary entries. Errors in preparing the state, realizing
the involution, synthesizing native gates and performing the
measurement are outside these estimates.

\section{Scope and open question}

The unrestricted bounds leave
\[
   \tfrac12\le \liminf_{D\to\infty}\frac{\log W_2(D)}{\log D}
       \le \limsup_{D\to\infty}\frac{\log W_2(D)}{\log D}\le1.
\]
The lower constant in Theorem~\ref{stronglower} is optimal for
the specified model with three exceptional roots. The separation and interior estimates
provide two partial controls. Neither rules out faster
growth in the presence of zeros arbitrarily close to $I$. A power of $1/2$
in the logarithmic limit alone would still allow unbounded
$W_2(D)/\sqrt D$. The endpoint argument corrects a finite mesh
of increasing radial profiles. The angular argument permits
polynomially many correction sites when a common scale controls
the gaps. An unrestricted proof would also have to handle
configurations with large gaps at many scales. The real-root
saving uses a primitive with values $\pm1/2$ coming from
alternation. The same primitive is unavailable directly for
roots at arbitrary angular heights. Even for real roots, the
saving in Theorem~\ref{allreal} does not establish a
square-root upper bound.

\paragraph{Formal verification.}
The Lean 4 project proves the six-root lower threshold for all
complex factors, including the normalization and independent
evaluation points. It also verifies the two-location threshold
for the normalized distance products, the Lipschitz envelope
construction and the rounding argument on a mesh with prescribed
responses. It also proves the pole estimate of
Lemma~\ref{residue} by Schwarz's lemma, using inversion to include
infinity, and deduces a simultaneous cost bound $4L/r$ for
nonempty even lists of diameter at most $L$ with mutual distances
at least $4r$ and test points at distance at least $r$.
The compression of arbitrary close pairs is outside that proof.
These are additional results beyond the previous
formal quadratic upper bound and square-root obstruction.
The additional formal statements cover the variable-error
endpoint envelope and its orientation, the product and coverage
inequalities for the half-product certificates, and the dual bound
and matching expansion in Theorem~\ref{mixcap}. They do not
establish the analytic selection lemmas, asymptotics or the
general upper bound of Theorem~\ref{main}. The rational programs
and circuit checks are separate from Lean.

\paragraph{Reproducibility and contributions.}
The question and the measurement model come from Martyn, Rossi,
Cheng, Liu and Chuang. The entropy comparison is motivated by
Muramatsu, Senda and Kawachi. The analytic function used in the
selection proof is classical. The
\href{https://github.com/nazeeh111/open-physics/tree/main/problems/parallel-qsp}
{supporting files} include the proofs, source archive, programs,
data, independent certificate checks and a record of internal
reviews. Generative AI assisted with the mathematics, implementation,
writing and review. There has been no external peer review.


\begin{thebibliography}{99}
\bibitem{Bentley}
J.~L.~Bentley, \emph{Multidimensional divide-and-conquer},
Commun. ACM \textbf{23} (1980), 214--229.
\doi{10.1145/358841.358850}.

\bibitem{HS}
E.~Horowitz and S.~Sahni, \emph{Computing partitions with
applications to the knapsack problem}, J. ACM \textbf{21}
(1974), 277--292. \doi{10.1145/321812.321823}.

\bibitem{D}
N.~Abdul-Hadi, \emph{Direct factorization costs in parallel quantum
signal processing}, preprint, 2026.
\href{https://github.com/nazeeh111/open-physics/blob/255b6a2be2c5270238b972653396d82a7b981eaf/problems/parallel-qsp/paper/direct.pdf}
{Archived version}.

\bibitem{FY}
M.~Fortier Bourque and M.~Younsi,
\emph{Rational Ahlfors functions}, \arx{1307.5042}.

\bibitem{Po}
C.~Pommerenke, \emph{\"Uber die analytische Kapazit\"at},
Arch. Math. \textbf{11} (1960), 270--277. \doi{10.1007/BF01236943}.

\bibitem{B}
P.~B.~Borwein, \emph{Exact inequalities for the norms of factors of
polynomials}, Canad. J. Math. \textbf{46} (1994), 687--698.
\doi{10.4153/CJM-1994-038-8}.

\bibitem{Hoeffding}
W.~Hoeffding, \emph{Probability inequalities for sums of bounded random
variables}, J. Amer. Statist. Assoc. \textbf{58} (1963), 13--30.
\doi{10.1080/01621459.1963.10500830}.

\bibitem{M}
J.~M.~Martyn, Z.~M.~Rossi, K.~Z.~Cheng, Y.~Liu and I.~L.~Chuang,
\emph{Parallel quantum signal processing via polynomial factorization},
Quantum \textbf{9} (2025), 1834. \doi{10.22331/q-2025-08-27-1834}.
\arx{2409.19043}.

\bibitem{MSK}
K.~Muramatsu, R.~Senda and A.~Kawachi,
\emph{Analysis of measurement cost via polynomial factorization in
parallel quantum signal processing}, QIT55, poster, November 5, 2026.
\href{https://ken.ieice.org/ken/paper/20261105y2a6/eng/}{IEICE meeting abstract}.

\bibitem{PR}
I.~E.~Pritsker and S.~Ruscheweyh, \emph{Inequalities for products of
polynomials I}, Math. Scand. \textbf{104} (2009), 147--160.
\arx{1307.5455}.

\bibitem{RC}
Z.~M.~Rossi and I.~L.~Chuang, \emph{Multivariable quantum signal
processing (M-QSP): prophecies of the two-headed oracle},
Quantum \textbf{6} (2022), 811. \doi{10.22331/q-2022-09-20-811}.

\end{thebibliography}
\end{document}